%% file: main.tex
\documentclass[a4paper,11pt]{article}
\usepackage[hmargin=24mm,vmargin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs,tabularx,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing,patterns}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{needspace,flafter,placeins,etoolbox}
\definecolor{ink}{HTML}{142D41}
\definecolor{sea}{HTML}{006963}
\definecolor{rust}{HTML}{A83F12}
\definecolor{iris}{HTML}{564384}
\definecolor{faded}{HTML}{566C79}
\definecolor{mist}{HTML}{E5EDF2}
\definecolor{tint}{HTML}{D9EFEB}
\definecolor{apricot}{HTML}{F9E6D8}
\definecolor{lavender}{HTML}{ECE8F5}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,bookmarksnumbered]{hyperref}
\usepackage{orcidlink}

\definecolor{deepsea}{HTML}{003732}
\definecolor{deepiris}{HTML}{302451}
\definecolor{deeprust}{HTML}{572307}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\BeforeBeginEnvironment{theorem}{\Needspace{8\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{7\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{6\baselineskip}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf1}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\Part}{\textnormal{\textsc{Partition}}}
\newcommand{\poly}{\mathrm{poly}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\figref}[1]{Fig.~\ref{fig:#1}}
\newcommand{\secref}[1]{Section~\ref{sec:#1}}
\newcommand{\thref}[1]{Theorem~\ref{th:#1}}
\newcommand{\lemref}[1]{Lemma~\ref{lem:#1}}
\newcommand{\corref}[1]{Corollary~\ref{cor:#1}}

\newcommand{\props}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\asks}[1]{\par\smallskip\noindent\textit{#1?}\enspace}
\newcommand{\ftitle}[3]{\node[font=\small\bfseries,text=black,inner sep=0pt,anchor=base] at (#1,#2){#3};}
\tikzset{paper/.style={font=\small,>=Latex,line cap=round,line join=round,color=ink,text=black,line width=.7pt},
  pt/.style={circle,fill=ink,draw=white,line width=.43pt,inner sep=0pt,minimum size=5.4pt},
  pto/.style={pt,draw=ink,fill=white,line width=.85pt},
  plus/.style={pt,fill=sea,minimum size=6.2pt},
  minus/.style={rectangle,draw=white,fill=rust,inner sep=0pt,minimum size=5.35pt},
  markline/.style={draw=sea,line width=1.4pt},
  altline/.style={draw=rust,line width=1.2pt},
  soft/.style={draw=faded,line width=.57pt},
  hiddenline/.style={draw=faded,line width=.65pt,dash pattern=on 2.5pt off 2.1pt},
  arr/.style={-{Latex[length=2.05mm,width=1.38mm]},draw=ink,line width=.69pt}}

\allowdisplaybreaks[1]
\pdftrailerid{}
\hypersetup{pdftitle={Extending two NP-hardness proofs for most likely geometric structures on imprecise points},
pdfauthor={Pedro M. M. de Castro},pdfsubject={Computational geometry and computational complexity}}
\title{Extending two NP-hardness proofs\\for most likely geometric structures on imprecise points}
\author{Pedro M. M. de Castro\,\orcidlink{0000-0002-9470-7458}\\[2pt]
\small Centro de Inform\'atica, Universidade Federal de Pernambuco\\
\small Recife, Pernambuco, Brazil\\
\small\texttt{pmmc@cin.ufpe.br}}
\date{January 3, 2027}
\begin{document}
\maketitle
\input{opening}
\input{transfer}
\input{delaunay}
\input{ranks}
\input{chains}
\input{junction}
\input{metric}
\input{hulls}
\input{filter}
\input{strip}
\input{real}
\input{ending}
\input{references}

\end{document}

%% file: opening.tex
\begin{abstract}
When $N$ labelled points in the plane move independently from rational centres under either the standard Gaussian law or the uniform law in the unit disk, which combinatorial structure is most likely? Earlier preprints proved NP-hardness via reductions for Delaunay triangulations (and ordinary Voronoi diagrams) and for convex hulls. We show how both techniques extend across imprecise geometry, where merging outcomes, probability scales, and lost local comparisons require new constructions.

Fix $0<\varepsilon<1$, set $F=2^{N^{1-\varepsilon}}$, and let $p_*$ be the maximum probability of an outcome. The Delaunay independent-set technique proves that finding an outcome of probability at least $p_*/F$ and estimating $p_*$ within factor $F$ are NP-hard: it adds the value bound for labelled Delaunay and ordinary Voronoi diagrams, and new constructions reach labelled Euclidean minimum spanning trees, disk intersection graphs, and \v{C}ech and full alpha complexes. The convex-hull technique encodes \textsc{Partition} via decaying interactions and proves that exact search and additive or relative threshold tests on $p_*$ are NP-hard for labelled farthest-site Voronoi diagrams and the intersection boundary of congruent disks sharing an interior point with probability at least $1-2^{-N}$.

Both techniques reach trapezoidal maps and the union boundary of congruent disks in distinct regimes. For segments whose endpoints move independently, allowing crossings keeps the map under the first technique (factor $F$). When we condition on pairwise disjointness, crossings vanish and the second technique proves that exact search and threshold tests are NP-hard. When we also condition on all segments meeting a given vertical line, finding a most likely labelled order on that line is NP-hard. Likewise, the union boundary falls under the first technique when triple overlap has probability at most $2^{-N}$ and under the second when a common interior point has probability at least $1-2^{-N}$. All 19 numbered results are formalized in Lean~4.
\end{abstract}

\medskip
\noindent\textbf{AI-use disclosure.}
The author formulated the research questions and directed the work, using OpenAI's ChatGPT and Codex for literature retrieval, symbolic and numerical checks, Lean formalization, illustrations, drafting, and an independent audit. Codex proposed the reduction from \Part{} and helped develop the spectral method for choosing the weights in \href{https://doi.org/10.5281/zenodo.25654433}{Lemma~6}. The author also used Google's Antigravity to organize and revise the exposition and to conduct the literature search, and Anthropic's Claude to carry out an additional independent audit and to revise the exposition, citations, and figures. Responsibility for the mathematical statements and the final manuscript rests entirely with the author.

\smallskip
\noindent\emph{The reduction and Lemma~6 mentioned above are from the convex-hull paper~\cite{hull}.}


\section{Introduction}\label{sec:intro}

Two earlier preprints proved NP-hardness for most likely planar structures via two distinct reductions, one for Delaunay triangulations and one for convex hulls. This paper maps how far both techniques extend across imprecise computational geometry, separating direct transfers from obstacles that require new constructions. Before turning to asymptotic proofs, a single cloud of $41$ centres previews both the sparse and dense regimes of congruent disk unions (\figref{levels}).

\input{fig-levels}

Let $d(x)$ be the distance from $x\in\R^2$ to the nearest of the $41$ unperturbed centres in \figref{levels}. The points with $5-d(x)\ge 5-r$ form the union of closed disks of radius $r$ (\figref{levels}(d)). At $r=0.52$, the $40$ intersecting pairs (distance at most $1.04$) give the unperturbed Euclidean minimum spanning tree (EMST) by Kruskal's algorithm, and walking around the union boundary crosses each pair twice to produce an $80$-label cycle (\figref{levels}(a)). At $r=5$, every pair meets. In this example the $10$ outer arcs follow convex hull order and the dashed curve bounds the common intersection (\figref{levels}(b)). Under independent displacements uniform in disks of radius $0.03$, the $80$-label cycle has probability above $98\%$ while the EMST stays fixed with certainty (\figref{levels}(c), \secref{end}). Our hardness proofs use two separate families of $N$ disks, one for each regime.

Even when a finer geometric structure determines a coarser one on every realization, a most likely finer structure need not predict a most likely coarser one. A Delaunay triangulation need not even determine the EMST. Three sites placed near the vertices of an equilateral triangle form a single Delaunay triangle whenever they are noncollinear, yet each of the three sides can become the longest after a small perturbation, splitting that single triangulation into three possible EMSTs. Merging works in the opposite direction. Consider four independently moving sites (\figref{four}). On every realization in general position, the Delaunay triangulation determines the convex hull. In \figref{four}(a) and \figref{four}(b), the interior diagonal flips while the quadrilateral boundary $ADBC$ stays the same. In \figref{four}(c), site $D$ lies inside triangle $ABC$. For any absolutely continuous planar displacement law, one can choose rational centres so that the probabilities of these three triangulations are arbitrarily close to $0.3$, $0.3$, and $0.4$, respectively \cite[Proposition~3 and its proof]{hull}. The most likely triangulation therefore has the triangular hull $ABC$, yet the quadrilateral hull $ADBC$ has probability close to $0.3+0.3=0.6$. Each hull probability is a sum over triangulations with that boundary.
\input{fig-four}

For trees, a related distinction separates expected values from most likely structures. By linearity of expectation, the expected length of an EMST equals the sum over all pairs of sites of the expected length contributed by that pair, counting zero when the edge is absent. The probability of a given tree is the probability that all its edges occur together. Because splitting and merging alter maximum probabilities, extending a hardness reduction requires controlling both how realizations map to answers and the gap between answer probabilities.

These distinctions shape the two halves of the paper. The first half adapts the Delaunay reduction \cite{del}, which assigns binary choices to the vertices of a planar cubic graph, rewards opposite choices across each edge while subtracting a fixed charge per selected vertex, and amplifies an inverse-polynomial probability gap across independent copies. That mechanism yields strong inapproximability bounds for both search and value, and we build new geometric realizations of its objective using height ranks (for trapezoidal maps with crossings) and distance chains (for EMSTs, Kruskal forests, and union boundaries, intersection graphs, and nerves of sparse congruent disks). Yet that first approach breaks down when local comparisons cease to separate choices. When all disks share an interior point, every pair intersects and local contacts no longer distinguish configurations. Pairwise disjoint segments must maintain one vertical order throughout any overlap of their horizontal projections.

These obstacles motivate the second technique, drawn from the convex-hull reduction \cite{hull}. The second reduction retains the exponentially small dependence across a long sequence of gadgets and uses it to encode \textsc{Partition}. It proves NP-hardness of exact search and of fine threshold tests on the maximum probability for farthest-site Voronoi diagrams, for boundaries of dense unions and intersections of congruent disks, and for trapezoidal maps of segments conditioned on pairwise disjointness. With a common vertical transversal we also obtain hardness for the order along it. Placing both techniques side by side on the same outputs, namely union boundaries of congruent disks and trapezoidal maps of segments, clarifies what each reduction needs and where the obstacles to each reduction arise.

\subsection{Model, hardness notions, and main results}\label{sec:model}

The input specifies rational centres $c_i$ for $N$ labelled sites in the plane. Site $i$ moves from its \emph{nominal position} $c_i$ to $c_i+Z_i$, where the displacements $Z_i$ are independent with a common fixed law, either the standard planar Gaussian $\mathcal N(0,I_2)$ or the uniform law in the unit disk centred at the origin. Both laws are rotationally symmetric, whereas only the Gaussian has independent coordinates. In the three-site example above, placing rational centres sufficiently close to an equilateral triangle makes each side longest on an open set of small displacements contained in the unit disk, giving positive probability to all three trees under either law.

When the input consists of segments, each endpoint counts as one site, so the two endpoints of every segment move independently. Disk radii are rational, and any specified vertical line has a rational abscissa. Running time is measured in bit operations, including the bit length of all input coordinates, radii, and abscissas. Site labels may be list positions or distinct tuples of integers.

Let $\Phi$ denote the distribution function of the projection of $Z_i$ onto any unit vector, and let $\phi$ denote its density. For the Gaussian these are the standard normal functions. For the unit disk, slicing at abscissa $x$ gives
\[
       \phi(x)=\frac2\pi\sqrt{1-x^2}\quad (|x|\le1),
       \qquad \phi(x)=0\quad (|x|>1).
\]
Both densities are bounded, even, and strictly positive on an interval around zero.

Each combinatorial output $Y$ takes values in a finite set of labelled structures, such as edge sets or oriented boundary cycles. Write
\[
                 p(y)=\Pr(Y=y),\qquad p_*=\max_y p(y).
\]
A \emph{mode} is any answer $y$ with $p(y)=p_*$. The geometric degeneracies we exclude are zeros of nonzero polynomials in the realized coordinates and therefore have probability zero, though two distinct combinatorial answers can still tie in probability. In results where answers are identified up to symmetry or renaming (such as reflection of cyclic orders in \corref{del}, or unlabelled trapezoidal tables and Wettstein's diagram in \thref{strip}), we add the probabilities of all representatives in an equivalence class before taking the maximum. Whenever we condition on a geometric event $E$ of positive probability, $p(y)=\Pr(Y=y\mid E)$ denotes the conditional probability of $y$, while the independence and law of the displacements $Z_i$ always refer to the initial draw prior to conditioning.

We treat \emph{search} for a high-probability answer $y$ separately from estimation of the \emph{value} $p_*$. If the edges of a most likely tree reveal a maximum independent set in an input graph, a search algorithm immediately solves the graph problem, whereas the single scalar $p_*$ carries no edge labels. Proving hardness for the value therefore requires tracking the absolute probability scale accurately enough to separate yes-instances from no-instances by a rational threshold.

\Needspace{10\baselineskip}
Fix $0<\varepsilon<1$ and write $F=2^{N^{1-\varepsilon}}$. The first reduction establishes two \emph{factor bounds} for every such $\varepsilon$.
\begin{itemize}
 \item For \emph{search}, returning any $y$ with $p(y)\ge p_*/F$ is NP-hard.
 \item For the \emph{value}, given a positive rational $q$, it is NP-hard to distinguish $p_*>Fq$ from $p_*<q/F$. One of the two inequalities is promised.
\end{itemize}
At $\varepsilon=1/2$, for instance, the factor is $F=2^{\sqrt N}$. Any estimate $\widehat p$ lying between $p_*/F$ and $Fp_*$ resolves the promised value problem by comparison with $q$, since $p_*>Fq$ implies $\widehat p>q$ and $p_*<q/F$ implies $\widehat p<q$. For search, an algorithm may return any qualifying answer in any permitted representation (lists of distinct incidences or polynomial-size tables), and our polynomial-time reduction makes one call to the search algorithm and must succeed on every valid reply. The value reductions are polynomial-time many-one reductions to promise problems, with no assumption of membership in NP.

The second reduction targets an exact mode and two finer \emph{threshold tests}. Given rationals $q,\eta\in(0,1)$ under the promise that one of the two strict inequalities holds, distinguish
\[
 \begin{array}{rclcl}
 \text{additive} &\quad& p_*>q+\eta &\quad\text{from}\quad& p_*<q-\eta,\\
 \text{relative} &&p_*>(1+\eta)q&\text{from}&p_*<(1-\eta)q.
 \end{array}
\]
Here the separation $\eta$ may be exponentially small in the input size.

\props{Summary of results}
Every theorem and corollary below holds separately for the standard Gaussian law and for the uniform disk law. Grouped by the two techniques, our results delineate how far each reduction extends.

Under the first reduction (both factor bounds for every fixed $0<\varepsilon<1$), \corref{del} supplies the missing value bound for labelled Delaunay triangulations and, combined with the Voronoi search transfer of \cite{del}, establishes both factor bounds for ordinary labelled Voronoi diagrams. Building a realization of the same independent-set score from height ranks yields both factor bounds for trapezoidal maps of segments when crossings are allowed, even when the output records only the target of the downward vertical ray from each endpoint (\corref{cross}). Building a realization from distance chains extends both factor bounds to labelled Euclidean minimum spanning trees and Kruskal forests with any fixed positive number of components (\thref{tree}). The same distance-chain approach covers disk intersection graphs, \v{C}ech complexes, full alpha complexes (and their graphs), and union boundaries of congruent disks, even when the probability that some three disks meet at a point is at most $2^{-N}$ (\thref{unit}).

For the second reduction (exact search and both threshold tests), we add a distant apex site so that the extreme labels force a single dual fan triangulation, extending the convex-hull construction to labelled farthest-point Delaunay triangulations and farthest-site Voronoi diagrams. Using a sufficiently large disk radius extends it to boundaries of both unions and intersections of congruent disks, even when all disks share an interior point with probability at least $1-2^{-N}$ (\thref{far}). Keeping only two parity bits per disk (counting distinct smaller and larger neighbouring arc labels modulo two) preserves both factor bounds in the sparse union regime and preserves NP-hardness of exact search and of both threshold tests for the dense union and intersection boundaries (\corref{parity}). Finally, consider segments whose endpoints are perturbed independently, and condition on the event that all segments are pairwise disjoint. Then exact search and both threshold tests are NP-hard for the labelled trapezoidal map, even for labelled downward targets alone, as well as for the unlabelled table of both vertical targets and for Wettstein's diagram (defined in \secref{strip}). The same hardness holds when we also condition on all segments meeting a common vertical line, either somewhere or at a given rational abscissa. In either case, exact search and both threshold tests remain NP-hard even for the labelled vertical order along that line (\thref{strip}).

The Lean~4 library \cite{lib} formalizes all 19 numbered results and NP-hardness of both source problems within a single model of computation. Binary reductions appear in \texttt{Article.search} and \texttt{Article.decisions}, and \href{https://github.com/tashimir/modal-geometry/blob/main/GUIDE.md}{\texttt{GUIDE.md}} documents the encodings and the differences between the paper proofs and the Lean proofs.

\subsection{What is known}\label{sec:prior}

In stochastic computational geometry, the uncertainty model strongly influences complexity. Below we distinguish our continuous, common-law setting from discrete, multipoint, and query-oriented models and identify what our reductions add. For $n$ fixed planar points present independently, Suri, Verbeek and Y{\i}ld{\i}z \cite[Theorem~1]{suri} find a most likely hull in $O(n^3)$ arithmetic operations. In their multipoint model, where each site may be absent or occupy one of several candidate locations, they prove hardness of approximation for search and prove hardness of separating instances by the value of $p_*$ \cite[Theorems~3 and~4 and the observation between them]{suri}. With independent presence, computing $p_*$ becomes NP-hard in three dimensions \cite[Theorem~2]{suri}. A similar dimensional threshold occurs for the skyline (coordinatewise maximal points), where Agrawal et al.\ \cite{sky} obtain a polynomial-time algorithm in the plane and hardness of approximation from dimension three onward, and for the rectilinear convex hull of points in general position, studied by Fern\'andez Goycoolea et al.\ \cite[Theorem~3.1, Lemma~4.2 and Theorem~4.3]{rect}.

Suri, Verbeek and Y{\i}ld{\i}z \cite[Section~5]{suri} suggest asking analogous questions for Voronoi diagrams and Delaunay triangulations. The two direct predecessors of the present work study continuous planar displacements, mostly under a common law. For both of our laws, the Delaunay preprint \cite[Theorems~4 and~21]{del} proves the factor bound for search on labelled Delaunay triangulations, and its \href{https://arxiv.org/pdf/2611.35020v1\#page=6}{first version} (p.~6) together with its Lean supplement already transfers that search bound to ordinary Voronoi diagrams. In \corref{del}, our contribution is to compute the absolute probability scale and obtain the value bound for both Delaunay triangulations and ordinary Voronoi diagrams. For convex hulls, the Delaunay preprint \cite[Theorem~8]{del} proves hardness of exact search when each site follows a Gaussian law with its own input scale parameter. When only the centres can be chosen under a common law, the hull preprint \cite[Theorems~1 and~2]{hull} proves hardness of exact search and of both threshold tests. Its relative test uses the thresholds $q$ and $(1-\eta)q$. Its additive promise also implies our symmetric relative promise, since $\eta q<\eta$ for $0<q<1$. Both preprints cover broader classes of displacement laws. Within the present paper, only \corref{del}, \lemref{source}, \thref{far} and the second part of \corref{parity} reuse the geometric constructions of \cite{del,hull}. The other numbered hardness results use new geometric constructions.

For a fixed query point, which site is most likely to be its nearest neighbour? Suri and Verbeek \cite{sv} partition the plane according to the answer when the sites have fixed positions and uncertain presence. Agarwal et al.\ \cite{nn} estimate nearest-neighbour probabilities when the positions are uncertain. Here we ask for the most likely combinatorial incidence structure of the entire random subdivision, without fixing locations for its vertices.

For Euclidean minimum spanning trees under uncertainty, Kamousi et al.\ \cite[Sections~1 and~6.2]{kam} study expected length under uncertain presence or location, and Gitik et al.\ \cite{gitik} investigate edge stability under parametric position uncertainty. As \figref{levels} illustrates, a tree can keep every edge while its length varies. Earlier work also asks for a most likely minimum spanning tree when edges may fail \cite{zhangwise}. Edge costs may be fixed and edges present independently \cite[Sections~1.1 and~1.2]{zhang}, or costs may themselves be random \cite[Sections~2 and~3]{zabelin}. On the complete graph with i.i.d.\ continuous edge weights, Babson et al.\ \cite[Theorem~3.13 of the preprint]{babson} show that the most likely labelled spanning trees are stars and the least likely are paths. In the Euclidean plane, by contrast, a star on eight sites can never be an EMST because two of its edges meet at an angle below $60^\circ$, so joining their outer endpoints would shorten the tree. Moreover, moving one site perturbs many edge lengths simultaneously.

Other authors bound the magnitude of $-\log p_*$ in structured random graphs. For square grids with i.i.d.\ continuous edge weights, Tapp \cite[Theorem~1.1]{tapp} bounds $-\log p_*$ above and below by constant multiples of the number of vertices. For uniform independent points on a torus joined within a fixed $\ell_\infty$ threshold in $(0,1/2)$, Yuan \cite[Theorem~5]{yuan} determines the leading term of $-\log p_*$. Our results address the computational cost of finding a mode or estimating $p_*$ when the nominal centres are given as input.

For uncertain segments, Abam et al.\ \cite{abam} study visibility from a fixed query point, whereas our vertical rays start from the moving endpoints themselves. Summing over unobserved variables before maximizing is also central to marginal MAP inference \cite[Section~2.5]{park}. De Campos \cite[Theorems~3 and~7]{campos} encodes \textsc{Partition} inside a discrete graphical model. In our ideal model for disjoint segments (\secref{strip}), integrating over the heights of the separating carrier segments reduces each step to a $2\times2$ matrix product. In discrete probabilistic systems, Jantsch, Piribauer and Baier \cite[Proposition~7]{jantsch} similarly choose one of two $2\times2$ matrices at each step. We return to both comparisons in \secref{filter}, where the main geometric challenge is that our matrices must arise from planar endpoint displacements governed by a common law.

\subsection{Comparing the two reductions: transfer, obstacles, and reach}\label{sec:road}

When one site moves, how can its displacement couple two geometric choices? Under either of our laws, the signs of the two coordinates of $Z_i$ are independent, even though for the unit disk their magnitudes are coupled. What governs the reduction is how two comparisons share that displacement. The two columns of \figref{map} organize the paper around the two coupling mechanisms.

\props{First mechanism: rewarding opposite choices}
The Delaunay reduction starts from maximum independent set on a planar cubic graph $G$. Each vertex receives a binary sign indicating whether it is selected. Rewarding opposite signs across each edge while subtracting a fixed charge per selected vertex gives a score of the form
\[
        c_1\,|\{\text{selected vertices}\}|
        -c_2\,|\{\text{edges with both ends selected}\}|,\qquad 0<c_1<c_2 .
\]
Whenever an edge has both endpoints selected, removing one endpoint raises the score by at least $c_2-c_1$. On independent sets no internal edge exists and the score equals $c_1$ times the set size, so a maximizer identifies a maximum independent set.

To express the score using a cut, count the edges leaving a set $S$ of selected vertices and subtract twice $|S|$. Because every vertex in a cubic graph has degree three and every internal edge uses two incidences, the net score is $|S|-2h(S)$, where $h(S)$ counts edges with both endpoints in $S$ (see \eqref{eq:reward}). On $K_4$, selecting one vertex scores $3-2=1$, whereas selecting two scores $4-4=0$. In \cite{del}, each vertex is represented by a cycle of cocircular quadrilaterals (with one slightly shifted designated cell per cycle) whose diagonals encode its sign, and empty-circle tests bridging adjacent cycles reward opposite signs across edges (for diagonal dependence on perturbed lattices, see \cite[Section~II.B and Fig.~6 of the preprint]{leipold}).
\input{fig-map}

We construct two new realizations of this score without Delaunay circles. The first uses only height ranks (\secref{ranks}). Comparing the height of a centre site against many private leaf sites forces every most likely orientation in one copy to place the centre either below or above all of its leaves, and downward vertical rays from short segments placed above crossings record pairwise height comparisons in a trapezoidal map with crossings. The second compares distances along straight rows of evenly spaced anchors (\secref{chains}). Each horizontal bar encodes a vertex sign, each vertical column encodes a graph edge, and changing sign anywhere along a row forfeits a fixed fraction of probability. Once signs agree along each bar and column, tilting a column slightly at its junction with a bar couples their two signs. Because the dependence between the far ends of a long straight row decays exponentially, we can evaluate each junction locally with small \emph{relative} error even for an exponentially unlikely global assignment of signs, and then amplify the resulting inverse-polynomial gap across independent copies.

\props{Second mechanism: rewarding balance}
When all disks overlap in a common region or segments are forbidden to cross, isolated local comparisons no longer determine the output. The convex-hull reduction \cite{hull} instead starts from \textsc{Partition}. A sequence of widely spaced anchor sites creates consecutive spans, and within each span two candidate sites compete to appear on the upper hull. In the ideal vertical model with fixed nominal abscissas, conditioning on the heights of the shared anchors makes distinct spans conditionally independent, so integrating over each shared height composes integral operators. After first-order individual preferences cancel, the residual interaction between two choices decays exponentially with the number of intervening spans.

The second reduction keeps this tiny interaction and turns it into the objective. Assign each positive integer $a_i$ a sign $\sigma_i\in\{-1,1\}$. If every pair $i<j$ contributes $-a_i a_j\sigma_i\sigma_j$ times a common positive factor, summing over pairs yields
\[
        -2\sum_{i<j}a_i a_j\sigma_i\sigma_j
        =\sum_i a_i^2-\Big(\sum_i a_i\sigma_i\Big)^2 .
\]
Maximizing this quantity balances the two sums (driving $\sum_i a_i\sigma_i$ toward zero). As in \cite{hull}, encoding each integer with a block of alternating signs compensates for the exponential decay so that all pairs share the same factor up to a controlled error. For large congruent disks we reuse the extreme centres directly (\secref{hulls}). For disjoint segments, the decay rate itself depends on the input. Alternating single segments and competing pairs between long carrier segments reduces the integral in the ideal model to a product of $2\times2$ matrices, and we read the sign of the pairwise interaction from a determinant (Sections~\ref{sec:filter} and~\ref{sec:strip}).

\props{Three degrees of transfer}
Across the two columns of \figref{map}, the target structures fall into three levels of difficulty when extending a reduction.
First, labelled Delaunay triangulations and ordinary Voronoi diagrams determine each other in general position (with Delaunay triangles dual to Voronoi vertices), so \corref{del} transfers search directly and adds the absolute probability calculation needed for the value bound.
Second, a target structure may allow one source configuration to split into several outputs, or fail to hide interior sites unless a geometric threshold is crossed. A farthest-site Voronoi diagram can take several forms for the same set of extreme labels, so we place one distant apex site that forces a single fan triangulation with high probability (\secref{large}). Likewise, for a union of large disks, merely sharing an interior point does not hide every interior centre. Place four disks of radius $R$ at $(-3,0)$, $(0,3)$, $(3,0)$, and $c=(0,1)$ (\figref{map}(b)). At $R=4$, the origin lies inside all four disks, yet the lowest point $(0,-3)$ of the disk around $c$ lies at distances $\sqrt{18},6,\sqrt{18}>4$ from the other three centres, so $c$ still contributes an outer arc. At $R=5$, the circle around $c$ meets the union boundary only at the single point $(0,-4)$, which is at distance $5$ from $(-3,0)$ and $(3,0)$ and distance $7$ from $(0,3)$. A single boundary point contributes no arc, and by $R=6$ the disk of $c$ lies strictly inside the union of the other three. In \secref{large}, we verify this transition at $R=5$ via the Voronoi cell of $c$ and prove that the polynomial-bit radius $R=(B/\delta)^{10}$ of \eqref{eq:large} suffices to recover all extreme centres in the general construction.
Third, EMSTs, union boundaries (and intersection graphs and nerves) of sparse congruent disks, and trapezoidal maps (with or without crossings) require entirely new geometric realizations of the underlying coupling.

\props{Same output, two regimes, and the role of residual dependence}
The bottom two rows of \figref{map} apply both reductions to the same output structures. For the union boundary of congruent disks, the sparse regime recovers every intersecting pair from the boundary switches (\thref{unit}), whereas the dense regime recovers the extreme centres at large radii (\thref{far}). In \secref{parity}, we show that even reducing the boundary to two parity bits per disk suffices in both regimes. On the left of the disk row in \figref{map}, the three disks have no point in common. Thus forgetting the cycle and keeping only those two bits still recovers both edges $\{1,2\}$ and $\{2,3\}$. Disk $2$ has odd counts of smaller and larger neighbours, forcing both contacts, and disk $1$ has an odd count of larger neighbours, ruling out a third contact $\{1,3\}$. On the good event in the dense construction (\secref{parity}), ordering sites by nominal abscissa gives every interior vertex of the upper hull chain one smaller and one larger boundary neighbour, hence bits $(1,1)$, while interior disks and the two known endpoints of the lower hull chord yield $(0,0)$. Combining the $(1,1)$ labels with those two known endpoints recovers the extreme centres directly.

For segments, the change of regime comes from conditioning. When crossings are allowed, downward rays compare heights at one abscissa (\corref{cross}). When we condition on all segments being pairwise disjoint, segments must preserve their vertical order across the full overlap (\thref{strip}). Even when disjointness and intersection with a fixed vertical line occur together with probability at least $1-2^{-N}$, every vertical order can remain exponentially unlikely (Proposition~\ref{prop:certain}).

This comparison highlights why the two reductions deliver different approximation guarantees. Along a long row of distance gadgets, once the common sign is fixed, neglecting the exponentially small dependence between the two ends leaves an inverse-polynomial gap that independent copies amplify into the factor $2^{N^{1-\varepsilon}}$. Along a stack of disjoint segments or spans of the convex-hull construction, that residual dependence distinguishes balanced from unbalanced partitions, and polynomially many independent copies cannot turn an exponentially small relative gap into a constant one. In both constructions, decoding requires bounding the probability of a bad geometric event on the scale of the comparison. In the first reduction it must be small compared with $w^k/F$, where $w$ is the largest probability of a sequence of ideal choices in one copy and $k$ is the number of independent copies. In the second it must be small compared with the separation between balanced and unbalanced partitions. These differences describe the reach of our two techniques and do not establish a general dichotomy. Our reductions leave open whether constant-factor approximation is hard for union boundaries of congruent disks sharing an interior point with probability at least $1-2^{-N}$, or for vertical orders of segments that are disjoint and cross a fixed vertical line with joint probability at least $1-2^{-N}$ (\secref{end}).

%% file: fig-levels.tex
\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1bp,y=1bp,inner sep=0pt,outer sep=0pt,>=Latex]
\node[anchor=center,text=black,font=\normalsize\bfseries] at (226,561)
  {One cloud of $41$ centres: two union regimes and independent perturbations};

\node[anchor=west,text=black,font=\small\bfseries] at (4,544)
  {(a) Sparse ($r=0.52$): unperturbed EMST};
\node[anchor=south west] at (4,381)
  {\includegraphics[trim=21bp 72bp 190bp 378bp,clip,scale=0.87]{levels.pdf}};
\node[anchor=center,text=black,font=\footnotesize] at (144,404) {$\times 2$};
\node[anchor=center,text=black,font=\footnotesize,align=center] at (112,366)
  {$40$ contact pairs give $80$ boundary switches\\[-0.5pt]
   In the zoom, $\scriptstyle\square\to\diamond\to\square$ traces one tree edge};

\node[anchor=west,text=black,font=\small\bfseries] at (256,544)
  {(b) Dense ($r=5$): unperturbed hull};
\node[anchor=south west] at (280,382)
  {\includegraphics[trim=267bp 71bp 10bp 370bp,clip,scale=0.82]{levels.pdf}};
\draw[draw=white,line width=2.0pt] (343.622,465.353) -- (343.523,465.291) -- (343.423,465.230) -- (343.324,465.168) -- (343.225,465.106) -- (343.126,465.043) -- (343.027,464.981) -- (342.929,464.918) -- (342.831,464.854) -- (342.733,464.791) -- (342.635,464.727) -- (342.537,464.663) -- (342.439,464.599) -- (342.115,463.499) -- (341.821,462.390) -- (341.557,461.274) -- (341.324,460.152) -- (341.123,459.023) -- (340.952,457.889) -- (340.813,456.751) -- (340.705,455.609) -- (340.629,454.465) -- (340.585,453.319) -- (340.571,452.173) -- (340.590,451.026) -- (340.612,450.943) -- (340.634,450.861) -- (340.656,450.778) -- (340.679,450.695) -- (340.701,450.612) -- (340.724,450.530) -- (340.747,450.447) -- (340.770,450.365) -- (340.793,450.282) -- (340.817,450.200) -- (340.840,450.118) -- (340.864,450.035) -- (341.738,449.433) -- (342.627,448.853) -- (343.530,448.297) -- (344.447,447.763) -- (345.378,447.253) -- (346.321,446.767) -- (347.277,446.305) -- (348.243,445.867) -- (349.221,445.454) -- (350.209,445.067) -- (351.207,444.704) -- (352.213,444.368) -- (352.369,444.355) -- (352.525,444.343) -- (352.681,444.332) -- (352.837,444.321) -- (352.993,444.311) -- (353.149,444.301) -- (353.305,444.292) -- (353.461,444.283) -- (353.618,444.276) -- (353.774,444.268) -- (353.930,444.261) -- (354.086,444.255) -- (354.908,444.874) -- (355.715,445.514) -- (356.505,446.173) -- (357.279,446.851) -- (358.036,447.548) -- (358.775,448.264) -- (359.496,448.998) -- (360.199,449.749) -- (360.883,450.518) -- (361.548,451.303) -- (362.194,452.104) -- (362.819,452.921) -- (362.889,453.082) -- (362.959,453.243) -- (363.027,453.405) -- (363.095,453.566) -- (363.163,453.728) -- (363.229,453.890) -- (363.295,454.053) -- (363.361,454.216) -- (363.425,454.379) -- (363.489,454.542) -- (363.552,454.706) -- (363.615,454.869) -- (363.272,455.874) -- (362.904,456.870) -- (362.510,457.857) -- (362.092,458.833) -- (361.649,459.797) -- (361.181,460.751) -- (360.689,461.692) -- (360.173,462.620) -- (359.634,463.534) -- (359.071,464.435) -- (358.486,465.321) -- (357.879,466.192) -- (357.750,466.304) -- (357.622,466.416) -- (357.492,466.527) -- (357.363,466.637) -- (357.233,466.748) -- (357.102,466.857) -- (356.971,466.966) -- (356.840,467.075) -- (356.708,467.183) -- (356.576,467.290) -- (356.443,467.397) -- (356.310,467.503) -- (355.234,467.476) -- (354.158,467.420) -- (353.085,467.337) -- (352.014,467.226) -- (350.946,467.088) -- (349.882,466.921) -- (348.823,466.728) -- (347.770,466.507) -- (346.722,466.259) -- (345.681,465.983) -- (344.647,465.681) -- cycle;
\draw[draw=ink,line width=1.15pt,dash pattern=on 2.2pt off 1.35pt] (343.622,465.353) -- (343.523,465.291) -- (343.423,465.230) -- (343.324,465.168) -- (343.225,465.106) -- (343.126,465.043) -- (343.027,464.981) -- (342.929,464.918) -- (342.831,464.854) -- (342.733,464.791) -- (342.635,464.727) -- (342.537,464.663) -- (342.439,464.599) -- (342.115,463.499) -- (341.821,462.390) -- (341.557,461.274) -- (341.324,460.152) -- (341.123,459.023) -- (340.952,457.889) -- (340.813,456.751) -- (340.705,455.609) -- (340.629,454.465) -- (340.585,453.319) -- (340.571,452.173) -- (340.590,451.026) -- (340.612,450.943) -- (340.634,450.861) -- (340.656,450.778) -- (340.679,450.695) -- (340.701,450.612) -- (340.724,450.530) -- (340.747,450.447) -- (340.770,450.365) -- (340.793,450.282) -- (340.817,450.200) -- (340.840,450.118) -- (340.864,450.035) -- (341.738,449.433) -- (342.627,448.853) -- (343.530,448.297) -- (344.447,447.763) -- (345.378,447.253) -- (346.321,446.767) -- (347.277,446.305) -- (348.243,445.867) -- (349.221,445.454) -- (350.209,445.067) -- (351.207,444.704) -- (352.213,444.368) -- (352.369,444.355) -- (352.525,444.343) -- (352.681,444.332) -- (352.837,444.321) -- (352.993,444.311) -- (353.149,444.301) -- (353.305,444.292) -- (353.461,444.283) -- (353.618,444.276) -- (353.774,444.268) -- (353.930,444.261) -- (354.086,444.255) -- (354.908,444.874) -- (355.715,445.514) -- (356.505,446.173) -- (357.279,446.851) -- (358.036,447.548) -- (358.775,448.264) -- (359.496,448.998) -- (360.199,449.749) -- (360.883,450.518) -- (361.548,451.303) -- (362.194,452.104) -- (362.819,452.921) -- (362.889,453.082) -- (362.959,453.243) -- (363.027,453.405) -- (363.095,453.566) -- (363.163,453.728) -- (363.229,453.890) -- (363.295,454.053) -- (363.361,454.216) -- (363.425,454.379) -- (363.489,454.542) -- (363.552,454.706) -- (363.615,454.869) -- (363.272,455.874) -- (362.904,456.870) -- (362.510,457.857) -- (362.092,458.833) -- (361.649,459.797) -- (361.181,460.751) -- (360.689,461.692) -- (360.173,462.620) -- (359.634,463.534) -- (359.071,464.435) -- (358.486,465.321) -- (357.879,466.192) -- (357.750,466.304) -- (357.622,466.416) -- (357.492,466.527) -- (357.363,466.637) -- (357.233,466.748) -- (357.102,466.857) -- (356.971,466.966) -- (356.840,467.075) -- (356.708,467.183) -- (356.576,467.290) -- (356.443,467.397) -- (356.310,467.503) -- (355.234,467.476) -- (354.158,467.420) -- (353.085,467.337) -- (352.014,467.226) -- (350.946,467.088) -- (349.882,466.921) -- (348.823,466.728) -- (347.770,466.507) -- (346.722,466.259) -- (345.681,465.983) -- (344.647,465.681) -- cycle;
\draw[draw=ink,line width=.62pt,->,shorten >=1.5pt] (418,523)--(357.49,466.46);
\node[anchor=south,text=black,font=\scriptsize,fill=white,fill opacity=.95,text opacity=1,inner sep=1.1pt] at (420,524)
  {Common intersection};
\draw[draw=ink,line width=.62pt,->,shorten >=1.5pt] (282,523)--(330.02,476.30);
\node[anchor=south,text=black,font=\scriptsize,fill=white,fill opacity=.95,text opacity=1,inner sep=1.1pt] at (284,524)
  {Convex hull};
\node[anchor=center,text=black,font=\footnotesize,align=center] at (353,366)
  {Outer union: $10$ arcs in convex hull order\\[-0.5pt]
   Inner dashed curve: common intersection rim};

\draw[draw=faded!45,line width=.5pt] (4,351)--(450,351);

\node[anchor=west,text=black,font=\small\bfseries] at (4,339)
  {(c) Independent uniform displacements in disks of radius $0.03$ (cycles at $r=0.52$)};
\node[anchor=south west] at (12,252)
  {\includegraphics[trim=4bp 511bp 2bp 28bp,clip,scale=0.95]{levels.pdf}};
\node[anchor=center,text=black,font=\small] at (78.48,272.46) {$\mathbf{80}=77+\mathbf{3}$};
\node[anchor=center,text=black,font=\small] at (217.18,272.46) {$\mathbf{80}=77+\mathbf{3}$};
\node[anchor=center,text=black,font=\small] at (356.01,272.16) {$\mathbf{78}=77+\mathbf{1}$};
\node[anchor=center,text=black,font=\small] at (427.79,273.28) {$\mathbf{1}$};
\node[anchor=center,text=black,font=\footnotesize] at (147.85,241)
  {Two different motions, \textbf{the same 80-label cycle}};
\node[anchor=center,text=black,font=\footnotesize,align=center] at (363.97,238)
  {Diamond detaches: \textbf{cycles 78 and 1}\\[-1pt]
   (the EMST stays fixed)};

\draw[draw=faded!45,line width=.5pt] (4,225)--(450,225);

\node[anchor=west,text=black,font=\small\bfseries] at (4,213)
  {(d) Distance surface $h=5-d(x)$ and the passage to asymptotic hardness};

\node[anchor=south west] at (4,80)
  {\includegraphics[trim=6bp 278bp 76bp 126bp,clip,scale=0.54]{levels.pdf}};
\node[anchor=west,text=black,font=\scriptsize] at (122,199) {$h=5-d(x)$};
\node[anchor=west,text=black,font=\scriptsize,align=left] at (172,173) {Cut $r=0.52$\\[-1pt](in (a))};
\node[anchor=west,text=black,font=\scriptsize,align=left] at (177,90) {Cut $r=5$\\[-1pt](in (b))};
\node[anchor=center,text=black,font=\scriptsize] at (42,72) {Lifted Voronoi edge};

\node[anchor=north west,text=black,font=\scriptsize,text width=206bp,align=left] at (6,60)
  {Horizontal cuts of $h=5-d(x)$ at $h=5-r$ trace the union boundaries in (a) and (b). One ray on the orange cone of the diamond meets both cuts.};

\fill[mist!45,rounded corners=2pt] (234,138) rectangle (450,206);
\fill[faded!75] (234,138) rectangle (237,206);
\draw[draw=faded!70,line width=.55pt,rounded corners=2pt] (234,138) rectangle (450,206);
\node[anchor=north west,text=black,font=\footnotesize,text width=202bp,align=left] at (243,202)
  {\textbf{Finite example ($41$ sites, radius $0.03$)}\\[1.5pt]
   $\bullet$ At $r=0.52$: the $80$-label cycle has $p>98\%$, and the unperturbed EMST stays fixed (\S\ref{sec:end}).\\[1pt]
   $\bullet$ At $r=5$: the outer $10$-label cycle is certain, while the inner intersection rim can change.};

\fill[tint!50,rounded corners=2pt] (234,76) rectangle (450,131);
\fill[sea] (234,76) rectangle (237.5,131);
\draw[draw=sea!80,line width=.75pt,rounded corners=2pt] (234,76) rectangle (450,131);
\node[anchor=north west,text=black,font=\footnotesize,text width=202bp,align=left] at (243,127)
  {\textbf{Asymptotic hardness: sparse disks}\\[1pt]
   In another family, triple overlap has probability $\le 2^{-N}$. Both factor bounds hold for the union boundary (Thm.~\ref{th:unit}).};

\fill[lavender!65,rounded corners=2pt] (234,2) rectangle (450,69);
\fill[iris] (234,2) rectangle (237.5,69);
\draw[draw=iris!85,line width=.75pt,dash pattern=on 3.5pt off 1.8pt,rounded corners=2pt] (234,2) rectangle (450,69);
\node[anchor=north west,text=black,font=\footnotesize,text width=202bp,align=left] at (243,65)
  {\textbf{Asymptotic hardness: dense disks}\\[1pt]
   In another family, a common interior point exists with probability $\ge 1-2^{-N}$. Finding a mode and both threshold tests are NP-hard for union and intersection boundaries (Thm.~\ref{th:far}).};
\end{tikzpicture}
\caption{The same $41$ centres appear at different scales in (a) and (b). The square marks site $29$ and the diamond site $40$. In (a), at $r=0.52$ each of the $40$ intersecting pairs gives two boundary switches. Together the pairs form the unperturbed EMST. Green darkens with the number of tree edges from the square, and the zoom magnifies the marked leaf by $2$. In (b), at $r=5$ every pair meets. The $10$ outer arcs follow convex hull order. The dashed curve bounds the common intersection. In (c), the arrows show directions of motion in three realizations. We magnify the gap or overlap along the line of the two marked centres by a factor of $60$. Two motions keep the $80$-label cycle, and the third detaches the diamond into a $1$-label cycle while the EMST stays fixed. In (d), the lifted surface $h=5-d(x)$ links both cuts, and the boxes distinguish this finite example from the families of Theorems~\ref{th:unit} and~\ref{th:far}.}\label{fig:levels}
\end{figure}

%% file: fig-four.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\pgfmathsetmacro{\yc}{(2.25^2-1.52^2)/4.5}
\def\unitwidth{15.82}
\node[anchor=base,inner sep=0pt] at ({.5*\unitwidth},3.68)
  {All four points move independently. The drawings keep $ABC$ fixed for comparison.};
\foreach \i/\x/\d/\name/\p/\q in {
  0/0/-1.53/{(a) $D$ outside the disk}/0/.3,
  1/.32/-.37/{(b) $D$ inside, below $AB$}/.3/.6,
  2/-.28/.77/{(c) $D$ inside $ABC$}/.6/1}{
 \begin{scope}[shift={({.5*(\p+\q)*\unitwidth},0)}]
   \ftitle{0}{3.08}{\name}
   \coordinate (A) at (-1.52,0);
   \coordinate (B) at (1.52,0);
   \coordinate (C) at (0,2.25);
   \coordinate (D) at (\x,\d);
   \ifnum\i<2
     \fill[sea!16!white] (C)--(A)--(D)--(B)--cycle;
   \else
     \fill[iris!28!white] (C)--(A)--(B)--cycle;
   \fi
   \draw[hiddenline,line width=.70pt] (0,\yc) circle[radius={2.25-\yc}];
   \ifcase\i
     \draw[draw=ink,line width=1.14pt] (A)--(B);
   \or
     \draw[draw=ink,line width=1.14pt] (C)--(D);
   \or
     \draw[draw=ink,line width=.95pt] (C)--(D)--(A) (D)--(B);
   \fi
   \ifnum\i<2
     \draw[markline,line width=1.63pt] (C)--(A)--(D)--(B)--cycle;
   \else
     \draw[draw=iris,line width=1.63pt] (C)--(A)--(B)--cycle;
   \fi
   \foreach \s/\side in {A/left,B/right,C/above}
     \node[pt,label=\side:$\s$] at (\s) {};
   \node[minus,label=below:$D$] at (D) {};
 \end{scope}
}
\node[anchor=base,inner sep=0pt] at ({.5*\unitwidth},-2.419) {\textbf{Limiting probabilities}\quad Add the probabilities for each hull.};
\begin{scope}[shift={(0,-.485)}]
\pgfmathsetmacro{\firstcut}{.3*\unitwidth}
\pgfmathsetmacro{\lastcut}{.6*\unitwidth}
\foreach \y/\bottom in {-2.23/-2.88,-3.03/-3.68}{
  \fill[sea!16!white] (0,\y) rectangle (\lastcut,\bottom);
  \fill[iris!28!white] (\lastcut,\y) rectangle (\unitwidth,\bottom);
  \draw[draw=faded,line width=.46pt,line cap=butt] (0,\bottom)--(\unitwidth,\bottom)
    (\lastcut,\y)--(\lastcut,\bottom);
}

\draw[draw=faded,line width=.46pt] (\firstcut,-2.23)--(\firstcut,-2.88);
\draw[draw=iris,line width=1.95pt,line cap=butt] (\lastcut,-2.88)--(\unitwidth,-2.88);
\draw[draw=sea,line width=1.95pt,line cap=butt] (0,-3.68)--(\lastcut,-3.68);
\foreach \mid/\diag/\mass in {
  .15/{\text{Diagonal }AB}/0.3,
  .45/{\text{Diagonal }CD}/0.3,
  .80/{\textbf{Interior }D}/{\boldsymbol{0.4}}}
  \node[anchor=base] at ({\mid*\unitwidth},-2.66) {$\diag\quad p_{\rm tri}\to\mass$};
\node[anchor=base] at (\firstcut,-3.46) {$\boldsymbol{ADBC}\quad p_{\rm hull}\to 0.3+0.3=\boldsymbol{0.6}$};
\node[anchor=base] at ({.8*\unitwidth},-3.46) {$ABC\quad p_{\rm hull}\to 0.4$};
\end{scope}
\end{tikzpicture}
\caption{In (a) and (b), the two diagonals give the same hull $ADBC$. In (c), $D$ lies inside $ABC$. The widths give limiting probabilities along a sequence of rational centres \cite[Proposition~3]{hull}. The underline moves to the left when we group triangulations by their hull.}\label{fig:four}
\end{figure}

%% file: fig-map.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\tikzset{
  info/.style={font=\small,anchor=west,align=left,inner sep=0pt},
  central/.style={font=\small,align=center,inner sep=0pt},
  violetline/.style={draw=iris,line width=1.32pt}}
\tikzset{labelled/.style={circle,inner sep=0pt,minimum size=11.7pt,
    fill=mist,draw=ink,line width=.78pt,text=black,font=\small},
    guide/.style={draw=faded!60!white,line width=.49pt,line cap=butt}}

\tikzset{leftentry/.style={info,anchor=base west},rightentry/.style={info,anchor=base east},
         ht/.style={central,anchor=base,font=\small\bfseries,text=ink},
         marker/.style={pt,minimum size=3.86pt,line width=.36pt}}
\draw[sea,line width=1.15pt,line cap=butt] (0,.016)--(7.82,.016);
\draw[iris,line width=1.15pt,dash pattern=on 4pt off 2pt,line cap=butt] (8.18,.016)--(16,.016);
\node[ht,text=deepsea] at (3.895,1.034) {(a) Delaunay triangulation \cite{del}};
\node[ht,text=deepiris] at (12.105,1.034) {(b) Convex hull \cite{hull}};
\node[central] at (3.895,.511) {\textbf{Independent set}\quad Amplify a gap\\Factor bounds for search and value};
\node[central] at (12.105,.511) {\textbf{Partition}\quad Balance two sums\\Exact search and threshold tests};

\draw[guide] (0,-2.224)--(16,-2.224);
\draw[guide] (8,-.166)--(8,-3.627);
\draw[guide] (8,-4.48)--(8,-8.511);
\fill[mist!81] (0,-3.801) rectangle (16,-4.361);
\fill[mist!81] (0,-8.650) rectangle (16,-9.210);
\node[ht] at (8,-4.198) {Union boundary};
\node[ht] at (8,-9.047) {Trapezoidal map};
\node[leftentry,text=deepsea] at (.115,-.498) {\textbf{Nearest-site}};
\node[leftentry,text=deepsea] at (.115,-.910) {\textbf{Voronoi diagram}};
\node[leftentry] at (.115,-1.322) {Read the dual};
\node[leftentry] at (.115,-1.734) {\S\ref{sec:del}, Cor.~\ref{cor:del}};
\node[rightentry,text=deepiris] at (15.885,-.498) {\textbf{Farthest-site}};
\node[rightentry,text=deepiris] at (15.885,-.910) {\textbf{Voronoi diagram}};
\node[rightentry] at (15.885,-1.322) {Add a site for a fan};
\node[rightentry] at (15.885,-1.734) {\S\ref{sec:large}, Thm.~\ref{th:far}};
\node[leftentry,text=deepsea] at (.115,-2.695) {\textbf{Minimum spanning tree}};
\node[leftentry] at (.115,-3.107) {Pick the nearer anchor};
\node[leftentry] at (.115,-3.519) {\S\ref{sec:tree}, Thm.~\ref{th:tree}};
\node[rightentry,text=deepiris] at (15.885,-2.695) {\textbf{Upper hull}};
\node[rightentry] at (15.885,-3.107) {Fix the $x$-order \cite{hull}};
\node[rightentry] at (15.885,-3.519) {\S\ref{sec:source}, Lem.~\ref{lem:source}};
\node[leftentry,text=deepsea] at (.115,-4.198) {\textbf{Sparse overlaps}};
\node[rightentry,text=deepiris] at (15.885,-4.198) {\textbf{Hull vertices for large radii}};
\node[leftentry] at (.115,-4.788) {Recover intersecting pairs};
\node[rightentry] at (7.727,-4.788) {\S\ref{sec:unit}, Thm.~\ref{th:unit}};
\node[leftentry] at (8.273,-4.788) {\S\ref{sec:large}, Thm.~\ref{th:far}};
\node[rightentry] at (15.885,-4.788) {Does $c$ give an arc at radius $R$?};
\node[leftentry,text=deepsea] at (.115,-9.047) {\textbf{Crossings allowed}};
\node[rightentry,text=deepiris] at (15.885,-9.047) {\textbf{Condition on disjointness}};
\node[leftentry] at (.115,-9.799) {Compare ranks};
\node[leftentry] at (.115,-10.211) {\S\ref{sec:cross}, Cor.~\ref{cor:cross}};
\node[rightentry] at (15.885,-9.799) {Integrate heights};
\node[rightentry] at (15.885,-10.211) {\S\ref{sec:strip}, Thm.~\ref{th:strip}};
\begin{scope}[shift={(4.66,-0.827)},scale=0.625]
  \draw[markline] (-.036,-1.14)--(.0864,-.12)--(-.1224,.17)--(-1.32,.17)
    (-.1224,.17)--(.0238,1.03) (.0864,-.12)--(1.30,-.12);
  \node[circle,fill=sea,draw=white,line width=.64pt,inner sep=0pt,minimum size=6.14pt] at (-.1224,.17) {};
\end{scope}
\begin{scope}[shift={(6.75,-0.947)},scale=0.686]
  \coordinate (ma) at (-1,-.72);
  \coordinate (mb) at (1,-.96);
  \coordinate (mc) at (1,.72);
  \coordinate (md) at (-1,1.06);
  \fill[sea!44] (ma)--(mc)--(md)--cycle;
  \draw[soft] (ma)--(mb)--(mc)--(md)--cycle (ma)--(mc);
  \foreach \i in {ma,mb,mc,md}\node[pt] at (\i) {};
\end{scope}
\node[central,anchor=base] at (4.66,-2.016) {Voronoi};
\node[central,anchor=base] at (6.75,-2.016) {Dual};
\begin{scope}[shift={(11.34,-0.705)},scale=1.588]
  \coordinate (fa) at (.18621350,-.06823308);
  \coordinate (fb) at (.04685347,-.10010798);
  \coordinate (fc) at (-.10828694,-.07398740);
  \draw[violetline] (.565,.22790909)--(fa)--(.565,-.27705128)
    (fa)--(fb)--(fc) (fb)--(.08894737,-.5)
    (-.49,.24238739)--(fc)--(-.49,-.33894118);
  \node[circle,fill=iris,draw=white,line width=.64pt,inner sep=0pt,minimum size=6.14pt] at (fb) {};
\end{scope}
\begin{scope}[shift={(9.25,-0.809)},scale=0.707]
  \fill[iris!40] (-.43,.78)--(.33,.86)--(0,-1.10)--cycle;
  \draw[violetline] (-.86,0)--(-.43,.78)--(.33,.86)--(.92,.01);
  \draw[soft] (-.86,0)--(0,-1.10)--(.92,.01) (-.43,.78)--(0,-1.10)--(.33,.86);
  \foreach \i in {(-.86,0),(-.43,.78),(.33,.86),(.92,.01)} \node[pt] at \i {};
  \node[minus] at (0,-1.10) {};
\end{scope}
\node[central,anchor=base] at (11.34,-2.016) {Voronoi};
\node[central,anchor=base] at (9.25,-2.016) {Forced fan};
\begin{scope}[shift={(6.13,-2.892)},scale=1.082]
 \draw[soft] (-1,.37)--(-1,-.52)--(1,-.52)--(1,.37) (0,.37)--(0,-.52);
 \draw[markline] (-.46,.37)--(0,.37) (.54,.37)--(1,.37);
 \foreach \x in {-1,0,1} \node[pt] at (\x,.37) {};
 \foreach \x in {-.46,.54} \node[minus] at (\x,.37) {};
 \foreach \i in {0,...,8} \fill[ink] ({-1+\i/4},-.52) circle(.038);
 \foreach \x in {-1,0,1} \foreach \i in {1,2,3} \fill[ink] (\x,{-.52+.2225*\i}) circle(.038);
\end{scope}
\begin{scope}[shift={(9.87,-3.065)},scale=1.083]
 \draw[violetline] (-1.09,-.4)--(-.53,.38)--(.32,.59)--(1.1,-.33);
 \draw[soft] (-1.09,-.4)--(1.1,-.33);
 \foreach \i in {(-1.09,-.4),(-.53,.38),(.32,.59),(1.1,-.33)}\node[pt] at \i {};
 \foreach \i in {(-.64,-.05),(-.05,-.11),(.50,.12)}\node[pto] at \i {};
\end{scope}
\newcommand{\exposedcircles}[4]{
 \foreach \i in {1,...,#4}\fill[#2] (#1\i) circle(\rad);
 \foreach \i in {1,...,3}\draw[draw=faded!53,dash pattern=on 1.08pt off 1.56pt,line width=.51pt] (#1\i) circle(\rad);
 \foreach \i in {1,...,#4}{
  \begin{scope}
    \foreach \j in {1,...,#4}{
      \ifnum\i=\j\else
        \pgfseteorule\clip (-1.7766,-1.0152) rectangle (1.7766,1.0152) (#1\j) circle(\rad);
      \fi
    }
    \draw[draw=#3,line width=1.42pt] (#1\i) circle(\rad);
  \end{scope}
  \node[labelled] at (#1\i) {$\i$};
 }}
\begin{scope}[shift={(1.97,-5.977)}]
  \def\rad{.6486}
  \coordinate (s1) at (-1.0434,-.2679);
  \coordinate (s2) at (0,.282);
  \coordinate (s3) at (1.0434,-.2679);
  \exposedcircles{s}{tint}{sea}{3}
  \def\off{0.228943925}
  \foreach \sgn in {-1,1} \foreach \side in {-1,1}{
    \begin{scope}[shift={({\sgn*(.5217+.5499*\off*\side)},{.00705+1.0434*\off*\side})}]
      \draw[draw=rust,line width=1.11pt,preaction={draw=white,line width=2.12pt}]
        (-.08178,-.08178)--(.08178,.08178) (-.08178,.08178)--(.08178,-.08178);
    \end{scope}
  }
\end{scope}
\begin{scope}[shift={(6.023,-5.977)}]
  \draw[markline] (-1.0434,-.2679)--(0,.282)--(1.0434,-.2679);
  \foreach \i/\x/\y in {1/-1.0434/-.2679,2/0/.282,3/1.0434/-.2679}
    \node[labelled] at (\x,\y) {$\i$};
\end{scope}
\draw[arr] (3.991,-5.977)--(4.553,-5.977);
\node[central] at (1.97,-7.587) {$1\to2\to3\to2\to1$};
\node[central] at (6.023,-7.587) {$\{1,2\}\quad\{2,3\}$};
\node[ht,text=deepsea] at (1.97,-8.417) {Four switches};
\node[ht,text=deepsea] at (6.023,-8.417) {Two edges};
\newcommand{\fourdisks}[2]{
  \begin{scope}[shift={(#1,-6.074)},scale=.120]
    \coordinate (w1) at (-3,0);
    \coordinate (w2) at (0,3);
    \coordinate (w3) at (3,0);
    \coordinate (w4) at (0,1);
    \foreach \i in {1,2,3,4}\draw[draw=iris,line width=2.21pt] (w\i) circle(#2);
    \foreach \i in {1,2,3,4}\fill[lavender] (w\i) circle(#2);
    \begin{scope}
      \clip (w4) circle(#2);
      \foreach \a in {0,15,...,345}
        \draw[draw=ink,line width=1.22pt,line cap=butt] (w4) ++({\a-5}:#2)
          arc[start angle={\a-5},end angle={\a+5},radius=#2];
    \end{scope}
    \ifnum#2=4
      \pgfmathsetmacro{\joint}{(15-3*sqrt(15))/10}
      \pgfmathsetmacro{\angleend}{asin(\joint/4)}
      \draw[draw=rust,line width=1.36pt,line cap=butt] (-\joint,{3*\joint-4})
        arc[start angle={270-\angleend},end angle={270+\angleend},radius=4];
    \fi
    \ifnum#2=5
      \node[circle,fill=rust,minimum size=3.24pt,inner sep=0pt] at (0,-4) {};
    \fi
    \foreach \i in {1,2,3}\node[marker] at (w\i) {};
    \node[marker,draw=iris,fill=white,line width=.84pt] at (w4) {};
    \node[inner sep=0pt,text=ink] at (0,-.82) {$c$};
    \pgfmathsetmacro{\low}{-sqrt(#2*#2-4)}
    \coordinate (lo) at (-1,\low);
    \coordinate (hi) at (1,\low);
  \end{scope}
  \draw[guide] ([yshift=-1.65pt]lo) -- ++(0,-.033) -- ({#1-.946},-7.0153);
  \draw[guide] ([yshift=-1.65pt]hi) -- ++(0,-.033) -- ({#1+.946},-7.0153);
}
\fourdisks{9.398}{4}\fourdisks{12.048}{5}\fourdisks{14.698}{6}
\newcommand{\lowerarc}[3]{
  \begin{scope}[shift={(#1,-7.441)},scale=.946]
    \pgfmathsetmacro{\junctionx}{0}
    \ifnum#2=4 \pgfmathsetmacro{\junctionx}{(15-3*sqrt(15))/10}\fi
    \pgfmathsetmacro{\sideangle}{asin(2/#2)}
    \pgfmathsetmacro{\joinangle}{asin((3-\junctionx)/#2)}
    \pgfmathsetmacro{\capangle}{asin(\junctionx/#2)}
    \def\profileedge{(-1,{#2-1-sqrt(#2*#2-4)})
      arc[start angle={270+\sideangle},end angle={270+\joinangle},radius=#2]
      \ifnum#2=4
        arc[start angle={270-\capangle},end angle={270+\capangle},radius=#2]
      \fi
      arc[start angle={270-\joinangle},end angle={270-\sideangle},radius=#2]}
    \fill[lavender] \profileedge -- (1,.45) -- (-1,.45) --cycle;
    \draw[violetline,line cap=butt] \profileedge;
    \foreach \sgn in {-1,1}
      \draw[draw=ink,line width=.83pt,dash pattern=on 3.1pt off 1.7pt,dash phase=1.55pt]
        (0,0) arc[start angle=270,end angle={270+\sgn*asin(.992/#2)},radius=#2];
    \ifnum#2=4
      \draw[draw=rust,line width=2.31pt,line cap=butt] (-\junctionx,{3*\junctionx-1})
        arc[start angle={270-\capangle},end angle={270+\capangle},radius=4];
    \fi
    \ifnum#2=5 \fill[rust] (0,0) circle[radius=2.45pt];\fi
  \end{scope}
  \node[central,anchor=base] at (#1,-8.417) {#3};}
\lowerarc{9.398}{4}{$R=4$ (arc)}
\lowerarc{12.048}{5}{$R=5$ (point)}
\lowerarc{14.698}{6}{$R=6$ (none)}
\begin{scope}[shift={(5.981,-10.116)},scale=.887]
 \draw[soft] (-1.11,.23)--(1.09,-.59);
 \draw[markline] (-1.12,-.66)--(1.1,.29);
 \draw (.36,.78)--(1,.69);
 \node[pt] at (.36,.78) {};
 \draw[arr,draw=rust,shorten >=0pt] (.36,.626)--(.36,-.0267);
\end{scope}
\begin{scope}[shift={(10.019,-10.038)},scale=.795]
 \draw[soft] (-1.16,.56)--(1.15,.80) (-1.17,-.58)--(1.16,-.83);
 \draw[violetline] (-1,-.24)--(1.01,-.35) (-.47,.24)--(.67,.18);
 \node[pt] at (-.47,.24) {};
 \draw[arr,draw=rust,shorten >=0pt] (-.47,.068)--(-.47,-.269);
 \draw[hiddenline,dash pattern=on 2.54pt off 2.345pt,line cap=butt] (.24,-.92)--(.24,.92);
\end{scope}
\end{tikzpicture}
\caption{Read each column from top to bottom. The constructions use different inputs and work for both laws. In (a), \cite{del} gives the Delaunay search bound and \corref{del} the value bound. Marked vertices are dual to shaded triangles. In (b), the square joins all upper hull vertices. The thick arcs form the union boundaries. Crosses mark switches in (a). In (b), fix $(-3,0),(0,3),(3,0)$ and $c=(0,1)$. On the boundary the disk of $c$ gives an arc at $R=4$, only $(0,-4)$ at $R=5$ and nothing at $R=6$. We record only arcs of positive length (\secref{large}). Triple overlap has probability at most $2^{-N}$ in \thref{unit}. A common interior point has probability at least $1-2^{-N}$ in \thref{far}. The downward rays stop at the first segment they meet. In (b), we keep only drawings with pairwise disjoint segments.}\label{fig:map}
\end{figure}

%% file: transfer.tex
\FloatBarrier
\section{What must a geometric answer determine?}\label{sec:transfer}

Each triangulation in \figref{four} determines a hull. The probability of a hull sums over all triangulations with that boundary. In our reductions we can calculate the probabilities of certain local choices. How do we pass from these choices to the whole answer?

Call a list of choices a \emph{word}. Each \emph{letter} might say which of two sites is closer to a third. Replace the comparison by an \emph{ideal} test, say the sign of a linear function of the displacements. Write $X$ for the word of ideal signs and $Y$ for the geometric answer on the same displacements. Even when all tests give the right signs, one word might split into $a$ answers or one answer collect $b$ words. How much can this change the maximum probability?

\begin{lemma}\label{lem:read}
Let $a,b$ be positive integers and $w=\max_x\Pr(X=x)$. Suppose that on an event of probability at least $1-\delta$ each word gives at most $a$ possible answers and each answer comes from at most $b$ words. Then
\[
               (w-\delta)/a\le p_*\le bw+\delta .
\]
For each answer of probability $p>\delta$ some word producing it on this event has unconditional probability at least $(p-\delta)/b$. If $a=b=1$ and $w>2\delta$, a modal answer determines a word of probability at least $w-2\delta$.
\end{lemma}
\begin{proof}
A heaviest word distributes mass at least $w-\delta$ among at most $a$ answers on the event. Each answer gets at most $bw$ there and at most $\delta$ elsewhere. If $p>\delta$, at least one of its $b$ possible sources accounts for $(p-\delta)/b$ or more. For the last claim use $p=p_*\ge w-\delta>\delta$.
\end{proof}

In the three-site example of \secref{intro}, the one triangulation splits into three possible trees. If the word records the triangulation, we need $a=3$. In \figref{four}(a) and (b) the two words give the same boundary. Even on just these three drawings we need $b=2$ to predict the hull. Thus a split affects the lower bound for $p_*$ and a merger affects the upper bound. For $\delta=0$ an answer within a factor $F$ of the maximum has some source of probability at least $w/(abF)$.

There is still an algorithmic question. Can we \emph{find} such a word from the answer? We arrange $a=b=1$ on a \emph{good event} and give a polynomial-time decoder. We pay for the exceptional probability twice, once to bound $p_*$ from below and again to recover a word. We shall compare this cost first with a word probability and later with a much smaller difference of probabilities.

\asks{What would sampling tell us}
Let $\widehat p(y)$ be the frequency of answer $y$ in $m$ independent samples. Summing the variances gives $\E\sum_y(\widehat p(y)-p(y))^2\le1/m$. By Markov's inequality, with probability at least $3/4$ every frequency is within $2/\sqrt m$ of its probability, however many trees or maps are possible. An algorithm also needs sufficiently accurate samples, as in \cite[Lemma~22 and Theorem~23]{del} for Gaussian triangulations. To certify an error of at most $p_*/2$ by this bound takes $m\ge16/p_*^2$ samples, exponentially many when $p_*$ is exponentially small.

\subsection{A probability gap from an independent set}\label{sec:repeat}

Let $G$ be a simple $2$-connected planar cubic graph on $n$ vertices. Write $\alpha$ for its independence number, the maximum size of a set containing no two neighbours. Finding $\alpha$ is NP-hard on this class \cite[Theorem~4.1(a)]{mohar}. We want to make larger independent sets more likely.

For a vertex set $S$, let $h(S)$ count its internal edges. The \emph{cut} $\partial S$ consists of edges with just one end in $S$. Each vertex contributes three incidences. Each internal edge uses two. Thus $3|S|=|\partial S|+2h(S)$ and
\begin{equation}\label{eq:reward}
 |\partial S|-2|S|=|S|-2h(S).
\end{equation}
Removing a vertex with $r\ge1$ neighbours in $S$ increases the score by $2r-1$. On independent sets the score is their size. Hence only maximum independent sets score more than $\alpha-1$. The penalty for internal edges \cite[Section~4.2]{lucas} lets us use a test rewarding opposite signs \cite[Section~4]{del}.

For search we compare a wrong word with an optimum. For the value we also need the absolute scale. Suri et al.\ \cite[Lemma~7 of the full version]{suri} repeat independent copies to amplify a constant gap. Park and Darwiche \cite[Theorem~8 and Appendix~A]{park} amplify an inverse polynomial gap and separate the values. Here we must also allow for geometric errors.

In one copy of the tests for $G$, think of $BD_j$ as the probability we aim for at score $j$. Search compares levels $\alpha-1$ and $\alpha$. To decide whether $\alpha\ge s$ we can use the midpoint between levels $s-1$ and $s$ without knowing $\alpha$.

\begin{lemma}\label{lem:repeat}
For one copy of $G$, suppose the largest word probability $w$ satisfies
\begin{equation}\label{eq:copy}
 B(D_\alpha-g/8)\le w\le B(D_\alpha+g/8),\qquad D_j=d+jg.
\end{equation}
A polynomial-time decoder returns an independent set or reports failure. Assume every word failing to give a maximum independent set has probability at most $B(D_{\alpha-1}+g/8)$. The rationals $B,d,g$ are computable in polynomial time, with $B>0$, $g\ge n^{-u}$ for a constant $u$, and $1/2\le D_j\le2$ for $-1\le j\le n$.

For every fixed integer $J\ge1$ suppose we can realize $k=n^J$ independent copies in polynomial time with $kn\le N\le kn^v$ sites and at most $2^{cN/k}$ words per copy. The constants $u,v,c$ are independent of $J$. Except on an event of probability at most $2^{-N^2}$, the tuple determines the full answer and is recoverable in polynomial time from any allowed representation. Then both factor bounds of \secref{model} hold.
\end{lemma}
\begin{proof}
There are at most $2^{cN}$ tuples of words. By independence a heaviest tuple has probability $w^k\ge 2^{-cN}$. We may decode every copy and keep a largest independent set among those returned. How likely is a tuple on which this procedure fails? In each copy the difference between the maximum probability and that of any failing word is at least
\[
 B\big[(D_\alpha-g/8)-(D_{\alpha-1}+g/8)\big]=3Bg/4\ge wg/4,
\]
where $w\le 3B$. For failure in the tuple, \emph{every} copy must fail. Thus each such tuple has probability at most $w^k(1-g/4)^k$. We only need an upper bound for an individual tuple. Many tuples could fail.

Fix $0<\varepsilon<1$ and put $F=2^{N^{1-\varepsilon}}$. Choose $J$ with $J-u>(J+v)(1-\varepsilon)$. Then $kg\ge n^{J-u}$ grows faster than $N^{1-\varepsilon}\le n^{(J+v)(1-\varepsilon)}$. Hence $(1-g/4)^k\le e^{-kg/4}=o(1/F)$. Write $\delta=2^{-N^2}$. Since $w^k\ge 2^{-cN}$ we have $\delta=o(w^k/F)$. By \lemref{read} an answer of probability $p\ge p_*/F$ has, for large $n$, a decoded tuple of probability at least
\[
           p-\delta\ \ge\ (w^k-\delta)/F-\delta
                \ =\ (1-o(1))w^k/F .
\]
This is more than any tuple failing in all copies can have.

For the value, consider the question $\alpha\ge s$ with $1\le s\le n$. Compare $w^k$ with
\[
       q_0=\big[B(D_s-g/2)\big]^k .
\]
If $\alpha\ge s$, then $w/B$ exceeds the midpoint $D_s-g/2$ by at least $g/2-g/8=3g/8$. Otherwise it falls short by at least as much. Dividing by the midpoint, which is positive and at most two, gives a relative gap of at least $3g/16>g/8$. In the two cases we obtain
\[
 \frac{w^k}{q_0}\ge(1+g/8)^k>4F
 \quad\text{or}\quad
 \frac{w^k}{q_0}\le(1-g/8)^k<1/(4F)
\]
for large $n$, since $kg$ dominates $\log F$ and $g\le 1$. The good event gives $|p_*-w^k|\le\delta=o(w^k)$. Thus $q=q_0$ satisfies the promise in \secref{model}. Raising the rational midpoint times $B$ to the $k$th power multiplies its bit length by at most $k$ up to rounding. For bounded $n$ solve the source directly and use fixed large instances with known answers, for example prisms with $s=1$ or $s=n$.
\end{proof}

Choose a subset of the $n$ vertices uniformly. Append a bit which is one with probability $(1+j/n)/2$ for an independent set of size $j$, and $1/2$ otherwise. Recording all $n+1$ bits gives $B=2^{-(n+1)}$, $d=1$, $g=1/n$ and zero error. We must obtain this gain from geometry alone. Much smaller gains need care, since $(1+2^{-n})^{n^{100}}\to1$.

\subsection{From ideal tests to uncertain sites}\label{sec:precision}

Draw at a convenient scale and add $\sigma Z_i$ at site $i$. Dividing all centres and lengths by the positive rational $\sigma$ restores the model of \secref{model}. We explain the precision needed for \lemref{repeat}.

Except on an event of probability at most $N e^{-N^4/2}$ we have $\|Z_i\|\le N^2$ for every site. Indeed, the disk lies in this box and a standard planar Gaussian leaves a disk of radius $r$ with probability $e^{-r^2/2}$ by polar integration. Put $\eta=2^{-N^3}$. Suppose the coefficient vector $b$ of one site in a linear test has norm at least a fixed $c>0$. Condition on all \emph{other sites}. The remaining test is a constant plus $b\cdot Z_i$. Its density is bounded by $\|\phi\|_\infty/c$ under either law. Fixing also the perpendicular coordinate of the same disk displacement could leave an arbitrarily short chord and an arbitrarily large density.

A test with error at most $\eta$ can give a wrong sign only if its ideal value lies within $\eta$ of zero. With $M$ tests the total cost, including displacements outside the box, is bounded by
\[
          Ne^{-N^4/2}+2M\eta\|\phi\|_\infty/c<2^{-N^2}
\]
for polynomial $M$ and large $N$. The union bound allows the tests to share sites.

Our comparisons are polynomial signs of bounded degree in constantly many rational coordinates. Clearing denominators bounds nonzero magnitudes below by $2^{-\poly(N)}$ for inputs of polynomial bit length. The coefficients give derivative bounds $2^{\poly(N)}$ in a unit neighbourhood. Thus a dyadic $\sigma$ of polynomial bit length preserves all strict signs on the \emph{displacement box} $\|Z_i\|\le N^2$ for all $i$. At a deliberate tie divide the change by $\sigma$. We check the coefficient bound above for the linear term. Shrinking $\sigma$ makes the remainder smaller than any fixed fraction of $\eta$.

To avoid unintended ties, consider $l$ nonzero polynomials of degree at most $a$. Choose the parameters successively in their allowed rational intervals. Expand each polynomial in the later variables and take one nonzero coefficient in the current parameter. Together they have at most $al$ roots, so one of $al+1$ equally spaced interior values works. Here $a,l$ are polynomially bounded and each polynomial is sparse or uses constantly many variables, giving polynomial bit cost.

\subsection{Computing a small probability to relative accuracy}\label{sec:round}

The scale $\sigma$ makes the geometric error exponentially small. Integrating on a grid that fine would cost too much. For the first reduction it suffices to control the error for every word relative to the probability of the \emph{heaviest} word. How can locality help?

\begin{lemma}\label{lem:local}
Couple each independent random input with a replacement, independently across inputs. Each of $m$ binary tests is a measurable function of a subset of inputs. Its replacement is measurable in the corresponding new inputs. If each test shares inputs with at most $d$ others and changes with probability at most $\xi$, the change in probability of \emph{any} word is at most
\[
            \big[(1+2^{d+1}\xi)^m-1\big]\,w,
\]
where $w$ is the maximum word probability before replacement.
\end{lemma}
\begin{proof}
Fix a word $z$. We can lose or gain mass only if the two words differ and at least one equals $z$. On such an outcome choose a maximal collection $J$ of changed tests with disjoint inputs. Delete the tests of $J$ and every test sharing an input with them. Any other change could have been added to $J$, so the two words agree with $z$ on all surviving tests.

Now fix a candidate $J$ of size $j\ge1$. Bound the probability of two necessary events. First, all tests in $J$ change, an event of probability at most $\xi^j$. Second, the \emph{original} word agrees with $z$ on the surviving tests. At most $(d+1)j$ signs have been deleted, so at most $2^{(d+1)j}$ original words meet this condition. Their total probability is at most $2^{(d+1)j}w$.

The second event uses none of the input pairs read in the first. Thus we may multiply the two bounds. We have avoided conditioning on the choice of $J$, which could destroy independence. Even for infinitely many inputs one can group the pairs by the subset of tests reading them, giving at most $2^m$ independent groups. Summing the product over at most $\binom mj$ candidates for each $j\ge1$ gives the stated bound.
\end{proof}

For fixed $d$ and $m\xi=o(1)$ this costs only $O(m\xi)w$. We shall use it for linear tests on a bounded number of sites, with bounded coefficients and at least one coefficient bounded away from zero. Take a large integer $R$ and put $\xi=1/R$. Tile $[-2R,2R)^2$ by squares of side $R^{-5}$. Use the lower left corner $z$ of each square. For the disk, keep the corners with $\|z\|\le1-2R^{-5}$ and give them equal weights. The omitted layer has area $O(R^{-5})$.

For the Gaussian we can avoid integrating on each square. Give $z$ weight
\[
 \left(1+\frac{u}{R^8}\right)^{-R^8},
 \qquad u=\|z\|^2/2+1/(8R).
\]
Its logarithm is $-u+O(R^{-4})$ since $u=O(R^2)$. Within a square the squared norm varies by $O(R^{-4})$. For large $R$ the shift $1/(8R)$ dominates both errors. We get a lower bound on the unnormalized density throughout the square with relative error $O(1/R)$. The discarded tail is smaller. The $16R^{12}$ weights are rational with bit length polynomial in $R$. Normalize by their sum.

For either law the retained squares carry mass $1-O(\xi)$. Normalizing the weights changes their relative accuracy by at most $O(\xi)$. Couple the laws by matching the smaller of the two masses in each square. The unmatched probability is $O(\xi)$. On a match a linear test moves by $O(\xi)$, even if we round its coefficients within $\xi^2$, since $\xi^2 R=\xi$. The projection density bound therefore gives a change of sign with probability $O(\xi)$, with grid ties settled either way. This also works for projections from separate sites.

For instance, to allow error $w/n^s$ on $m$ tests of bounded dependence, we may take $R=mn^{s+1}$ for fixed positive integer $s$ and large $n$. Each site then has polynomially many possible values. We may clear all denominators of its weights by multiplying them, since their bit lengths add. For a sum of probabilities of grid configurations, a common denominator is the product of these site denominators. Its bit length is still polynomial. It remains to sum without enumerating all configurations. We do this on cycles for Delaunay triangulations and on paths for trees and disks.

%% file: delaunay.tex
\section{The maximum probability of a Delaunay triangulation}\label{sec:del}

Comparing two words cancels their common probability scale \cite[Theorems~4 and~21]{del}. A threshold test needs that scale. We use the cells and probability expansion from that paper and compute the missing factor at each vertex of $G$.

Record a triangulation by its labelled triangles. For an ordinary Voronoi diagram keep incidences among labelled cells, vertices, edges and rays, up to reflection.

\begin{corollary}\label{cor:del}
The factor bound for the value holds for the labelled Delaunay triangulation. Both factor bounds hold for the ordinary labelled Voronoi diagram.
\end{corollary}
\begin{proof}
At the transition between \figref{four}(a) and \figref{four}(b), four sites lie on an empty circle. Call the quadrilateral a \emph{cell}. Its incircle determinant vanishes. For almost every draw the sign of the first variation selects the diagonal for all sufficiently small $\sigma$. We need many such cells, with control of which pairs share a site.

\props{The layout we use from \cite{del}}
Given $G$, Lemma~5 of that paper gives a cycle of tangent unit circles for each vertex and one more circle, a \emph{bridge}, for each edge. The bridge touches one circle of each incident cycle. The points of contact become shared sites. Each of the $m=\poly(n)$ circles carries four rational sites, at least one private to that cell. By Lemma~6 of the same paper we can place $k$ separated copies and complete the drawing in polynomial time. There are $km\le N\le12km+4$ sites. The hull is a triangle and the only nontriangular Delaunay faces are the $km$ cells.

Why do the diagonals specify the \emph{whole} answer? Keep the strict tests of Lemma~7 there. They preserve the hull, the fixed triangles, the convexity of every cell and the exclusion of outside sites from all four circles through triples of its vertices. Either choice gives two empty triangles in the cell. Together with the fixed triangles these already account for all $2N-5$ bounded faces. Conversely, looking for a specified diagonal recovers the choice.

We use the layout before the final perturbation and choose the noise scale by \secref{precision}. In each cell the fourth site $D$ is private. Its outward radial displacement has coefficient $-1$ in the normalized first variation \cite[Eq.~(2)]{del}. This gives the density bound under either law. Thus all choices and the triangulation determine each other except with probability at most $2^{-N^2}$.

\props{The two scales}
We use the notation of \cite[Eqs.~(3)--(4)]{del}. For a cycle cell $i$ and its predecessor $i^-$, the test is the sign of
\[
        a_i U_i+b_i U_{i^-}+c_i V_i-Q_i+\theta_i .
\]
Distinct variables are independent radial projections at distinct sites. Opposite outward normals at a contact let us use one projection for both cells. Cell $i$ shares $U_i$ with its successor. Only $i$ uses $Q_i$. A bridge joining cells $i$ below and $j$ above uses $V_i,V_j$ in the test
\[
                  a' U'+b' V_i-c' V_j-Q'.
\]
Use $t$ for cycles and $t'$ for bridges in \cite[Table~1 and Eq.~(1)]{del}, with $t'=t=m^{-10}$. The coefficients $a,b,c$, including the primed ones, are positive, with $a=1+O(t)$, $b=\Theta(t)$ and $c=O(t)$, of order $t$ at bridge contacts. Each $V_i$ enters at most one bridge. One \emph{designated} cell on each cycle, away from bridges, has shift $\theta_i=-\lambda$ of size $O(t^2)$, chosen below. Other shifts vanish. Adjacent cycle tests share a variable with weights of orders one and $t$. A bridge and its neighbour share one with both weights of order $t$ (\figref{scales}).
\input{fig-scales}

At zero shift the expected products of a bridge sign with the lower and upper cycle signs are $w_B$ and $-w_C$, the same at all bridges. Put $W=\min(w_B,w_C)$.

The two quantities controlling the expansion in \cite[p.~28 and Lemma~13]{del} reduce here to
\[
 A=\E\min(t|U|,1)=\Theta(t),\qquad
 H=\E\big[\min(t|U|,1)^2\big]=\Theta(t^2).
\]
Restrict to $1/4<|U|<1/2$ for the lower bounds and use the first two moments for the upper bounds. The symmetric bounded projection density and the coefficient bounds above give $w_B,w_C=\Theta(H)$ by that lemma.

Let $M(\lambda)$ be the probability that the unshifted designated test lies in $[-\lambda,\lambda]$, for $\lambda\ge0$. This is the restriction of the odd function $M$ in \cite[Eq.~(8)]{del} to $\lambda\ge0$. Fix all projections except $Q_i$. Its bounded density makes $M$ Lipschitz. With constant probability the other projections are small enough that this density stays bounded below throughout the interval of length $2\lambda$, for small $\lambda$. Thus $M(\lambda)=\Theta(\lambda)$. Choose a rational $\lambda$ with
\[
                        M(\lambda)=2W+O(t^4).
\]
Indeed $M(0)=0$ and $M(t)>2W$ for small $t$. Some multiple of $t^4$ in $[0,t]$ therefore works. Estimate $M$ on these multiples and the two bridge correlations by the grid of \secref{round} with $R=t^{-5}$. Each uses constantly many projections. A sign product changes only if one of its signs changes, so all estimates have error $O(t^5)$. Minimizing the estimated discrepancy preserves the $O(t^4)$ bound. This gives $\lambda=\Theta(t^2)$, small compared with $A$. Moving $D$ outwards by $\sigma\lambda$ adds $-\lambda$ to the test.

\props{Where the common term enters}
Let $\pi_v(\pm)$ be $2^{|C_v|}$ times the probability that all signs on cycle $C_v$ are $\pm$, with the chosen shift and no bridge constraints. Assign sign $x_v$ to cycle $C_v$ and $y_e$ to bridge $e$. The only shifts are on designated cells, $\lambda\le A$ and $mA=o(1)$. Thus the uniform expansion in \cite[Lemma~14, Eqs.~(21)--(23)]{del} applies. Its remainder $O(m^2 AH)$ is $O(m^2t^3)$. The word probability is $2^{-m}$ times
\[
 \prod_v\pi_v(x_v)+\sum_{e=uv} y_e(w_B x_u-w_C x_v)+O(m^2 t^3),
\]
where $u$ is below $v$. The same lemma gives $\pi_v(\pm)=1+O(|C_v|t)$ and
\[
          \pi_v(+)-\pi_v(-)=-2M(\lambda)+O(|C_v|t\lambda).
\]
To see the sign, the unshifted test lies in $(0,\lambda)$ with probability $M(\lambda)/2$ by symmetry. The shift reverses its sign there, giving mean $-M(\lambda)$. Its contribution changes sign between the two constant words.

Start with all cycles negative and switch those in $S$ to positive one at a time. At each step the other factors have product $1+O(mt)$. Thus the change per step is $-4W+O(mt^3)$ and the total change is $-4W|S|+O(m^2t^3)$. The bridge signs can be chosen separately in the displayed sum. For example, if both ends are positive, maximizing over $y_e$ gives $|w_B-w_C|$. Changing just the upper end gives $w_B+w_C$. Negating both ends leaves each maximum unchanged. Thus a cut edge gains
\[
                w_B+w_C-|w_B-w_C|=2\min(w_B,w_C)=2W.
\]
This explains the choice $M(\lambda)\simeq2W$. We need to charge twice this gain for selecting a vertex. The uniform error bound also holds after maximizing over the bridges. Combining $2W|\partial S|-4W|S|$ by \eqref{eq:reward} gives
\[
     C+2W(|S|-2h(S))+O(m^2t^3),\qquad
     C=\prod_v\pi_v(-)+|E(G)|\,|w_B-w_C| .
\]
The common term $C$ can be much larger than the gain $2W$ per unit of score. We need $C$ to error $o(W)$.

Why may we use a single sign per cycle? For arbitrary signs $s_i$, the leading cycle factor is $1+\sum_{i\in C_v}\kappa_i s_i s_{i^-}+O(|C_v|^2t^2)$ with $\kappa_i=\Theta(t)>0$ \cite[Eqs.~(19), (21)--(22) and Lemma~14]{del}. The shift contributes only to the error term. Making a nonconstant cycle constant repairs at least two disagreements. We gain $\Omega(t)$, since the other cycle factors have product $1+o(1)$ and all bridge terms and errors together cost at most $O(m^2t^2)=o(t)$.

\props{Evaluating a cycle}
Consider the all-negative word on a cycle of length $d$. By Lemma~14 of that paper \emph{every} word on the cycle has probability $O(2^{-d})$. Each test shares inputs only with its two neighbours there. Thus the grid with $R=t^{-6}$ and \lemref{local} give error $O(dt^6)$ even after multiplication by $2^d$.

Number the cells from $1$ to $d$ and put $U_0=U_d$. Let $\omega_i(y)$ be the grid mass of $U_i=y$. Given $U_{i-1}=x$ and $U_i=y$, sum over $V_i,Q_i$ to get the probability $H_i(x,y)$ of the required sign. We may sum over $V_i$ locally because no bridge constraint enters $\pi_v$. Set
\[
 A_i(x,y)=H_i(x,y)\omega_i(y),\qquad
 F_1(x,y)=A_1(x,y),\qquad
 F_{i+1}(x,z)=\sum_y F_i(x,y)A_{i+1}(y,z).
\]
Each column index supplies the mass of one variable. The last index must equal the initial one, so $2^d\sum_x F_d(x,x)$ estimates $\pi_v(-)$. Summing over the initial index any earlier would open the cycle. Since $R=m^{60}$, the number of entries and the cost per entry are polynomial. With a common denominator $d_0$ for grid masses we may use $d_0^\ell$ after $\ell$ variables.

Use hats for rational estimates. The cycle product error is $O(mt^6)$ since in replacing one factor at a time the remaining product is $1+o(1)$. The bridge estimates have error at most $O(t^4)$ each. Since $2h(S)\le3|S|$, every score $j$ lies between $-2n$ and $n$. In units of $2^{-m}$ the error at any such score is at most
\[
 O(m^2t^3)+O(mt^6)+O((|E(G)|+n)t^4)=o(W),
\]
as $m^2t\to0$ and $W=\Theta(t^2)$. Thus take $B=2^{-m}$, $g=2\widehat W$ and $D_j=\widehat C+jg$ in \lemref{repeat}. The error is below $g/8$ for large $n$. We have $g=\Theta(t^2)$, $D_j=1+o(1)$ and $2^m\le 2^{N/k}$ words per copy. Read the positive cycles and check independence, rejecting nonconstant cycles. A wrong constant choice scores at most $\alpha-1$, and repairing even one nonconstant cycle gains more than a unit of score. This proves the value bound.

For $N\ge3$ each triangle gives a Voronoi vertex, a shared side an edge and a boundary side a ray. Orient one triangle. Its neighbour traverses their shared side backwards. The triangle adjacency graph is connected, fixing all cyclic orders up to reflection. Conversely the incident labels give all triples. This transfers both the value bound and the search bound of \cite[Theorems~4 and~21]{del}.
\end{proof}

The finite second moment gives $H\le t^2\E U^2$. Thus even with $t'=t$ the bridge gain is quadratic in $t$ and the cycle gain linear. Can ranks alone suffice?

%% file: fig-scales.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\tikzset{
  signcell/.style={draw=ink,circle,fill=white,minimum size=13pt,inner sep=0pt},
  bridgecell/.style={draw=iris,rectangle,fill=lavender,minimum size=13pt,inner sep=0pt}}
\begin{scope}[shift={(1.26,0)}]
  \ftitle{1.70}{4.76}{(a) One cycle, gain of order $t$}
  \node[anchor=base] at (1.70,4.15) {Change only the top sign};
  \foreach \i/\pos/\topsign/\ndisagree in {0/0/-/2,1/3.40/+/0}{
    \begin{scope}[shift={(\pos,2.30)}]
      \ifnum\i=0
        \node[text=deeprust,inner sep=0pt] at (-.479,1.238) {$i$};
        \node[text=deeprust,inner sep=0pt] at (.479,1.238) {$j$};
        \draw[draw=apricot,line width=5.8pt] (45:1.09)--(90:1.09)--(135:1.09);
      \else
        \draw[draw=tint,line width=5.8pt] (45:1.09)--(90:1.09)--(135:1.09);
      \fi
      \draw[markline] (135:1.09) \foreach \k in {4,...,9}{--({45*\k}:1.09)};
      \ifnum\i=0
        \draw[draw=rust,line width=1.58pt,line cap=butt,dash pattern=on 2.2pt off 1.8pt,dash phase=1.24pt]
           (45:1.09)--(90:1.09)--(135:1.09);
        \node[signcell,draw=rust,fill=apricot,line width=1pt] at (90:1.09) {$\topsign$};
      \else
        \draw[markline] (45:1.09)--(90:1.09)--(135:1.09);
        \node[signcell,draw=sea,fill=tint,line width=1pt] at (90:1.09) {$\topsign$};
      \fi
      \foreach \k in {3,...,9}
        \node[signcell] at ({45*\k}:1.09) {$+$};
      \node[anchor=base] at (0,-2.07) {$\ndisagree$ disagreements};
    \end{scope}
  }
  \draw[arr,line width=.95pt] (1.41,2.3)--(1.99,2.3);
  \node[anchor=base] at (1.70,-.37) {Leading gain $\boldsymbol{2\kappa_i+2\kappa_j}$};
\end{scope}
\ftitle{11.08}{4.76}{(b) One bridge, gain of order $t^2$}
\node[anchor=base] at (11.08,4.15) {$\max_{y_e=\pm1}y_e(w_Bx_u-w_Cx_v)=|w_Bx_u-w_Cx_v|$};
\begin{scope}[shift={(7.08,0)}]
  \foreach \y/\var in {1.09/u,3.51/v}{
    \draw[markline] (-.51,\y)--(.51,\y);
    \foreach \x in {-.83,-.72,-.61,.61,.72,.83} \fill[sea] (\x,\y) circle (.70pt);
    \node[signcell,minimum size=17pt] at (0,\y) {$x_\var$};
  }
  \draw[draw=iris,line width=1.05pt] (0,1.40)--(0,3.20);
  \node[bridgecell,minimum size=17pt] at (0,2.30) {$y_e$};
  \node[anchor=east,inner sep=0pt] at (-.10,1.67) {$+w_B$};
  \node[anchor=east,inner sep=0pt] at (-.10,2.94) {$-w_C$};
\end{scope}
\begin{scope}[shift={(8.26,0)}]
  \foreach \x/\rel in {1.00/>,3.85/=,6.70/<}
    \node at (\x,3.58) {\ifdim\x pt>6pt$\boldsymbol{w_B\rel w_C}$\else$w_B\rel w_C$\fi};
  \node[text=deepiris] at (1.00,3.06) {$y_e=\boldsymbol{x_u}$};
  \node[text=deepiris] at (3.85,3.06) {$y_e\in\boldsymbol{\{x_u,-x_v\}}$};
  \node[text=deepiris] at (6.70,3.06) {$y_e=\boldsymbol{-x_v}$};
  \draw[soft] (.03,2.543)--(7.65,2.543)
    node[midway,fill=white,inner xsep=6pt] {Algebra only\enspace $w_B=\boldsymbol{2s}<w_C=\boldsymbol{3s}$};
  \node[anchor=west,inner sep=0pt] at (.05,1.997) {Opposite signs};
  \node[anchor=west,inner sep=0pt] at (.05,.83) {Same sign};
  \fill[tint] (2.54,1.727) rectangle (5.54,2.267);
  \fill[lavender] (5.54,1.727) rectangle (7.54,2.267);
  \fill[pattern=north east lines,pattern color=iris!32] (5.54,1.727) rectangle (7.54,2.267);
  \draw[draw=sea,line width=.8pt] (2.54,1.727) rectangle (5.54,2.267);
  \draw[draw=iris,line width=.9pt] (5.54,1.727) rectangle (7.54,2.267);
  \draw[draw=iris,line width=1.4pt,line cap=butt] (5.54,1.727)--(5.54,2.267);
  \node at (4.04,1.997) {$w_C=3s$};
  \begin{scope}[shift={(5.54,1.997)},xscale=1]
    \draw[draw=iris,line width=1.32pt,line cap=butt] (0,0) -- (1.865,0);
    \fill[iris] (2,0)--(1.728,.090)--(1.788,0)--(1.728,-.090)--cycle;
  \end{scope}
  \path (5.54,1.997)--(7.54,1.997) node[midway,fill=white,inner sep=1.85pt,text=black] {$+2s$};
  \fill[tint] (2.54,.56) rectangle (3.54,1.10);
  \draw[draw=sea,line width=.8pt] (2.54,.56) rectangle (3.54,1.10);
  \draw[draw=iris!80!white,line width=.83pt] (5.54,.83)--(5.54,1.727);
  \draw[draw=iris,line width=1.4pt,line cap=butt] (5.54,.56)--(5.54,1.10);
  \begin{scope}[shift={(5.54,.83)},xscale=-1]
    \draw[draw=iris,line width=1.32pt,line cap=butt] (0,0) -- (1.865,0);
    \fill[iris] (2,0)--(1.728,.090)--(1.788,0)--(1.728,-.090)--cycle;
  \end{scope}
  \path (5.54,.83)--(3.54,.83)     node[midway,fill=white,inner sep=1.85pt] {$-2s$};
  \node at (3.04,.83) {$s$};
  \draw[soft] (3.54,1.169)--(3.54,1.632) (7.54,.56)--(7.54,1.632);
  \draw[draw=iris,line width=1.03pt,line cap=butt] (3.54,1.42)--(7.54,1.42);
  \node[anchor=east,inner sep=0pt,text=ink] at (3.302,1.42) {Gain $\boldsymbol{2w_B=4s}$};
  \node[anchor=base] at (3.54,.17) {$|w_C-w_B|=s$};
  \node[anchor=base] at (6.158,.17) {$w_C+w_B=5s$};
\end{scope}
\node[anchor=base] at (11.08,-.37) {$(w_B+w_C)-|w_B-w_C|=\boldsymbol{2\min(w_B,w_C)}$};
\end{tikzpicture}
\caption{Scale probabilities by $2^m$. In (a), we shorten the cycle. To first order, edge $i$ contributes $\kappa_i=\Theta(t)$ times its sign product. It gains $2\kappa_i$, and $j$ gains $2\kappa_j$. In (b), the table allows any positive weights. Both have order $t^2$ in the reduction. The bars use abstract weights $2s,3s$ with $s>0$. Add or subtract the hatched $2s$. If $w_B=w_C$, opposite signs force $y_e=x_u=-x_v$ and equal signs allow either choice.}\label{fig:scales}
\end{figure}

%% file: ranks.tex
\section{Rewarding a cut by ranks}\label{sec:ranks}

How can an endpoint above two segments reward a cut? First we represent \eqref{eq:reward} by comparisons of heights. Then we realize each comparison by a short vertical ray. We need not record the order of the crossings along the segments.

\subsection{A choice at a vertex and a test on an edge}\label{sec:stars}

Orient each edge of a graph towards its higher endpoint, using independent vertical displacements as heights. Their common law is continuous. The $k!$ orders of $k$ vertices are equally likely, so an orientation has probability equal to its number of \emph{linear extensions} (orders respecting the arrows) divided by $k!$. Iriarte asks for a most likely orientation and characterizes the maximizers on connected comparability graphs \cite[Section~1 and Theorem~3.7 of the author version]{iriarte}. We want one that reveals a maximum independent set of another graph.

Take one star centre for each vertex of $G$ and one more centre $r$. For each edge join its centres by a path $u,P,Q,v$ with two new private vertices. Join each vertex centre to $r$ by two more such paths. Selecting a vertex will cost two units. There are $t=7n/2$ paths. Give each centre $m=64t^2$ private leaves. A word specifies all edge directions.

The centre of a star is \emph{low} if it lies below all its leaves and \emph{high} if it lies above all of them. Each event has probability $1/(m+1)$. A specified set of $i$ leaves below the centre and the others above it has probability
\[
              \frac{1}{(m+1)\binom mi}.
\]
Thus a \emph{mixed} star, neither low nor high, loses a factor of at least $m$. With all stars low or high, select the vertices whose centres have the same state as $r$. If $j$ paths join equal states, then
\begin{equation}\label{eq:stars}
       t-j=|\partial S|+2(n-|S|)=2n+|S|-2h(S).
\end{equation}
Each path between unlike states earns one unit on the left. For a selected vertex the two paths to $r$ earn nothing. We now need a probability cost for paths joining equal states.

Fix the extreme state of each star and fix the middle comparison on every path. These events use disjoint values and have joint probability
\[
          B=(m+1)^{-(n+1)}2^{-t}.
\]
The two \emph{outer} comparisons are \emph{natural} when low centres lie below their private neighbours and high ones above. For a low centre it is harder to be below the smaller of $P,Q$. Reverse heights at a high centre. Equal states force one hard test. Opposite states allow two easy ones.

Why fix the middle comparison? In \figref{ranks} write $U$ for each of the four ranks occupied by the star at $u$ and $V$ for those at $v$. In both \figref{ranks}(a) and \figref{ranks}(b) the two outer tests pass with probability $(4/5)^2=16/25$ before we order $P,Q$. A word fixes a row, at cost $1/2$. In \figref{ranks}(a) symmetry gives $16/25$ in each row. In \figref{ranks}(b) the better row, $Q<P$, gives $2731/3150$ by the count in the caption. Paths sharing a centre need not pass independently. We bound the cost of the hard tests together.
\input{fig-ranks}

\begin{lemma}\label{lem:ranks}
The word probabilities satisfy the one-copy bounds of \lemref{repeat} with this $B$ and
\[
 D_\ell=1-2(t-2n-\ell)/m,\qquad g=2/m.
\]
\end{lemma}
\begin{proof}
Fix the extreme states and middle comparisons. Interleave one star and a private pair as in \figref{ranks}(c). The $\binom{m+3}2$ choices of slots for the ordered pair are equally likely. At a low centre a hard test fails if the first slot goes to the pair, with probability $2/(m+3)$. An easy one fails if the first two do, with probability $2/((m+3)(m+2))$. Reverse the order at a high centre.

Choose two easy tests wherever possible. There remain $j$ hard tests and at most $2t$ easy ones. The union bound gives conditional probability at least $1-2j/m-4t/m^2$ for all natural comparisons.

For an upper bound allow any middle directions and retain one hard test on each path joining equal states. Assign its private pair to the centre being tested. For example, if a low centre receives two pairs, it must be below the smaller member of \emph{each} pair. This is just the event that the centre is still lowest after four heights have been added. Its probability, conditional on being lowest in its star, is
\[
         \frac{1/(m+5)}{1/(m+1)}=\frac{m+1}{m+5}.
\]
Fixing the two middle directions preserves this ratio. Swapping names within either pair leaves both minimum events unchanged. The same reasoning with maxima applies at a high centre.

Now the enlarged stars are disjoint. Write $d_i$ for the number of pairs received by centre $i$. Multiplying over centres gives the upper bound
\[
 \prod_i\frac{m+1}{m+1+2d_i}
 \ \le\ \frac{m+1}{m+1+2j}
 \ \le\ 1-\frac{2j}{m}+\frac{2j(1+2j)}{m^2}.
\]
For the first inequality expand $\prod_i(1+2d_i/(m+1))$ and keep the constant and linear terms, using $\sum_i d_i=j$. Both errors are below $g/8=1/(4m)$ since $j\le t$ and $m=64t^2$.

A word with a mixed star has probability at most $B/m$. With extreme stars a reversed natural comparison gives at most $2B/(m+3)$. Reject both cases. Otherwise read $S$ by comparing states with $r$ and check independence. By \eqref{eq:stars}, $t-j=2n+\alpha$ precisely for maximum independent sets. Also $1/2\le D_{-1}\le D_n\le1$.
\end{proof}

\props{Why use stars}
For unrestricted graphs both bounds follow from known results. On $n$ vertices let $\chi$ be the chromatic number, $\alpha$ the independence number and $b$ the width of the reachability order of an acyclic orientation of probability $p$. Then
\[
     n!\,p_*\ge n!/\chi^n,\qquad n!\,p\le b^n,\qquad b\le\alpha .
\]
See \cite[Corollary~4.4 and proof of Theorem~4.11]{iriarte} for bounds using $\chi$ and $\alpha$. Stably sort a permutation by a proper $\chi$-colouring. All sorted lists give the same orientation. The original colour sequence recovers the permutation by taking the next vertex of each indicated colour. There are at most $\chi^n$ preimages. Conversely, when building an extension the available vertices form an antichain, hence an independent set. At each step record the index of the next vertex among these at most $b$ choices in label order.

We need an intermediate promise in Zuckerman's proof \cite[Theorem~1.2, p.~118]{zuckerman}. Take exponent $1/8$ there and call the output size $n$. In the yes case the fractional chromatic number is at most $n^{1/8}$. In the no case the proof first bounds $\alpha$ by $n^{1/8}$ and then deduces a lower bound on the fractional chromatic number. It is the bound on $\alpha$ itself that we use.

In the first case a fractional colouring gives weights on independent sets of total at most $n^{1/8}$. The sets containing each vertex have weight at least one. With $r$ vertices still uncoloured, their weighted count is at least $r$, so one set contains at least $rn^{-1/8}$ of them. Repeatedly colour and remove such a set. After $a$ steps at most $n(1-n^{-1/8})^a$ vertices remain. Thus $\chi=O(n^{1/8}\log n)\le n^{1/4}$ for large $n$.

It follows that $p_*\ge n^{-n/4}$ in the first case and $p_*\le(e/n^{7/8})^n$ in the second, since $n!\ge(n/e)^n$. The threshold $n^{-\lceil n/2\rceil}$ separates them even with factor $2^n$. For search, in the first case $p\ge p_*/2^n$ gives $b\ge(n!\,p)^{1/n}\ge n^{3/4}/(2e)$. In the second $b\le n^{1/8}$. Compute $b$ by bipartite matching on the transitive closure using Dilworth's theorem.

Use $k=n^J$ copies in \secref{cross}. Raise the threshold to the $k$th power for the value. For search, if all copies in the first case miss the width bound, their joint probability is below $p_*^k/2^{kn}$. Since $N=O(kn^2)$, choosing $J+1>(J+2)(1-\varepsilon)$ gives $F=o(2^{kn})$ as in \lemref{repeat}. The stars let us start with planar cubic graphs and recover the optimum itself from local comparisons.

\subsection{A downward ray from each endpoint}\label{sec:cross}

Every comparison at a vertex must use the same height. A point on a segment depends on both endpoints. Extending the segment far to the right makes the influence of the right endpoint negligible. Flattening the slopes suppresses the effect of horizontal displacements.

An endpoint's \emph{downward target} is the first other segment hit vertically below it, or none. For the full map use the vertical decomposition, called the trapezoidal diagram in \cite[Section~1.1]{clark}. Split at the crossings, retain segment and endpoint names, and extend vertical walls in both directions from endpoints and crossings. Keep the orders of incidences along segments and at infinity.

\begin{corollary}\label{cor:cross}
When crossings are allowed, both factor bounds hold for the downward targets alone and for the full trapezoidal map of segments with independently perturbed endpoints.
\end{corollary}
\begin{proof}
Draw one \emph{variable line} for each height in all $k$ copies, with distinct slopes and distinct crossing abscissas. Use \secref{precision}, since moving one line can break each unwanted equality. Enclose each required crossing in a rectangle meeting only its two lines. Use disjoint horizontal projections. In each rectangle put a short segment above both lines with left endpoint $S$ directly above the crossing (\figref{ray}). Avoid every other equality among endpoint and crossing abscissas. For $\eta=2^{-N^3}$, compress vertically until the absolute slopes are at most $\eta^2$.
\input{fig-ray}

Trim the variable lines to segments with distinct left endpoints before all crossings and short segments. Choose distinct right endpoints so far away that all these events occur within the first $\eta^2$ fraction of each segment. These choices take polynomially many bits.

Write $(X_P,Y_P)$ for the displacement of endpoint $P$ in units of $\sigma$. For a line $\ell$ of slope $\rho$ with endpoints $L,H$, we have $y'_L=\ell(x'_L)+\sigma(Y_L-\rho X_L)$ and similarly at $H$. Interpolating at the new abscissa $x'$ of $S$ gives the exact height
\[
 \ell(x')+\sigma\big[(1-\theta)(Y_L-\rho X_L)+\theta(Y_H-\rho X_H)\big],
 \qquad \theta=\frac{x'-x'_L}{x'_H-x'_L}.
\]
On the displacement box, $0<\theta<2\eta^2$ for small enough $\sigma$. The lines agreed at the old abscissa of $S$. Moving to $x'$ contributes at most $2\sigma N^2\eta^2$ to their difference. Thus the height difference divided by $\sigma$ is $Y_{L_1}-Y_{L_2}+O(N^2\eta^2)$. Exclude $|Y_{L_1}-Y_{L_2}|\le\eta$ as in \secref{precision}. Every comparison involving line $1$ now uses the very same $Y_{L_1}$.

In the initial drawing the two events have the same abscissa (\figref{ray}(b)). In \figref{ray}(a) the ray hits $a$ first. As the slope of $a$ exceeds that of $b$, their crossing has already occurred when we insert $S$ in a sweep from left to right. In \figref{ray}(c) we insert $S$ first and then interchange $a,b$. Only the crossing and the left endpoint of the short segment can exchange positions in the sweep. The right endpoint stays beyond both events.

All other sweep events keep their order. Insert or delete each segment at the known position and interchange neighbours at a crossing. Adjacent segments above and below each event give its wall targets. Sweep order also orders the contacts along segments and at infinity. Thus the word fixes the map and the downward targets recover the word. We use $N=k\,\poly(n)$ endpoints with $N\ge kn$. Each binary comparison needs two endpoints for its short segment. Thus each copy has at most $N/(2k)$ comparisons and $2^{N/(2k)}$ words. Apply \lemref{ranks} and then \lemref{repeat}.
\end{proof}

Only the ranks of independent heights mattered. Any bounded planar density of bounded support works. Each horizontal slice has bounded length, so integrating along it gives a bounded height density. Geometric ties still have probability zero. Each comparison costs a crossing. Under disjointness (\secref{strip}), segments must keep their order throughout any overlap.

%% file: fig-ranks.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper,x=1bp,y=1bp]
\tikzset{hardpath/.style={arr,draw=rust,line width=1.45pt,line cap=butt,dash pattern=on 3.2pt off 1.5pt,shorten >=3.6pt},
 easypath/.style={arr,draw=sea,line width=1.05pt,shorten >=3.6pt},
 midpath/.style={arr,shorten >=3.6pt},
 letter/.style={inner sep=0pt,text height=6.8pt,text depth=.35pt},
 word/.style={anchor=base,inner sep=0pt},
 hardname/.style={word,text=black,font=\small\bfseries},
 easyname/.style={word,text=black},
 leaf/.style={circle,fill=faded,minimum size=3.3pt,inner sep=0pt},
 bad/.style={rectangle,draw=rust,fill=apricot,line width=1.2pt,minimum size=10.2bp,inner sep=0pt,text=black,font=\small\bfseries},
 ring/.style={circle,draw=sea,fill=tint,text=black,font=\small\bfseries,line width=1.2pt,inner sep=0pt,minimum size=12.6bp}}
\ftitle{153}{177}{Probability that both outer tests pass}
\ftitle{17.5}{163}{Order}
\node[word] at (17.5,151) {(weight)};
\ftitle{94}{163}{(a) $u$ low, $v$ low}
\ftitle{234}{163}{(b) $u$ low, $v$ high}
\ftitle{14.2}{133}{$Q<P$}
\node[word] at (14.2,120) {$(1/2)$};
\ftitle{14.2}{77}{$P<Q$}
\node[word] at (14.2,64) {$(1/2)$};
\draw[soft] (158,169)--(158,29);
\draw[soft,draw=faded!60] (0,101)--(153,101) (163,101)--(306,101);
\draw[soft] (0,47)--(153,47) (163,47)--(306,47);
\ftitle{14.2}{33}{Mean}
\ftitle{93.5}{33}{$\mathbf{16/25}\ne(14/15)(10/15)$}
\ftitle{234}{33}{$(2731+1301)/6300=\mathbf{16/25}$}
\ftitle{139}{127}{$\mathbf{16/25}$}
\ftitle{139}{71}{$\mathbf{16/25}$}
\ftitle{282}{127}{$\mathbf{2731/3150}$}
\ftitle{282}{71}{$\mathbf{1301/3150}$}
\foreach \i/\j/\u/\p/\q/\v in {0/0/146/159/139/126,1/0/146/159/139/153,0/1/54/67/83/70,1/1/54/67/83/95}{
 \begin{scope}[shift={({43+128.89*\i},{-18+18*\j})}]
   \coordinate (U) at (0,\u);
   \coordinate (Pr) at (22,\p);
   \coordinate (Qr) at (44,\q);
   \coordinate (V) at (66,\v);
   \foreach \dx/\dy in {-8/9,-2/12,4/10.5}{
     \draw[soft] (U)--(\dx,{\u+\dy}) node[leaf]{};
     \draw[soft] (V)--({66-\dx},{\v+(1-2*\i)*\dy}) node[leaf]{};
   }
   \ifnum\j=0
     \draw[easypath] (U)--(Pr);
     \node[easyname] at (15,137) {easy};
     \draw[midpath] (Qr)--(Pr);
     \ifnum\i=0
       \draw[hardpath] (V)--(Qr);
       \node[hardname] at (55,144.8) {hard};
     \else
       \draw[easypath] (Qr)--(V);
       \node[easyname] at (55,158) {easy};
     \fi
     \node[word] at (22,165.8) {$P$};
     \node[word] at (44,125) {$Q$};
   \else
     \draw[hardpath] (U)--(Pr);
     \node[hardname] at (13.4,73.1) {hard};
     \draw[midpath] (Pr)--(Qr);
     \ifnum\i=0
       \draw[easypath] (V)--(Qr);
       \node[easyname] at (54.2,63.2) {easy};
     \else
       \draw[hardpath] (Qr)--(V);
       \node[hardname] at (55,69.5) {hard};
     \fi
     \node[word] at (22,54) {$P$};
     \node[word] at (44,{\q+7.5}) {$Q$};
   \fi
   \node[pt] at (U) {};
   \node[pt] at (V) {};
   \node[pto] at (Pr) {};
   \node[pto] at (Qr) {};
   \node[inner sep=0pt,left=4pt] at (U) {$u$};
   \node[inner sep=0pt,right=3pt] at (V) {$v$};
 \end{scope}
}
\draw[soft] (312,183)--(312,29);
\ftitle{384}{177}{(c) Low $u$, test only $u<P$}
\node[word] at (384,165) {$u$ takes the first free rank.};
\node[word,anchor=base east] at (345,152) {Rank};
\node[word,anchor=base east] at (345,140) {Value};
\foreach \i/\value in {1/Q,2/P,3/u}{
  \ifnum\i=3
   \node[ring,minimum size=11bp] at (389,155) {$3$};
  \else
   \node[word] at ({341+16*\i},152) {$\i$};
  \fi
  \node[word] at ({341+16*\i},140) {$\value$};
}
\draw[soft,draw=faded!65] (397.5,160.5)--(397.5,138);
\node[word] at (427,152) {Framed cells};
\node[word] at (427,140) {fail ($u>P$).};
\draw[soft,draw=faded!60] (317,135)--(451,135);
\begin{scope}[shift={(51.45,-21)}]
\node[word] at (322.5,146) {Rank of $P$};
\node[inner sep=0pt,rotate=90] at (267,91.5) {Rank of $Q$};
\foreach \i in {1,...,6}{
 \node[letter] at (277,{137-13*\i}) {$\i$};
 \node[letter] at ({277+13*\i},137) {$\i$};
}
\draw[soft] (282.9,131.08)--(361.5,131.08) (282.9,131.08)--(282.9,52.5);
\draw[soft,line width=.63pt] (288.5,125.5)--(356.5,57.5);
\foreach \i in {1,...,6}{
 \foreach \j in {1,...,6}{
  \ifnum\i=\j\else
    \begin{scope}[shift={({277+13*\j},{137-13*\i})}]
      \pgfmathtruncatemacro{\uu}{1+(\i==1||\j==1)+(\i+\j==3)}
      \ifnum\i<\j
       \ifnum\j=2
        \node[ring,minimum size=11bp] at (0,0) {$\uu$};
       \else
        \node[fill=sea!10!white,inner sep=0pt,minimum size=11bp] at (0,0) {$\uu$};
       \fi
      \else
       \ifnum\j=1
        \node[bad] at (0,0) {$\uu$};
       \else
        \node[fill=apricot!35!white,inner sep=0pt,minimum size=11bp] at (0,0) {$\uu$};
       \fi
      \fi
    \end{scope}
  \fi
 }
}
\end{scope}
\node[word] at (436,125) {Pass rate};
\node[easyname] at (441.8,111) {$Q<P$};
\node[ring,minimum size=9bp] at (420.1,114) {};
\node[easyname] at (436,98) {$1$ failure};
\node[easyname] at (436,84.5) {$14/15$};
\draw[soft,draw=faded!60] (418.8,77)--(453,77);
\node[hardname] at (441.8,64) {$P<Q$};
\node[bad,minimum size=9bp] at (420.1,67) {};
\node[easyname] at (436,51) {$5$ failures};
\node[hardname] at (436,37.5) {$10/15$};
\draw[soft] (0,20.9)--(456.5,20.9)
   node[midway,inner sep=4pt,fill=white] {\textbf{Failure probabilities}\qquad Rank $1$ is smallest for a low centre and largest for a high one.};
\node[bad] at (250,5) {};
\node[hardname,anchor=base west] at (261,2) {hard};
\node[anchor=west,inner sep=0pt] at (296,5) {$(m+2)/\left(\genfrac{}{}{0pt}{1}{\textstyle m+3}{\textstyle 2}\right)=2/(m+3)$};
\node[ring,minimum size=11.5bp] at (10,5) {};
\node[easyname,anchor=base west] at (23,2) {easy};
\node[anchor=west,inner sep=0pt] at (51,5) {$1/\left(\genfrac{}{}{0pt}{1}{\textstyle m+3}{\textstyle 2}\right)=2/((m+3)(m+2))$};
\end{tikzpicture}
\caption{Fix $m=3$. Arrows point to larger values. Given the states, the two tests are independent before we order $P,Q$. Each succeeds with probability $4/5$. Fixing the order can make them dependent. In (a), swapping stars and $P,Q$ preserves success. In (b), $Q<P$ gives $10!/(2(4!)^{\text{\small 2}})=3150$ interleavings of $U,V$ with $Q,P$. In that order, only $V^{\text{\small 4}}QPU^{\text{\small 4}}$ fails both tests, so $1-2/15+1/3150=2731/3150$. In (c), we test only the end at $u$. The $30$ cells are equally likely. Each gives the rank of $u$.}\label{fig:ranks}
\end{figure}

%% file: fig-ray.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\ftitle{0}{3.10}{(b) Start at the tie below $S$}
\foreach \d/\hue/\hit/\other in {-1/sea/a/b,0/ink/a/b,1/iris/b/a}{
 \begin{scope}[shift={({5.52*\d},0)}]
   \ifnum\d=0\else
     \node[anchor=base,inner sep=0pt] at (0,3.10)
       {\textbf{(\ifnum\d<0 a\else c\fi)} First hit on $\boldsymbol{\hit}$};
   \fi
   \pgfmathsetmacro{\off}{\d<0?-1.29:\d}
   \coordinate (X) at (\off,0);
   \coordinate (S) at (0,2.10);
   \coordinate (H) at (0,{\d<0?.516:.28});
   
   \draw[line width=.98pt] (S)--(1.31,2.37);
   \draw[hiddenline] (X)--(\off,-1.26);
   \ifnum\d=0
     \draw[arr,draw=rust,line width=1.18pt,shorten >=4.6pt] (S)--(X);
   \else
     \draw[hiddenline] (H)--(0,-1.26);
   \fi
   \draw[draw=sea,line width=1.22pt] (-1.91,{.40*(-1.91-\off)})--(1.91,{.40*(1.91-\off)});
   \draw[draw=iris,line width=1.17pt,dash pattern=on 6pt off 2.2pt] (-1.91,{-.28*(-1.91-\off)})--(1.91,{-.28*(1.91-\off)});
   \ifnum\d=0
     \node[above=.5pt] at (.92,.368) {$a$};
     \node[above=.5pt] at (-.92,.2576) {$b$};
   \else
     
     \draw[arr,draw=rust,line width=1.18pt,shorten >=4.6pt] (S)--(H);
     \node[minus] at (H) {};
     \node[above=.5pt] at ({-.63*\d},{\d<0?.768:.4564}) {$\hit$};
     \node[below=.5pt] at ({-.63*\d},{\d<0?-.5376:-.652}) {$\other$};
   \fi
   \node[pt,label=above:$S$] at (S) {};
   \node[pt] at (1.31,2.37) {};
   \node[pto] at (X) {};
   \draw[arr,draw=faded] (-1.74,-1.36)--(1.66,-1.36) node[right] {$x$};
   \ifnum\d=0
      \node[anchor=base] at (0,-1.88) {$x_{ab}=x_S$};
   \else
      \draw[draw=\hue,line width=2.53pt,line cap=butt] (0,-1.36)--(\off,-1.36);
      \draw[draw=ink] (\off,-1.26)--(\off,-1.46);
      \node[anchor=base] at (\off,-1.88) {$x_{ab}$};
      \node[anchor=base] at (0,-1.88) {$x_S$};
      \node[anchor=base] at ({.46*\off},-1.88) {$<$};
   \fi
   \draw[draw=ink] (0,-1.26)--(0,-1.46);
 \end{scope}
}
\end{tikzpicture}
\caption{Align the views at $S$. In (b), the downward ray hits both segments at their crossing (open circle). Small shifts separate the two events in the sweep. Since $\rho_a>\rho_b$, segment $a$ (solid) is higher to the right of the crossing and segment $b$ (dashed) is higher to its left. In (a), the ray hits $a$ first (square). In (c), it hits $b$ first. The bars on the $x$-axes give $|x_{ab}-x_S|$. Both segments extend beyond the drawing, and we exaggerate their slopes.}\label{fig:ray}
\end{figure}

%% file: chains.tex
\section{How a row of distances transmits a choice}\label{sec:chains}

Two long segments let us compare distant sites. In a minimum spanning tree a site near the midpoint rules out the long edge, the longest side of a triangle. Can a row of short edges transmit the same choice? We use one row for each vertex of $G$ and another for each edge.

\subsection{Two leaves with a common neighbour}\label{sec:leaves}

Place anchors two units apart along a horizontal line and a terminal halfway along each link. We shall connect the anchors by much shorter edges. Each terminal will then be a leaf attached to its nearer anchor. A single moving anchor affects two leaves (\figref{leaf}(a)). Later we shall turn this shared motion into a preference between rows (\figref{leaf}(b)).
\input{fig-leaf}

Number the anchors from zero. Let $U_i$ be the leftward displacement of anchor $i$ and $V_i$ the rightward displacement of the terminal on link $i$, in units of $\sigma$. To first order, the terminal chooses the right anchor if
\begin{equation}\label{eq:leaf}
                       U_i+U_{i+1}+2V_i>0.
\end{equation}
This is the linear coefficient in half the difference of squared distances to the left and right anchors. Given $U_1$, the first two ideal tests are independent with the same probability $f(U_1)$ of choosing right. Since $\E f(U_1)=1/2$, the probabilities of right-right and right-left are
\[
                 \tfrac14+\Var f(U_1)
          \qquad\text{and}\qquad
                 \tfrac14-\Var f(U_1).
\]
The variance is positive since $U_0+2V_0$ has positive density near zero. Can we bound the loss at \emph{any} change of sign by a fixed fraction of the best probability, however long the row?

Draw one horizontal bar per vertex of $G$. For each edge a vertical \emph{column} meets just its two bars (\figref{junction}(a), p.~\pageref{fig:junction}). Tamassia and Tollis \cite[Section~3, Step~5.1 and Theorems~1 and~2]{tt} give such a drawing on an integer grid with distinct bar heights. Extend each bar by $1/4$ at both ends. We can now move columns slightly to distinct rational abscissas away from bar ends. Replace the distinct coordinates on each axis by their ranks times $32n$. Each length is $O(n^2)$.

Place anchors along every bar and column, sharing one anchor at each junction. Use spacing two for trees and one for disks. This leaves at least $16n$ links between consecutive junctions or ends. Each bar or column is a \emph{chain}. The tests along a straight chain are the signs of
\begin{equation}\label{eq:base}
       U_i+U_{i+1}+cV_i,\qquad 0\le i<L,
       \qquad c=2\ \text{or}\ 0.
\end{equation}
For $c=0$ we will test distances between anchors. On one chain the variables are independent projections along unit vectors, with directions chosen as needed. At a junction the two chains use perpendicular projections of the same displacement. For a Gaussian these are independent. In a uniform disk a large horizontal motion leaves little room for a vertical one. The signs of the two projections remain independent. We keep the dependence of the magnitudes throughout.

\subsection{The loss at a change of sign}\label{sec:agree}

A word is \emph{constant on the chains} if it has just one sign per chain. At a change of sign we can force two consecutive tests to agree by moving their shared anchor. Why does this cost a fixed fraction even when the whole word is very unlikely?

\begin{lemma}\label{lem:agree}
There is an absolute $\delta>0$ such that in every straight drawing above with $m$ tests \eqref{eq:base}, the words constant on the chains have the same probability $P_0\ge2^{-m}$ and all others have probability at most $(1-\delta)P_0$.
\end{lemma}
\begin{proof}
Condition on the projection magnitudes. At a junction, reflecting the disk in either axis preserves both magnitudes and reverses just one sign. The four sign pairs are therefore equally likely, however small one magnitude may be. The same argument applies to a Gaussian. Independence across sites now leaves us with independent fair bits. We have used no independence between the two magnitudes at a junction.

For almost every choice of magnitudes, no assignment of signs gives a tie. Indeed each tie has probability zero and there are only finitely many sign assignments, all of positive conditional probability. Fix such magnitudes. Flipping all bits on one chain reverses just its tests, so the words constant on the chains are equiprobable.

Let $A$ require the tests marked $+$ in a word to be positive. Let $B_+,B_-$ require the others to be all positive or all negative, two events of equal probability. Harris's inequality \cite[Theorem~7.1.1]{harris} gives nonnegative covariance for increasing events on independent bits. Indeed, condition on the last bit. Induction gives nonnegative conditional covariance, and the conditional means increase together. Taking a complement reverses the inequality for one decreasing event. Thus
\[
   \Pr(A\cap B_-)\le\Pr(A)\Pr(B_-)
      =\Pr(A)\Pr(B_+)\le\Pr(A\cap B_+).
\]
Write $p_+$ for the conditional probability of the all-positive word. We have proved that every word has conditional probability at most $p_+$. If we delete $b$ tests, any fixed choice of the remaining signs has at most $2^b$ completions. Its conditional probability is therefore at most $2^b p_+$. Deleting all $m$ tests gives $1\le 2^m p_+$, and averaging gives $P_0\ge2^{-m}$.

At a change of sign, let $E$ require magnitude above $1/2$ at the shared anchor and below $1/10$ for all other projections in the two tests. This event has fixed positive probability and forces agreement since $1/2>1/10+2/10$. Delete every test touching these at most five sites, including tests on a perpendicular chain. Each site occurs in at most two tests per axis, so we delete $b\le5\cdot4=20$ tests. The event $A_0$ that all retained signs are positive now uses completely different sites from $E$.

For each choice of magnitudes in $E$, the deletion bound gives $p_+\ge 2^{-b}\Pr(A_0\mid\text{magnitudes})$. After integration, the probability of the all-positive word together with $E$ is at least
\[
            2^{-b}\Pr(E)\Pr(A_0)\ge 2^{-20}\Pr(E)P_0 .
\]
On $E$ the proposed word with the sign change has probability zero. Off $E$ the all-positive word still dominates. Hence the change costs at least $2^{-20}\Pr(E)$ times $P_0$, uniformly in the lengths of the chains.
\end{proof}

For one chain with $c=0$, set $X_i=(-1)^iU_i$. Constant words now give alternating rises and falls. Three positive tests give $X_0>X_1<X_2>X_3$. The first and last comparisons are independent until we condition on $X_1<X_2$. Of the twelve equally likely orders satisfying this middle comparison, eight satisfy the first, eight the last and five both. The conditional probability of both is $5/12$, whereas multiplying the two conditional probabilities gives $4/9$. By Niven's inequality, proved by de Bruijn \cite[p.~61 and Section~3]{bruijn}, alternating patterns are the most likely. They are the transitive orientations of the path \cite[Theorem~3.7 of the author version]{iriarte}. We need a uniform loss even with terminals and with other chains meeting the first.

\subsection{What can be computed at the ends of a chain?}\label{sec:ends}

Tilt the first link of a column to compare its sign with that of the bar. How much can the bar at the other end affect this comparison? We separate the ends of a straight portion at small \emph{relative} cost.

Let $\mu$ be the law of a unit projection and $\Phi$ its distribution function. Integrating out a terminal in \eqref{eq:base} gives the probability of a positive test with anchor projections $x,y$,
\[
 K(x,y)=
 \begin{cases}
       \Phi((x+y)/2),&c=2,\\
       \one_{\{x+y>0\}},&c=0 .
 \end{cases}
\]
Write $K^l(x,y)$ for the probability of $l$ positive tests in a row with end projections $x,y$. Each new link multiplies by $K$ and integrates the shared variable against $\mu$. With both ends free the probability is $Z_l$ (\figref{ends}(c), p.~\pageref{fig:ends}). Fixing one end at $x$ multiplies $Z_l$ by $h_l(x)$. Thus $\int h_l\,\dd\mu=1$. For a long row can we simply multiply the two end factors?

For $c=0$ negating alternate variables identifies $Z_l$ with the fraction of permutations of $l+1$ values that alternately fall and rise. Majumdar and Dhar \cite[Eq.~(33) of the preprint]{majumdar} give this persistence probability explicitly, with rate $Z_l=(2/\pi)^{l+o(l)}$. Substituting $u=\Phi(x)$ gives integration from $1-u$ to one with known eigenfunctions \cite[proof of Theorem~3.2]{aurzada}. We treat both kernels directly.

\begin{lemma}\label{lem:ends}
Uniformly for $x,y$ in the interior of the support of $\mu$, for $l\ge3$,
\begin{equation}\label{eq:ends}
       K^l(x,y)=Z_l h_l(x)h_l(y)\big(1+O(2^{-l/2})\big).
\end{equation}
The functions $h_l$ are increasing in the weak sense and bounded above by four. On $[-1/2,1/2]$ they are bounded below by a positive constant, and $h_l(1/4)-h_l(-1/4)$ is bounded away from zero.
\end{lemma}
\begin{proof}
Put $f(x)=\int K(x,y)\dd\mu(y)$ and $P=K^2$. Two links share a single variable. The same covariance argument as for the two leaves gives
\[
                  f(x)f(z)\le P(x,z)\le f(x).
\]
Indeed the covariance of two increasing functions of one variable is half the expected product of their increments between independent draws. The upper bound uses $K\le1$.

A row continuing beyond $z$ supplies a weight $v(z)$. Call any nonnegative nondecreasing function of finite positive integral a \emph{continuation}. Normalize it to integral one. Again by covariance, $\int fv\,\dd\mu\ge\int f\,\dd\mu=1/2$. Multiplying the bounds for $P(x,z)$ by $v(z)$ and integrating in $z$ gives
\[
 f(x)/2\le (Pv)(x)\le f(x),\qquad
 (Pv)(x)=\int P(x,z)v(z)\dd\mu(z).
\]
Integrating in $x$ gives $1/4\le\int Pv\,\dd\mu\le1/2$. We can now add two links to $v=h_{l-2}$, with $h_0=1$. The old probability $Z_{l-2}$ multiplies both the new weight and its integral, so
\[
       h_l(x)=\frac{(Pv)(x)}{\int Pv\,\dd\mu},\qquad
       f(x)\le h_l(x)\le4 f(x) \quad(l\ge2).
\]
Each $h_l$ is nondecreasing by the formula for $K$, and $f$ is positive on $[-1/2,1/2]$. To bound the difference at $\pm1/4$, add one link to $h_{l-1}$. Near $z=0$ both $K(1/4,z)-K(-1/4,z)$ and $h_{l-1}(z)\ge f(z)$ are bounded below by positive constants. The new normalizing integral is at most one.

We next compare two normalized continuations $u,v$. The bounds for $Pu,Pv$ put $Pu/Pv$ in $[1/2,2]$ throughout the interior, even where $f$ is small. From now on apply $P$ to both functions without further normalization. If $u_1,v_1$ are the current functions, then $Pu_1/Pv_1$ averages $u_1/v_1$ with weights
\[
 \frac{P(x,z)v_1(z)}{(Pv_1)(x)}\,\dd\mu(z)
      \ \ge\ \frac{f(z)v_1(z)}{\int v_1\,\dd\mu}\,\dd\mu(z).
\]
The lower bound is independent of $x$ and has mass $\eta\ge1/2$ by covariance. Compare the Doeblin condition \cite[Section~6.2 of the author version]{doeblin}. If the current ratio lies in $[a,b]$, the common part contributes the same number $c_0$ to every average. The rest contributes between $(1-\eta)a$ and $(1-\eta)b$. Thus each new pair of links at least halves the width of the range. After $j\ge1$ pairs the width is at most $(2-1/2)2^{1-j}=3\cdot2^{-j}$, still inside $[1/2,2]$.

What ratio do we want to make nearly constant? With three links, leave the last link as a continuation. Fixing its far end at $y$ gives $K(\cdot,y)/f(y)$ after normalization. Leaving it free gives $f/Z_1=h_1$. Add the first pair of links to both. Their ratio at $x$ becomes
\[
        \frac{K^3(x,y)/f(y)}{Z_3h_3(x)/Z_1}
            =\frac{K^3(x,y)}{Z_3h_3(x)h_1(y)}.
\]
The last factor still describes a single link. To replace it by the factor for the whole row we use the \emph{mean} of the ratio.

In general put $j=\lfloor(l-1)/2\rfloor$ and $r=l-2j\in\{1,2\}$. Start with $K^r(\cdot,y)/(Z_r h_r(y))$ and $h_r$. Applying $P^j$ gives a ratio $R$ with mean $\bar R$ under the probability measure $h_l\,\dd\mu$,
\[
 R(x)=\frac{K^l(x,y)}{Z_l h_l(x)h_r(y)},\qquad
 \bar R=\frac{\int K^l(x,y)\dd\mu(x)}{Z_l h_r(y)}
        =\frac{h_l(y)}{h_r(y)} .
\]
The last equality uses symmetry. Since $\bar R\ge1/2$ and $|R(x)-\bar R|\le3\cdot2^{-j}$, division by $\bar R$ gives \eqref{eq:ends}. In particular we never divide an absolute error by a possibly small $h_l(y)$.
\end{proof}

For $c=0$ in the disk, $f(x)$ tends to zero as $x$ tends to $-1$. An additive error would tell us little there. Taking $v(z)=K(z,y)/f(y)$ for an interior point $y$ in the bounds on $Pv$ gives
\[
       \tfrac12 f(x)f(y)\le K^3(x,y)\le f(x)f(y).
\]
This also gives a short alternative contraction estimate. If $av\le u\le bv$ for a continuation $v$, then $(K^3u)/(K^3v)$ averages $u/v$ with weights proportional to $f(z)v(z)\dd\mu(z)$ multiplied by factors between $1/2$ and $1$. For an event of original mass $s$, halve just its weight to minimize its new mass, or halve the rest to maximize it. Normalization gives $s/(2-s)$ and $2s/(1+s)$. Their difference is at most $1/3$ since $(2s-1)^2\ge0$. Integrating this bound over the events $u/v>t$ for $a\le t\le b$ bounds the variation of the averages by $(b-a)/3$. See \texttt{DETAILS.md} (Three links) and compare the Birkhoff--Hopf theorem \cite[Theorem~3.5]{eveson}.

%% file: fig-leaf.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\def\stepwidth{1.97}
\def\shiftfrac{.45}
\pgfmathsetmacro\originx{2*\stepwidth}
\pgfmathsetmacro\leftx{(2-\shiftfrac)*\stepwidth}
\pgfmathsetmacro\rightx{(2+\shiftfrac)*\stepwidth}
\ftitle{\originx}{3.72}{(a) Start with the middle row}
\ftitle{12.12}{3.72}{(b) The column through $A=\boldsymbol{A_1}$}
\fill[apricot] (\leftx,2.06) rectangle (\originx,2.75)
  (\originx,-.11) rectangle (\rightx,.58);
\draw[draw=rust!60,line width=.54pt] (\leftx,2.06)--(\leftx,2.75)
  (\originx,2.75)--(\originx,-.11) (\rightx,-.11)--(\rightx,.58);
\draw[draw=iris,line width=1.04pt] (0,1.32)--({4*\stepwidth},1.32);
\foreach \i in {0,1,2,3}
 \draw[draw=ink,line width=.74pt] ({(\i+.5)*\stepwidth-.04},1.235)--({(\i+.5)*\stepwidth+.04},1.405);
\draw[hiddenline] (0,2.75)--(\stepwidth,2.75) (\leftx,2.75)--({3*\stepwidth},2.75)
  (\stepwidth,-.11)--(\rightx,-.11) ({3*\stepwidth},-.11)--({4*\stepwidth},-.11);
\draw[markline,line width=1.84pt] (\stepwidth,2.75)--(\leftx,2.75)
    ({3*\stepwidth},2.75)--({4*\stepwidth},2.75)
    (0,-.11)--(\stepwidth,-.11) (\rightx,-.11)--({3*\stepwidth},-.11);
\foreach \y in {2.75,1.32,-.11}{
 \foreach \i in {0,2}
  \node[pt] at ({2*\i*\stepwidth},\y) {};
 \foreach \i in {0,1}
  \node[minus] at ({(2*\i+1)*\stepwidth},\y) {};
}
\foreach \i in {0,2}
 \node[anchor=base] at ({2*\i*\stepwidth},1.60) {$A_\i$};
\foreach \i in {0,1}
 \node[anchor=base] at ({(2*\i+1)*\stepwidth},1.60) {$Q_\i$};
\node[pt] at (\originx,1.32) {};
\node[anchor=base,fill=white,inner sep=1.7pt] at (\originx,1.60) {$\boldsymbol{A_1}$};
\node[pt] at (\leftx,2.75) {};
\node[pt] at (\rightx,-.11) {};
\draw[arr,draw=rust,line width=1.19pt] (\originx,2.21)--(\leftx,2.21);
\draw[arr,draw=rust,line width=1.19pt] (\originx,.43)--(\rightx,.43);
\node[text=deeprust] at ({.5*(\originx+\leftx)},2.48) {$\varepsilon$};
\node[text=deeprust] at ({.5*(\originx+\rightx)},.16) {$\varepsilon$};
\foreach \x in {1,3}{
 \node[anchor=base] at ({\x*\stepwidth},3.10) {$>$};
 \node[anchor=base] at ({\x*\stepwidth},-.64) {$<$};
}
\foreach \x/\a/\b in {1.49/1/1,2.69/{1-\varepsilon}/{1+\varepsilon},
 5.19/{1+\varepsilon}/{1-\varepsilon},6.39/1/1}{
 \node[anchor=base] at (\x,3.10) {$\a$};
 \node[anchor=base] at (\x,-.64) {$\b$};
}
\begin{scope}[shift={(10.32,.22)}]
  \def\leg{1.30}
  \def\off{.90}
  \pgfmathsetmacro\rad{sqrt(\leg^2+\off^2)}
  \coordinate (A) at (0,0);
  \coordinate (B) at (0,{2*\leg});
  \coordinate (M) at (0,\leg);
  \coordinate (Q) at (\off,\leg);
  \coordinate (Ap) at ({-\leg*\shiftfrac},0);
  \coordinate (H) at (\off,0);
  \coordinate (C) at ({2*\off},0);
  \fill[tint] (Q) circle[radius=\rad];
  \draw[draw=iris,line width=1.03pt] (Q) circle[radius=\rad];
  \draw[soft] (A)--(B) (M)--(Q) (Ap)--(C) (Q)--(H);
  \draw[soft] ($(M)+(0,.18)$)--($(M)+(.18,.18)$)--($(M)+(.18,0)$)
    ($(H)+(-.17,0)$)--($(H)+(-.17,.17)$)--($(H)+(0,.17)$);
  \node[anchor=base] at ($(M)+(.415,.14)$) {$u$};
  \node[anchor=base] at (.40,.15) {$u$};
  \draw[hiddenline] (Ap)--(Q);
  \draw[markline,line width=1.84pt] (B)--(Q);
  \draw[draw=ink,line width=.74pt] ($(M)!.5!(B)+(-.085,-.04)$)--($(M)!.5!(B)+(.085,.04)$)
     ($(Q)!.5!(H)+(-.085,-.04)$)--($(Q)!.5!(H)+(.085,.04)$);
  \node[pt,label=left:$A'$] at (Ap) {};
  \node[pto] at (A) {};

  \node at (-.37,\leg) {$M$};
  \node[minus,label=right:$Q$] at (Q) {};
  \node[pt,label=left:$B$] at (B) {};
  \draw[arr,draw=rust,line width=1.14pt] (0,-.222)--($(Ap)+(0,-.222)$);
  \node[text=deeprust,inner sep=0pt] at (-.46,-.529) {$\sigma X$};
  \draw[draw=ink,line width=.67pt] (0,-.71)--(0,-.94) ($(C)+(0,-.09)$)--($(C)+(0,-.94)$);
  \draw[draw=ink,line width=.67pt,{Latex[length=4pt]}-{Latex[length=4pt]}]
    (0,-.83)--($(C)+(0,-.83)$) node[midway,fill=white,inner sep=1pt] {$2u$};
  \node[pto] at (C) {};
  \node[inner sep=0pt] at (.235,-.428) {$\boldsymbol{A}$};
  \node[anchor=west,align=left] at (2.71,2.53) {If $A'$ is outside,\\$Q$ chooses $B$.};
  \node[anchor=west,align=left] at (2.71,1.10) {On the circle,\\$|A'Q|=|BQ|$.};
  \node[anchor=west,align=left] at (2.71,-.33) {If $A'$ is inside,\\$Q$ chooses $A'$.};
\end{scope}
\end{tikzpicture}
\caption{In (a), move $A_1$ by $\varepsilon\in(0,1)$ with $Q_0,Q_1$ fixed. A left shift (top) makes both choose right. A right shift (bottom) makes both choose left. In (b), $M$ marks the midpoint of $AB$. Only $A'$ and $B$ compete for $Q$. We enlarge $u$ and the shifts separately. Fix $u>0$ before choosing~$\sigma$. Move only $A$, with $X=U_1>0$. A left shift by $\varepsilon=\sigma X$ gives $|A'Q|^2-|BQ|^2=(u+\sigma X)^2-u^2=2u\sigma X+\sigma^2X^2>0$. Right shifts $0,2u$ give ties (open circles). Between them $Q$ is closer to $A'$ than to $B$.}\label{fig:leaf}
\end{figure}

%% file: junction.tex
\subsection{Changing the probability at a junction}\label{sec:tilt}

Give bar $v$ sign $x_v$ and column $e$ sign $y_e$. Reward agreement at the bottom of the column and disagreement at the top. We can then earn both rewards exactly when the bars have opposite signs (\figref{junction}). To see the geometry first, take \lemref{tilt} as given and go to \secref{metric}.
\input{fig-junction}

At the first link of each bar allow an additive shift $b_v$. At each end of a column choose a small tilt $u$, such as the offset in \figref{leaf}(b), and replace the test by the sign of
\begin{equation}\label{eq:tilt}
 W(u)+\lambda(u) X,\qquad
 W(u)=a(u)Y+\widetilde a(u)Y'+\widetilde b(u)X'+cV .
\end{equation}
Here $X,Y$ are the bar and column projections at the junction. At the next anchor $Y'$ is its column projection and $X'$ the perpendicular one. The terminal projection $V$ occurs only for $c=2$. At $u=0$ both vertical coefficients are one and both horizontal coefficients vanish. The functions come from a fixed finite list. They are smooth near zero, with $\lambda'(0)\ne0$. At rational $u$ their values are computable within $2^{-b}$ in time polynomial in $b$ and the bit length of $u$.

Put $t=n^{-12}$. We may also bend two middle links per column. This changes their coefficients by $O(n^2t)$, using only their own sites and no constant term. Bend coefficients must be computable to the same accuracy once the tilts are chosen. Separate the junctions, shifted links, bends and free ends along each chain by at least $n$ straight unmodified links, counting the shifted end as part of its link. A column of $D\ge16n$ links has $D-2$ unmodified ones, or $D/2-2$ on each side of a central bend.

\begin{lemma}\label{lem:tilt}
Fix the coefficient functions in \eqref{eq:tilt} and the constants in the bounds $O(n^2t)$ for the bends and $O(n^3)$ for the number of tests. For all sufficiently large $n$, uniformly over the drawings above, we can compute rational shifts and tilts of magnitude at most $nt$ and a rational $B$ satisfying the one-copy bounds of \lemref{repeat} with $g=2t$. The computation takes polynomial time.
\end{lemma}
\begin{proof}
The input lists the chains, their lengths and the link types. Each test changes with probability $O(n^3t)$, by restricting displacements to length at most $n$ except for a Gaussian tail and using the density bound. Each test shares sites with only constantly many others. Since $m\xi=O(n^6t)=o(1)$ in \lemref{local}, the probability of any word changes by $o(P_0)$. By \lemref{agree} it suffices to compare words constant on the chains.

\props{Separating the junctions}
Fix all displacements at junctions, changed links and free ends. On the bar, for example, the two portions meeting at a junction share the horizontal projection $X$. The column uses the vertical projection $Y$ at the same site. We have fixed the \emph{pair} $(X,Y)$. The straight portions between the fixed sites now use disjoint sets of random inputs.

On a portion of length $l$ and sign $s$, apply \eqref{eq:ends} to the end projections multiplied by $s$. The factor $Z_l$ is constant. Each weight $h_l$ depends on the displacement at just one end. At the junction the two bar weights still use the \emph{same} $X$, and we integrate them with the tilted test against the joint law of $(X,Y)$. In this approximation each end contributes a separate factor. We obtain one integral per junction, shift, bend or free end. The $O(n)$ relative errors, each $O(2^{-n/2})$, give total relative error $O(n2^{-n/2})$. All factors are nonnegative, so the same bound holds after integration.

Each integral is bounded above and away from zero. Keep the signed straight projections in a fixed small interval inside $(0,1/2)$ and choose the remaining coordinates near values that pass the changed tests at zero tilt and shift. For example we may take both signed vertical projections of a tilted link near $1/4$ and its terminal projection near zero. Such choices lie inside the disk, have fixed positive probability and still work for small changes. The weights are bounded below there.

To evaluate a local integral, attach fresh copies of the incident straight portions, leaving their far ends free (\figref{ends}). At a junction with three incident portions, a local integral $z$ becomes a probability $p_i=z Z_{l_1}Z_{l_2}Z_{l_3}$. The other end of the first portion contributes another $Z_{l_1}$ in its own local probability. Each portion thus occurs twice in the product of the $p_i$'s. We need it once. The word probability is
\[
       \frac{\prod_i p_i}{\prod_{\text{straight portions }P} Z_{l(P)}}
                     \big(1+O(n2^{-n/2})\big),
\]
where $l(P)$ is the length of $P$. For $p_i$ at a bend, negating all displacements, including those on its free-ended paths, exchanges the two signs. Thus both signs give the same factor.
\input{fig-ends}

\props{Reading the effect of a tilt}
At a junction reflect $X$ by the bar sign and $Y$ by the column sign. Multiply $X',Y',V$ by the column sign. These reflections preserve both laws. With $l_1,l_2$ the lengths on the bar and $l_3$ the length on the column, the integral becomes
\[
 z_\zeta(u)=\E\!\left[\psi(X)h_{l_3}(Y')\,
            \one_{\{W(u)+\zeta\lambda(u)X>0\}}\right],
 \qquad \psi=h_{l_1}h_{l_2},\quad \zeta=x_v y_e .
\]
Write $z_\zeta=\bar z(1+\zeta\Lambda)$ with $\bar z=(z_++z_-)/2$ and $\Lambda=(z_+-z_-)/(z_++z_-)$. Here $\Lambda$ measures the preference for agreement. Under either law $(X,Y)$ and $(-X,Y)$ have the same distribution. Hence the sign of $X$ is independent of $(r,Y)$, where $r=|X|$. Fix $r,Y,X',Y',V$. For $\lambda>0$ and $X=r$, changing $\zeta$ from $-$ to $+$ lowers the threshold for $W$ from $\lambda r$ to $-\lambda r$. We gain the intervening interval with weight $\psi(r)$. At $X=-r$ we lose the same interval with weight $\psi(-r)$. Averaging gives
\[
 z_+-z_-=\tfrac12\E\!\left[(\psi(r)-\psi(-r))h_{l_3}(Y')
              \one_{\{|W(u)|<\lambda r\}}\right].
\]
All factors are nonnegative. For $1/4<r<1/3$ the first is bounded below by a positive constant. Indeed both factors of $\psi$ increase, each gains a fixed amount between $-1/4$ and $1/4$, and neither is small there by \lemref{ends}. Keep $Y,X',V$ near zero. The allowed interval for $Y'$ has centre $-(aY+\widetilde bX'+cV)/\widetilde a$ and length $2\lambda r/\widetilde a$. Since $\widetilde a$ stays near one, this interval lies inside $(-1/2,1/2)$ and has length $\Omega(\lambda)$. The joint site densities are bounded below on these regions, as is $h_{l_3}$. Hence the integral gains $\Omega(\lambda)$.

For $\lambda<0$ interchange the signs. The denominator $z_++z_-$ stays bounded above and away from zero. Since $\lambda'(0)\ne0$, $\Lambda$ has the sign of $\lambda$ and $|\Lambda|\ge c_0|u|$ for some $c_0>0$ near zero.

At a shifted bar end the two integrals have the form
\[
      \E\!\left[h_l(U_1)\one_{\{U_0+U_1+cV_0+x_v b_v>0\}}\right].
\]
Their relative difference, defined as for $\Lambda$, has the sign of $b_v$ and magnitude at least a constant times $|b_v|$. Restrict $U_1,V_0$ near zero and vary $U_0$ in the interval between the thresholds. Bends and unshifted free ends have zero constant term, so reflection exchanges the signs.

\props{Choosing and computing the preferences}
Aim for $\Lambda=t$ below, $\Lambda=-t$ above and relative difference $-2t$ at each shifted bar end. First choose the tilts and shifts using only the local patterns with straight portions attached. They are independent of the settings at other junctions. The straight lengths are already known. A bend may depend on both tilts of a column, so we evaluate its common factor last.

All preferences vanish at zero and are continuous there and nearby, since each equality in a test has probability zero. The lower bounds just proved show that the values at $\pm nt$ straddle each target for large $n$. Use a mesh of step at most $t^4$. It has polynomial size. For displacements of length at most $n$, a step moves the threshold by $O(nt^4)$. A test can then change only in a strip of probability $O(nt^4)$ by \secref{precision}. The weights are bounded and the Gaussian tail costs $o(t^2)$. Thus some mesh point attains each target to within $o(t^2)$.

Why can we measure a preference this small? In each local drawing the chosen word attained the maximum before perturbation, by the sign argument of \lemref{agree}. Each mass changes by $o(1)$ times that maximum by \lemref{local}. Thus the chosen probability $p_i$ or $Z_l$ is at least half the new local maximum $w$. For $R=t^{-4}$ in \secref{round} we get
\[
        \frac{|\widehat p_i-p_i|}{p_i}
           \le \frac{O(n^3t^4)w}{w/2}=o(t^2),
\]
and the same estimate holds for $Z_l$. To compute these numbers sum from the free end of each attached path inwards. Along a straight path sum out the previous anchor and any terminal at each link. Index the table by the next anchor's projection along the path. At a junction or bend enumerate the few remaining sites, keeping both coordinates of each shared site together. The bit cost is polynomial as in \secref{del}.

Dividing $p_i$ by at most three attached $Z_l$'s recovers a local integral to relative error $o(t^2)$. In the difference $z_+-z_-$ we may lose relative accuracy. We need only \emph{absolute} error $o(t^2)$ in $\Lambda$, which follows since the denominator stays bounded away from zero. Choose the mesh point whose estimated preference is closest to the target. The true error is at most the best mesh error plus twice the estimation error. Even allowing $O(n^2t^2)$ per choice costs only $O(n^3t^2)=o(t)$ in all. Including the bend factors now gives a rational estimate $B$ for the product of the $Z_l$'s, averages $\bar z$ and analogous common factors elsewhere, with relative error $O(nt^2)$.

\props{Returning to the cut}
Consider a column $e$ from bar $v$ to bar $w$. Ignoring the small errors, its two junctions contribute
\[
    (1+t x_v y_e)(1-t x_w y_e)
      =1+t(x_v-x_w)y_e-t^2 x_v x_w .
\]
If the bar signs differ, we may choose $y_e=x_v$ and gain $2t$ to first order. If they agree, the first-order term vanishes for either choice. Each shifted bar contributes $1-2t x_v$. In multiplying $O(n)$ factors $1+O(t)$, terms of degree at least two sum in absolute value to $O(n^2t^2)$. Together with the separation and estimation errors this is $o(t)$. The word probability divided by $B$ is
\begin{equation}\label{eq:chainscore}
     1+t\left(\sum_{e=vw}(x_v-x_w)y_e-2\sum_v x_v\right)+o(t).
\end{equation}
For $S=\{v:x_v=+1\}$, maximizing over the column signs gives two per cut edge. Since $\sum_v x_v=2|S|-n$, \eqref{eq:reward} turns the parentheses into $2n+2(|S|-2h(S))$. Take $D_j=1+2t(n+j)\in[1,2]$. The unit gain in the score is $2t$, and the uniform $o(t)$ error is below $2t/8$ for large $n$. Comparing with any constant choice gives $B/P_0\to1$, so words with a sign change still lose a fixed fraction. Reject these words. Otherwise read the bar signs and verify independence.
\end{proof}

%% file: fig-junction.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper,x=1bp,y=1bp]
\ftitle{67}{112}{(a) One sign per bar of $K_4$}
\ftitle{195}{112}{(b) Both ends of $e$}
\ftitle{355}{112}{(c) Best contribution of column $e$}
\foreach \x/\l/\h in {9/4/94,28/64/94,48/4/64,96/34/94,116/4/34}
  \draw[draw=faded,line width=.81pt] (\x,\l)--(\x,\h);
\draw[draw=iris,line width=2pt] (70,34)--(70,64)
  node[midway,right=1pt,text=black] {$\boldsymbol e$};
\foreach \l/\r/\y/\n in {2/103/94/a,21/77/64/w,63/123/34/v,2/123/4/d}
  \draw[markline,line width=2.4pt] (\l,\y)--(\r,\y) node[right,text=black] {$\boldsymbol{\n}$};
\tikzset{pt/.append style={minimum size=3.8pt}}
\foreach \x/\l/\h in {9/4/94,28/64/94,48/4/64,70/34/64,96/34/94,116/4/34}{
  \node[pt] at (\x,\l) {}; \node[pt] at (\x,\h) {};
}
\draw[draw=iris,line width=2pt] (167,32)--(167,86)
  node[midway,left=1pt,text=black] {$\boldsymbol{y_e}$};
\foreach \h in {32,86}{
  \draw[markline] (150,\h)--(239,\h);
  \node[pt] at (167,\h) {};
}
\node[anchor=base] at (195,93.6) {$x_w=+1$};
\node[anchor=base] at (195,18.4) {$x_{\mathmakebox[5.9pt][l]{v}}=-1$};
\node[anchor=base west] at (170,71) {$-x_w y_e$};
\node[anchor=base west] at (198.25,71) {${}=-y_e$};
\node[anchor=base west] at (170,42) {$+x_{\mathmakebox[5.9pt][l]{v}}y_e$};
\node[anchor=base west] at (198.25,42) {${}=-y_e$};
\node[anchor=base,inner sep=0pt] at (195,0) {$(x_v-x_w)y_e=-2y_e$};
\fill[sea!16!white] (263.1,54.4) rectangle (453.6,67.6);
\fill[lavender,fill opacity=.78] (399.0,13.9) rectangle (420.95,67.6);
\draw[draw=iris!80!ink,line width=.65pt] (399,67.5)--(399,13.9)--(420.95,13.9)--(420.95,67.5);
\filldraw[fill=lavender,draw=iris,line width=1.15pt] (399.26,54.4) rectangle (420.66,67.6);
\node[inner sep=0pt] at (355,57.5) {
  \setlength{\tabcolsep}{5.0pt}
  \renewcommand{\arraystretch}{1.04}
  \begin{tabular}{cccccc}
    \multicolumn{2}{c}{Bars} & \multicolumn{2}{c}{Contribution}
      & \multicolumn{2}{c}{Best for $e$}\\
    \cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(lr){5-6}
    $x_w$ & $x_v$ & $y_e=+1$ & $y_e=-1$ & $y_e$ & value\\
    \cmidrule(lr){1-6}
    $+1$ & $-1$ & $-2$ & $2$ & $\boldsymbol{-1}$ & $\boldsymbol{2}$\\
    $-1$ & $+1$ & $2$ & $-2$ & $+1$ & $2$\\
    \addlinespace[3pt]
    $+1$ & $+1$ & $0$ & $0$ & $\boldsymbol{\pm1}$ & $0$\\
    $-1$ & $-1$ & $0$ & $0$ & $\boldsymbol{\pm1}$ & $0$\\
  \end{tabular}};
\node[anchor=base,inner sep=0pt] at (355,0) {$\max_{y_e}(x_v-x_w)y_e=|x_v-x_w|$};

\draw[soft] (2,-11)--(454,-11);
\node[anchor=base west,inner sep=0pt] at (3,-26) {$s$ positive bars};
\node[anchor=base west,inner sep=0pt] at (3,-40) {Best columns\enspace $2s(4-s)$};
\node[anchor=base west,inner sep=0pt] at (3,-54) {Total\enspace $2s(4-s)+8-4s$};
\foreach \x/\s/\a/\b in {167/0/0/8,206/1/6/10,245/2/8/8,284/3/6/2,323/4/0/-8}{
   \node[anchor=base,text=black,inner sep=0pt] at (\x,-26) {$\s$};
   \ifnum\s=2
    \filldraw[fill=lavender,draw=iris,line width=1.15pt,line cap=butt,dash pattern=on 3pt off 1.6pt] (\x-12,-43) rectangle (\x+12,-30);
    \node[anchor=base,text=black,inner sep=0pt] at (\x,-40) {$\boldsymbol{\a}$};
   \else
    \node[anchor=base,inner sep=0pt] at (\x,-40) {$\a$};
   \fi
   \ifnum\s=1
    \filldraw[fill=tint,draw=sea,line width=1.15pt] (\x-12,-57) rectangle (\x+12,-44);
    \node[anchor=base,text=black,inner sep=0pt] at (\x,-54) {$\boldsymbol{\b}$};
   \else
    \node[anchor=base,inner sep=0pt] at (\x,-54) {$\b$};
   \fi
}
\draw[soft] (348,-19)--(348,-57);
\node[anchor=base west,inner sep=0pt] at (362,-26) {\textbf{Best at}};
\filldraw[fill=lavender,draw=iris,line width=.9pt,line cap=butt,dash pattern=on 2.5pt off 1.5pt] (362,-42.5) rectangle (370,-34.5);
\node[anchor=base west,inner sep=0pt,text=black] at (375,-40) {$s=2$};
\filldraw[fill=tint,draw=sea,line width=.9pt] (362,-56.5) rectangle (370,-48.5);
\node[anchor=base west,inner sep=0pt,text=black] at (375,-54) {$s=1$};
\end{tikzpicture}
\caption{In (a), bars are vertices and columns are edges. Each bar gives one sign to all its dots. In (b), each end of $e=vw$ contributes $-y_e$ to the coefficient of $t$ in the word probability divided by $B$. In (c), copy the sign of the lower bar if the signs differ. Equal signs give zero. With $s$ positive bars the cut has size $C=s(4-s)$. The dashed frame marks the largest $2C$. The bars add $-2\sum_v x_v=8-4s$ by \eqref{eq:chainscore}. The solid frame marks the largest total $8+2(C-2s)$, eight plus twice the score in \eqref{eq:reward}.}\label{fig:junction}
\end{figure}

%% file: fig-ends.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\ftitle{1.98}{3.63}{(a) Two fixed ends}
\ftitle{7.52}{3.63}{(b) One fixed end}
\ftitle{13.04}{3.63}{(c) Two free ends}
\newcommand{\segmentrow}[3]{
  \draw[draw=sea,line width=1.35pt] (#1,#3)--(#2,#3);
  \foreach \i in {1,...,5} \node[pt,minimum size=4pt] at ({#1+((#2)-(#1))*\i/6},#3) {};
}
\newcommand{\fixedend}[2]{
  \node[rectangle,fill=iris,draw=white,line width=.55pt,inner sep=0pt,minimum size=6.2pt] at (#1,#2) {};
}
\begin{scope}[shift={(.23,1.74)}]
 \segmentrow{0}{3.5}{0}
 \fixedend{0}{0}
 \fixedend{3.50}{0}
 \node[below=3pt] at (0,0) {$x$};
 \node[below=3pt] at (3.50,0) {$y$};
 \node[below=3pt] at (1.75,0) {$K^l(x,y)$};
 \node[above=3pt] at (1.75,0) {$l$ links};
\end{scope}
\begin{scope}[shift={(5.77,0)}]
 \segmentrow{0}{3.5}{2.59}
 \fixedend{0}{2.59}
 \node[pto] at (3.50,2.59) {};
 \node[below=3pt] at (0,2.59) {$x$};
 \node[below=3pt] at (1.75,2.59) {$\textcolor{deepiris}{Z_l}\,h_l(x)$};
 \node[inner sep=0pt,text=ink,font=\large] at (1.75,1.506) {$\times$};
 \segmentrow{0}{3.50}{.89}
 \fixedend{3.50}{.89}
 \node[pto] at (0,.89) {};
 \node[below=3pt] at (3.50,.89) {$y$};
 \node[below=3pt] at (1.75,.89) {$\textcolor{deepiris}{Z_l}\,h_l(y)$};
\end{scope}
\begin{scope}[shift={(11.29,1.74)}]
 \segmentrow{0}{3.5}{0}
 \node[pto] at (0,0) {};
 \node[pto] at (3.5,0) {};
 \node[below=3pt] at (1.75,0) {$\textcolor{deepiris}{\boldsymbol{Z_l}}$};
\end{scope}
\draw[arr] (4.17,1.80)--(5.33,2.52);
\draw[arr] (4.17,1.68)--(5.33,.96);
\draw[arr] (9.71,2.52)--(10.85,1.80);
\draw[arr] (9.71,.96)--(10.85,1.68);
\foreach \a/\b/\x/\y in {4.45/10.61/y/x,10.61/4.45/x/y}{
  \node[inner sep=0pt] at (\a,2.92) {$\int\dd\mu(\x)$};
  \node[inner sep=0pt] at (\a,.56) {$\int\dd\mu(\y)$};
}
\node[font=\normalsize,inner sep=0pt] at (7.52,-.734) {$\displaystyle
 K^l(x,y)=\frac{[Z_l\,h_l(x)]\,[Z_l\,h_l(y)]}{\textcolor{deepiris}{\boldsymbol{Z_l}}}\,\textcolor{deeprust}{\bigl(1+O(2^{-l/2})\bigr)}$};
\end{tikzpicture}
\caption{Use the positive tests of Section~\ref{sec:ends} on $l\ge3$ links ($6$ shown). We integrate all inner sites. In (a), squares fix $x,y$ inside the support of $\mu$. Each arrow integrates one end against $\mu$ and leaves an open circle. In~(b), symmetry gives the same function at either end. In~(c), either path gives $Z_l$. The product in~(b) counts $Z_l$ twice. Divide once by $Z_l$. This gives $Z_lh_l(x)h_l(y)$ with the uniform relative error in \eqref{eq:ends}.}\label{fig:ends}
\end{figure}

%% file: metric.tex
\section{Trees and unions of disks}\label{sec:metric}

With $c=2$ we read the sign from the nearer anchor. With $c=0$ we read it from the contact of two disks. How do we fix the rest of the tree, or keep every contact visible? We use \lemref{tilt} for both. The value proofs in Lean use a different drawing with one junction type per case.

\subsection{A fixed tree with moving leaves}\label{sec:tree}

A terminal must attach to its nearer anchor. We want this edge to be its only one, so we connect all anchors first.

\begin{theorem}\label{th:tree}
Both factor bounds hold for the labelled Euclidean minimum spanning tree and for Kruskal's forest with any fixed positive number of components.
\end{theorem}
\begin{proof}
Use horizontal shifts in $32\mathbb Z$ to place $k$ copies of the drawing in \secref{leaves} in a row with gaps between $32$ and $64$. For consecutive anchors $A,B=A+2d$ with $d$ a unit vector pointing right or up, set $Q=A+d+w$, $w\perp d$. Primes mark realized sites. Since $\|Q-A\|=\|Q-B\|$, the constant term in $(\|Q'-A'\|^2-\|Q'-B'\|^2)/2$ vanishes. The coefficient of $\sigma$ is
\begin{equation}\label{eq:terminal}
        2d\cdot Z_Q-(d+w)\cdot Z_A-(d-w)\cdot Z_B.
\end{equation}
At $w=0$ this gives \eqref{eq:leaf}. With $w=(u,0)$ on a column, the coefficient of the leftward bar projection $X$ is $u$ at the bottom and $-u$ at the top. The horizontal projection at the next anchor occurs only here. Shifting the first terminal of a bar by $\sigma b_v d/2$ adds $b_v$. Thus \lemref{tilt} applies.

Enclose the copies with two units to spare. Draw the grid $x=4i+2$, $y=4i+2$ for integers $i$ (\figref{grid}). At each anchor even a T-junction leaves one cardinal direction free. Draw a spoke of length two that way. It changes an even coordinate by two, so one end lies on the grid. The \emph{base} consists of the quarter-unit lattice points on grid and spokes, counted once.
\input{fig-grid}

Initially a horizontal midpoint has odd abscissa and ordinate divisible by $32n$. It is two units from the nearest horizontal grid line. Its closed unit disk can meet vertical grid lines and vertical spokes only at its anchors. A horizontal spoke could enter only along the link, a direction already used. The vertical case follows by rotation. Every base site lies on the quarter-unit lattice. Thus a squared distance larger than one is at least $1+1/16$. The distance gap $\sqrt{17}/4-1$ to all other base sites is fixed, whereas a tilt costs at most $nt=n^{-11}$.

Terminals start at least $\sqrt2$ apart. For large $n$ and small perturbations the base connects by edges shorter than $1/3$. Both possible leaf edges have length close to one. When Kruskal examines the shorter of them, the terminal is still isolated and the two anchors already connected. The longer one would close a cycle. The same holds for every subsequent edge incident to that terminal once all the nearer attachments have been made.

\props{Removing accidental ties}
Before the shifts of order $\sigma$, vary the base sites freely in rational boxes of radius $\eta^2$. Write each terminal as $(A+B)/2+s_Q(B-A)^\perp$, where $\perp$ denotes a counterclockwise quarter turn. Vary each $s_Q$ independently by at most $\eta^2$. Apart from the designated ties, equal distances give nontrivial polynomial equations. A terminal in just one pair contributes a nonzero quadratic term in $s_Q$. Otherwise we compare two base pairs, or distances from one terminal to two base sites. Unless both are its anchors, one base site varies freely in just one distance.

Apply the rational choice rule of \secref{precision} before fixing $\sigma$. This settles all comparisons except the designated ones and keeps each terminal equidistant from its two anchors. We now have two different error estimates. For a strict comparison choose $\sigma$ small enough to preserve the sign throughout the displacement box, including the shifts of order $\sigma$. For a designated comparison divide by $\sigma$. The variations of the base and of $s_Q$ change the coefficients in \eqref{eq:terminal}, and the multiplier of $b_v$, by $O(\eta^2)$. Their effect is $O(N^2\eta^2)$. The remaining quadratic term after division is $O(\sigma N^4)$, which we can make smaller than $\eta/4$.

Exclude ideal tests within $\eta$ of zero. With failure probability at most $2^{-N^2}$ in total, the word fixes the distance order and hence Kruskal's choices. The leaf edges recover the signs. A grid of height $O(n^2)$ and width $O(kn^2)$ gives $N=O(kn^4)$. One terminal per test gives at most $2^{N/k}$ words per copy.

For $j$ components add $j-1$ sites more than three units from the drawing and each other. They stay isolated until the rest forms one tree. Include them in $N$ when choosing the precision. Apply \lemref{repeat}.
\end{proof}

In the introduction one triangulation allowed several trees. Here each \emph{labelled} tree recovers the word on the good event. Erasing labels could merge many leaf choices.

\subsection{When two disks meet}\label{sec:unit}

Put disks at the anchors. Their graph will determine all exposed arcs. In \secref{large} the graph is complete with probability at least $1-2^{-N}$, yet the boundary remains hard to predict.

Use a common rational radius $r>0$. Follow each cycle with the union on the left, even around holes. Keep arc labels with repetitions up to cyclic shift. The cycles are unordered. A full circle has one label. The \v Cech complex is the nerve of the disks, recording all subfamilies with a common point. For the full alpha complex first clip each disk to its closed nearest-site Voronoi cell \cite[Section~2]{edels}. Keep isolated vertices and edges. By planar convexity and Helly's theorem \cite[Theorem~1.3.2]{helly}, faces on at most three sites determine both nerves.

\begin{theorem}\label{th:unit}
Both factor bounds hold for the disk intersection graph, the \v Cech complex, the full alpha complex or its graph, and the union boundary. The probability that some three disks have a common point can be made at most $2^{-N}$.
\end{theorem}
\begin{proof}
Place $k$ copies side by side with gaps of at least $32$. Use unit links and disks of radius $1/2$ before scaling. There are $O(kn^3)$ centres. Each has at most four grid neighbours, so there are at most $2N/k$ links per copy. Number the anchors from zero and give link $i$ the index of its first anchor. In direction $d$ the linear coefficient of half the squared distance is $d\cdot(Z_{i+1}-Z_i)$. A negative coefficient gives a contact. To use the same projection at both links of an anchor, put $U_i=(-1)^{i+1}d\cdot Z_i$. Then
\[
          U_i+U_{i+1}=(-1)^i d\cdot(Z_{i+1}-Z_i).
\]
Thus a positive sign in \eqref{eq:base} means separation on an even link and contact on an odd one. In particular two consecutive contacts give \emph{opposite} signs. Moving the first bar anchor by $-\sigma b_v d$ adds $b_v$.

Tilt the link at each column end $j$ from the upward direction to $(s_j,c_j)$, where
\[
             s_j=\frac{2u_j}{1+u_j^2},\qquad
             c_j=\frac{1-u_j^2}{1+u_j^2}.
\]
By \secref{leaves} every junction has even index on both chains. Hence the bar variable there is the leftward displacement $X$. The bottom link is even, so the test subtracts the displacement of its lower endpoint. The top link is odd, so after negation it subtracts that of its upper endpoint. In each case the junction contributes $-s_j(-X)=s_j X$ horizontally. Thus $\lambda=s_j$ in \eqref{eq:tilt}, with derivative two at zero. After choosing the tilts by \lemref{tilt}, how do we keep all links of length one? Two central links suffice (\figref{bend}(a)).
\input{fig-bend}

Let $h=t+\max_j |u_j|=O(nt)$ and multiply bar heights by $1-16h^2$. In a column of $D$ links keep $D-4$ vertical. Since $1-c_j\le4h^2$, the gap for the middle two has horizontal span at most $4h$ and vertical span between $2-16Dh^2$ and $2-(16D-8)h^2$. For large $n$ its length $l$ satisfies
\[
 l^2\le16h^2+(2-(16D-8)h^2)^2
       =4-(64D-48)h^2+O(D^2h^4)<4 .
\]
Join the ends of the gap to a point on their perpendicular bisector. The midpoint and either end form a right triangle with that point, of hypotenuse one and one leg $l/2$. The required offset is $\sqrt{1-l^2/4}$. Since $l\ge2-16Dh^2$ and $D=O(n^2)$, it is $O(\sqrt D\,h)=O(n^2t)$. The changes of direction have the same upper bound. They can exceed $t$, but both links have length one, so neither test acquires a constant shift. Sign symmetry at the bend in \lemref{tilt} puts its effect in the common scale $B$.

We used a possibly irrational point only to define the ideal direction and its probability. Round its coordinates by bisection within $\sigma\eta^2$. This changes the squared lengths by $O(\sigma\eta^2)$ on the displacement box, hence costs $O(\eta^2)$ after division by $\sigma$. Exclude near ties as in \secref{precision}.

On the displacement box only grid neighbours can meet. There is no triangle, so the probability of a triple intersection is at most $Ne^{-N^4/2}<2^{-N}$. For any intersecting pair the midpoint belongs to both disks and both Voronoi cells, since a third centre at least as close would give a triangle. Thus both nerves equal the graph.

Both crossings of each intersecting pair are exposed, since no three disks meet. As the shifts and bends vanish, the crossings approach the grid midpoints. Around each circle the pairs occur in compass order. Each neighbour covers the short intervening arc between its two crossings. Follow the remaining arcs counterclockwise on their own circles, switching at each crossing to the unique outgoing exposed arc. This keeps the union on the left, even along a hole. Include the circles with no contacts separately. Thus the graph determines all the oriented cycles.

Conversely, consecutive distinct labels give an intersecting pair, and each such pair occurs at its exposed crossings. In \figref{bend}(b) contacts $AB,BC$ give opposite signs, excluding a mode by \lemref{agree} and \lemref{tilt} for large instances. Thus each output and the signs determine one another on the good event. Scale the radius to $1/(2\sigma)$ and apply \lemref{repeat}.
\end{proof}

In this proof we used more than the promise about triple intersections. Three unit disks at the vertices of an equilateral triangle of side $1.9$ meet in pairs, yet have no common point since $1.9/\sqrt3>1$. Our drawing excludes even a triangle in the graph. At the other extreme, if all disks contain a common point, the graph gives no further information. What can the boundary still tell us?

%% file: fig-grid.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper,
  tied/.style={pto,draw=rust!83!ink,line width=1.05pt,minimum size=4.65pt,
    preaction={draw=white,line width=2.75pt}}]
\ftitle{0}{3.04}{(a) First locate the terminal $Q$}
\ftitle{6.18}{3.04}{(b) Three tie just outside}
\ftitle{11.48}{3.04}{(c) Along $QT$ ($\times 5$)}
\begin{scope}[shift={(0,-.12)},scale=1.01]
  \draw[draw=sea,line cap=butt,dash pattern=on 3.61pt off 1.93pt,dash phase=.42pt,line width=1.65pt] (0,0)--(2,0);
  \foreach \i in {-2,2}{
    \draw[soft] (\i,-2.42)--(\i,2.42) (-2.65,\i)--(2.65,\i);
    \foreach \x in {-2.5,-2.25,...,2.5} \fill[ink] (\x,\i) circle (1.05pt);
    \foreach \y in {-1.75,-1.5,...,1.75,-2.25,2.25} \fill[ink] (\i,\y) circle (1.05pt);
  }
  \draw[draw=iris,line width=1.12pt] (0,0)--(0,-2);
  \foreach \y in {-.25,-.5,...,-1.75} \fill[ink] (0,\y) circle (1.2pt);
  \draw[hiddenline] (-2.65,0)--(0,0) (2,0)--(2.65,0) (0,0)--(0,2.46);
  \foreach \x/\y in {-2/0,2/0,0/2,0/0} \node[pt] at (\x,\y) {};
  \foreach \x/\y in {-1/0,1/0,0/1} \node[minus] at (\x,\y) {};
  \foreach \x/\y in {0/-.25,2/-.25,2/.25}
    \node[tied,minimum size=3.30pt,line width=.83pt] at (\x,\y) {};
  \node[inner sep=0pt] at (.331,.242) {$A$};
  \node[inner sep=0pt] at (1.669,.242) {$B$};
  \node[inner sep=0pt] at (1,-.33) {$Q$};
  \node[inner sep=0pt] at (2.37,.252) {$\textcolor{deeprust}{\boldsymbol T}$};
  \draw[soft] (-.80,-1.33)--(-.11,-1.08);
  \node[anchor=east] at (-.75,-1.33) {spoke};
\end{scope}
\begin{scope}[shift={(6.18,-.12)},scale=2.62]
  \fill[tint] (0,0) circle (1);
  \begin{scope}
    \clip (0,0) circle (1);
    \fill[apricot!80!rust] (-1,0)--(-1,-.25)--(0,0)--cycle
      (0,0)--(1,-.25)--(1,.25)--cycle;
    \draw[draw=sea,line width=1.58pt] (0,0) circle (1);
  \end{scope}
  \draw[draw=faded,line width=.5pt] (-1,0)--(-1,-.22) (-1,-.3)--(-1,-1.04) (1,-1.04)--(1,-.3) (1,-.22)--(1,.22) (1,.3)--(1,1.04);
  \draw[draw=rust!88!ink,line width=.86pt,shorten <=2.285bp,shorten >=2.285bp]
    (-1,-.25)--(0,0)--(1,-.25);
  \draw[altline,line width=1.22pt,shorten >=2.285bp] (0,0)--(1,.25);
  \draw (-1,0)--(1,0);
  \foreach \x in {-.72,.72} \node[inner sep=0pt] at (\x,.090) {$1$};
  \node[inner sep=0pt] at (0,.56) {$|QT|^2=1+(1/4)^2$};
  \node[inner sep=0pt] at (0,-.57) {Distance $\sqrt{17}/4$};
  \foreach \y in {-.50,-.75,-1} \fill[ink] (-1,\y) circle (.391pt);
  \foreach \y in {-1,-.75,-.50,.50,.75,1} \fill[ink] (1,\y) circle (.391pt);
  \foreach \x/\y in {-1/-.25,1/-.25,1/.25} \node[pto,draw=rust!83!ink,minimum size=1.95pt,line width=.72pt,preaction={draw=white,line width=.83pt}] at (\x,\y) {};
  \node[anchor=west,inner sep=0pt] at (1.116,.268) {$\textcolor{deeprust}{\boldsymbol T}$};
  \node[anchor=west,inner sep=0pt] at (1.098,.125) {$1/4$};
  \node[pt,label=left:$A$] at (-1,0) {};
  \node[pt] at (1,0) {};
  \node[anchor=west,inner sep=0pt] at (1.079,-.020) {$B$};
  \node[minus,label=below:$Q$] at (0,0) {};
  \foreach \x/\y/\ang in {-1/-.25/194.0362,1/-.25/-14.0362,1/.25/14.0362} {
    \draw[draw=rust!83!ink,line width=.83pt] (\x,\y) ++({\ang-41}:1.052bp) --++({\ang-41}:.771bp) (\x,\y)++({\ang+41}:1.052bp)--++({\ang+41}:.771bp);
  }
  \draw[soft] (1,.085)--(.915,.085)--(.915,-.085)--(1,-.085)
      (-1,-.085)--(-.915,-.085)--(-.915,0);
\end{scope}
\begin{scope}[shift={(11.96,1.24)},x=13.1cm,y=13.1cm]
  \coordinate (T) at (0,0);
  \coordinate (R) at (-0.403170924cm,0cm);
  \coordinate (M) at ($(R)!.5!(T)$);
  \coordinate (B) at (-0.794304172cm,-3.177216688cm);
  \begin{scope}
    \clip (-.157,-.310) rectangle (.085,.0224);
    \fill[tint] (-13.503170924cm,0cm) circle (1);
    \begin{scope}
      \clip (-13.503170924cm,0cm) circle (1);
      \fill[apricot!80!rust] (-13.503170924cm,0cm)--(T)--(B)--cycle;
    \end{scope}
    \draw[draw=sea,line width=.96pt] (-13.503170924cm,0cm) circle (1);
    \draw[altline,line width=1.03pt] (-.20,0)--(T);
    \draw[altline,line width=2.5pt,line cap=butt] (R)--(T);
    \draw (-13.503170924cm,0cm)--(B);
    \draw[soft] (T)--($(T)!1.45!(B)$);
    \begin{scope}[shift={(B)},rotate=-14.0362435]
      \draw[soft] (0,.03)--(-.03,.03)--(-.03,0);
    \end{scope}
  \end{scope}
  \node[pt,label=right:$B$] at (B) {};
  \node[tied,label=right:$\textcolor{deeprust}{\boldsymbol T}$] at (T) {};
  \draw[draw=rust!83!ink,line width=.9pt] (T) ++(-41:4.32bp) --++(-41:2.63bp) (T) ++(41:4.32bp)--++(41:2.63bp);
  \node[anchor=west] at (-.015,-.1213) {$1/4$};
  \draw[draw=ink,line cap=butt,line width=.79pt]
    ($(R)+(0,.068)$)--($(T)+(0,.068)$);
  \draw[draw=ink,line cap=butt,line width=.65pt]
    ($(R)+(0,.076)$)--($(R)+(0,.060)$)
    ($(T)+(0,.076)$)--($(T)+(0,.060)$);
  \node[inner sep=0pt] at (.064,.068) {$|QT|-1$};
  \draw[draw=ink,line width=.52pt]
    ($(R)+(0,.060)$)--($(R)+(0,.030)$)
    ($(T)+(0,.060)$)--($(T)+(0,.029)$);
\end{scope}
\end{tikzpicture}
\caption{Initial positions ($w=0$). In (a), squares mark terminals and dashes trace chains. Grid and spoke sites are $1/4$ unit apart. In (b), only $A$ and $B$ of the base lie in the closed unit disk about $Q$. The three open circles marked by short strokes tie at the next distance, $\sqrt{17}/4$. In (c), we rotate $QBT$ and enlarge it fivefold. The bar gives the gap from the rim to the centre of $T$, $\sqrt{17}/4-1$.}\label{fig:grid}
\end{figure}

%% file: fig-bend.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\begin{scope}[x=1.86cm,y=1.86cm]
   \ftitle{.065}{2.27}{(a) Place $T$ at a bend}
   \coordinate (A) at (0,0); \coordinate (B) at (.48,1.64);
   \coordinate (M) at ($(A)!.5!(B)$);
   \pgfmathsetmacro{\lenAB}{sqrt(.48^2+1.64^2)}
   \pgfmathsetmacro{\high}{sqrt(1-\lenAB^2/4)}
   \coordinate (T) at ({.24-1.64*\high/\lenAB},{.82+.48*\high/\lenAB});
   \fill[tint] (A)--(T)--(B)--cycle;
   \pgfmathsetmacro{\aT}{atan2(.82+.48*\high/\lenAB,.24-1.64*\high/\lenAB)}
   \pgfmathsetmacro{\bT}{atan2(-.82+.48*\high/\lenAB,-.24-1.64*\high/\lenAB)}
   \draw[hiddenline,draw=faded!78!white] (A) ++({\aT-2.8}:1) arc[start angle={\aT-2.8},end angle={\aT+21},radius=1];
   \draw[hiddenline,draw=faded!78!white] (B) ++({\bT-21}:1) arc[start angle={\bT-21},end angle={\bT+2.8},radius=1];
   \draw[soft] (0,-.42)--(A) (B)--(.48,1.96);
   \draw[hiddenline] (A)--(B) node[pos=.235,right=2.5pt] {$l/2$} node[pos=.765,right=2.5pt] {$l/2$};
   \draw[markline] (A)--(T) node[pos=.52,left] {$1$}--(B) node[pos=.50,above left] {$1$};
   \draw[soft] ($(M)!4.9pt!(T)$)--($ (M)!4.9pt!(T) + (M)!4.9pt!(B) - (M) $)--($(M)!4.9pt!(B)$);
   \draw[draw=rust,line width=1.07pt] (M)--(T);
   \draw[draw=rust,line width=1.07pt,-{Stealth[length=6pt,width=4.7pt]},shorten >=8.8pt] (M)--(T);
   \node[anchor=base] at (.065,-.705) {$TM=\sqrt{1-l^2/4},\quad l<2$};
   \fill[ink] (M) circle(1.06pt);
   \node[anchor=west] at (.28,.794) {$M$};
   \node[pt] at (A) {}; \node[pt] at (B) {};
   \node[pt,fill=rust] at (T) {};
   \node[anchor=east,inner sep=0pt] at ($(T)+(-.333,0)$) {$T$};
\end{scope}
\begin{scope}[shift={(5.72,.86)},x=2.10cm,y=2.10cm]
   \ftitle{0}{1.601}{(b) Three overlaps}
   \pgfmathsetmacro{\halfangle}{acos(.87)}
   \foreach \x/\y in {-.87/0,.87/0,0/.87}{\fill[tint] (\x,\y) circle (.5);}
   \fill[lavender] (0,0) circle (.5);
   \foreach \x/\y/\t in {-.87/0/A,.87/0/C,0/.87/D}{
     \draw[hiddenline] (\x,\y) circle (.5);
     \node[pt,label=below:$\t$] at (\x,\y) {};
   }
   \draw[hiddenline] (0,0) circle (.5);
   \node[pt,fill=iris,label=below:$\textcolor{deepiris}{\boldsymbol B}$] at (0,0) {};
   \foreach \a/\b in {0/90,90/180,180/360}{
     \draw[draw=iris,line width=2.29pt] ({\a+\halfangle}:.5) arc ({\a+\halfangle}:{\b-\halfangle}:.5);
     \begin{scope}[rotate=\a]
       \draw[draw=sea,line width=1.17pt] (.87,0)++({180+\halfangle}:.5) arc ({180+\halfangle}:{540-\halfangle}:.5);
     \end{scope}
   }
   \foreach \x/\y/\angle/\owner/\size in {
       -.87/0/196/sea/2.88,0/0/270/iris/3.28,0/.87/90/sea/2.88,
       .87/0/0/sea/2.88}{
     \begin{scope}[shift={(\x,\y)},rotate=\angle]
       \fill[\owner] (.5,0) ++(0,{\size*2.10*.56pt}) -- ++({-\size*2.10*.54pt},{-\size*2.10*1.16pt})
          -- ++({\size*2.10*.54pt},{\size*2.10*.25pt}) -- ++({\size*2.10*.54pt},{-\size*2.10*.25pt}) -- cycle;
     \end{scope}
   }
   \foreach \x in {-.220,.220}
      \node[text=deepiris,inner sep=0pt] at (\x,.220) {$\boldsymbol B$};
   \node[pto,minimum size=5.9pt] at ($(-.87,0)+(167:.5)$) {};
   \foreach \a in {0,90,180}{
     \node[minus,minimum size=4.6pt] at ({\a+\halfangle}:.5) {};
     \node[minus,minimum size=4.6pt] at ({\a-\halfangle}:.5) {};
   }
\end{scope}
\begin{scope}[shift={(11.58,1.64)}]
  \ftitle{0}{2.58}{(c) Order in equal steps}
  \foreach \a/\L/\col in {210/A/sea,270/B/iris,330/C/sea,30/B/iris,90/D/sea,150/B/iris}{
    \def\test{B}\ifx\L\test\def\stroke{2.29pt}\else\def\stroke{1.17pt}\fi
    \draw[draw=\col,line width=\stroke] ({\a-30}:1.82) arc[start angle={\a-30},end angle={\a+30},radius=1.82];
    \draw[draw=\col,line width=\stroke,-{Stealth[length=7.1pt,width=7.2pt]}]
       ({\a-9}:1.82) arc[start angle={\a-9},end angle={\a+4},radius=1.82];
    \node[inner sep=0pt,text=ink] at (\a:1.36) {$\boldsymbol{\L}$};
  }
  \node[pto,minimum size=5.9pt] at (193:1.82) {};
  \foreach \a in {0,60,...,300}\node[minus,minimum size=4.6pt] at (\a:1.82) {};
\end{scope}
\begin{scope}[shift={(5.72,-1.31)},x=1bp,y=1bp]
   \node[anchor=base,inner sep=0pt] at (-69,14.7) {Link};
   \node[anchor=base,inner sep=0pt] at (-69,0) {Sign};
   \foreach \x/\l/\k/\s/\parity in {-24/AB/2j-1/+1/odd,23/BC/2j/-1/even,71/BD/0/-1/even}{
     \node[anchor=base,inner sep=0pt] at (\x,14.7) {$\l\;(\k)$};
     \node[anchor=base,inner sep=0pt,text=deepsea] at (\x,0) {\textcolor{ink}{\parity}\hspace{2.74bp}$\boldsymbol{\s}$};
   }
   \draw[soft] (-81,8.95)--(91,8.95);
   \draw[draw=rust,line width=.88pt,line cap=round] (-43,-3.3)--(44,-3.3);
\end{scope}
\node[anchor=base,inner sep=0pt] at (11.58,-1.31) {$A\,\textcolor{deepiris}{\boldsymbol B}\,C\,\textcolor{deepiris}{\boldsymbol B}\,D\,\textcolor{deepiris}{\boldsymbol B}$};
\end{tikzpicture}
\caption{In (a), move $M$ to a crossing $T$ of the unit circles about its two neighbours. In (b), from the open circle on $A$, keep the union on your left. Squares mark switches. Two short arcs of $B$ flank $D$. Count links from zero, right or up. $B$ has index $2j$ along the bar and $0$ up the column. All three pairs meet, giving $+1$ on odd links and $-1$ on even ones. Separation reverses these signs. $AB$ and $BC$ disagree, ruling out a mode for large $n$. In (c), each arc gets a sixth of a turn. We enlarge bends and overlaps.}\label{fig:bend}
\end{figure}

%% file: hulls.tex
\section{When the extreme points suffice}\label{sec:hulls}

In \secref{chains} we could neglect the dependence between the ends of a long row. In the convex hull construction \cite{hull} it carries the solution. Why does it favour balance? For the geometric transfer alone, start with \lemref{source} and the radius in \eqref{eq:large}.

\subsection{How two spans interact}\label{sec:spectral}

Given $m\ge2$ positive integers $a_1,\ldots,a_m$ in binary, choose signs $\sigma_i\in\{-1,1\}$ to minimize $|\Delta|$, where $\Delta=\sum_i a_i\sigma_i$. Deciding whether zero is possible is \Part{} \cite[Problem~20]{karp}. For instance, $3-5-6+8=0$. We can discard zeros and take absolute values of signed inputs. To reward balance subtract a positive multiple of $\Delta^2$ from a constant. All pairs $a_i a_j\sigma_i\sigma_j$ need the same negative coefficient, regardless of distance.

Between consecutive anchors in \cite[Sections~2 and~5]{hull}, two \emph{candidates} compete to be extreme, each the other's \emph{rival}. A \emph{canonical} hull keeps every anchor and exactly one candidate per span.

Write $s_i=+1$ for a left win in span $i$, $-1$ for a right win. Two \emph{blockers} can obstruct them. We put them at $1/4,3/4$ in \figref{span} for clarity and nearer the anchors in the proof.
\input{fig-span}

Keep the nominal abscissas and draw independent vertical shifts with distribution function $\Phi$. For the disk, use the marginal height law without conditioning on abscissas. Given anchor shifts $x,y$, let $K_i^{s_i}(x,y)$ be the probability that the rival and blockers lie below the proposed edges. Both candidates clear the chord on the high probability event of \cite[Section~5]{hull}, so we omit that test in this auxiliary model.

Fix also the vertical displacement $z$ at the far end of the next span. The two spans contribute
\[
             \int K_i^{s_i}(x,y)K_{i+1}^{s_{i+1}}(y,z)\dd\Phi(y).
\]
Given the shared height the tests are independent, so we multiply. Only labels are recorded, so we integrate. This is matrix multiplication with a continuous index. Put
\[
 (Kf)(x)=\int K(x,y)f(y)\dd\Phi(y),\qquad
 \langle f,g\rangle=\int f(x)g(x)\dd\Phi(x).
\]
For $L$ spans we get $\langle\one,K_1^{s_1}\cdots K_L^{s_L}\one\rangle$ since the outer heights are unrestricted. One can read the formula from the right. The function at each step gives the chance of the required choices from that point on, as a function of the remaining anchor height. With finitely many heights of masses $p_y$ the step would simply multiply a column by the matrix with entries $K(x,y)p_y$.

\props{One unperturbed span}
In \cite[Sections~3 and~5]{hull} set both the separation and the height difference of the two candidates to zero. They still move independently. Either choice of winner now gives the same kernel $K$. Given the winner's displacement $w$, the blockers pass independently with probabilities $g_w(x),g_w(y)$. The rival is lower with probability $\Phi(w)$. Thus
\[
 K(x,y)=\int g_w(x)g_w(y)\Phi(w)\dd\Phi(w),\qquad
 \langle f,Kf\rangle=\int\langle f,g_w\rangle^2\Phi(w)\dd\Phi(w)\ge0 .
\]
This second property will determine the sign of the interaction.

We use the following form of the spectral theorem \cite[Theorem~6.6 and Section~6.3]{teschl}. A real symmetric square-integrable kernel has an orthonormal basis of eigenfunctions in $L^2(\dd\Phi)$, including a basis of its null space. Here the kernel is bounded and the measure has mass one. The integral of squares above makes all eigenvalues nonnegative. Divide $K$ by its largest eigenvalue $\nu>0$ to obtain $T$. Write $Tf_k=\lambda_k f_k$ with $\lambda_0=1$. For both laws we can label the basis so that $1>\lambda_1>\lambda_2\ge\lambda_k\ge0$ for $k\ge2$ \cite[Conditions~2 and~3 and Section~5]{hull}. Thus $T^r$ keeps the component along $f_0$ and multiplies each other component by at most $\lambda_1^r$ for $r\ge1$.

\props{Two changed spans}
Now vary the separation at fixed equal heights. Reflection interchanges the signs and transposes the kernel. If $D$ is the derivative of the positive step after division by $\nu$, the negative step has derivative $D^*$. Here the adjoint $^*$ swaps the arguments. As for a matrix, put
\[
       S=(D+D^*)/2,\qquad V=(D-D^*)/2 .
\]
The two derivatives are $S+s_iV$. The skew part $V^*=-V$ is the only part that distinguishes the winners.

Let $v_i,v_j$ be the changes of separation in spans $i<j$. In the product of the derivatives, only the choice of $s_iV$ and $s_jV$ contributes to $s_is_j$. The $\ell=j-i-1$ intervening spans still use $T$. The weight with $T$ throughout is $Z=\langle\one,T^L\one\rangle$. Dividing by $Z$, we obtain the coefficient of $s_i s_j v_i v_j$ in the relative weight,
\[
 c_{ij}=\frac{\langle T^{i-1}\one,VT^\ell VT^{L-j}\one\rangle}{Z}.
\]
The outer vectors represent the spans before $i$ and after $j$. We moved the first $i-1$ factors to the left argument using $T^*=T$.

Write $a=\langle\one,f_0\rangle$. Expanding $\one$ in the eigenbasis and using $\|\one\|=1$ gives
\[
 T^r\one=af_0+e_r,\qquad \|e_r\|\le\lambda_1^r,\qquad
 0\le Z-a^2\le\lambda_1^L.
\]
For a large integer $Q$ chosen in the proof of \lemref{source} below, leave at least $\lceil Q/1000\rceil$ unchanged spans at each end. By \cite[Conditions~2 and~3 and Eq.~(4)]{hull}, $\lambda_1\le2^{-5000}$, $a^2\ge1/2$ and $\|V\|$ is polynomially bounded in $Q$. Thus $\|e_r\|\le2^{-5Q}$ for both $r=i-1$ and $r=L-j$.

Each numerator term containing an $e_r$ costs at most $2^{-5Q}$ times a polynomial in $Q$, since $\|T^\ell\|\le1$. Division by $Z\ge1/2$ at most doubles this bound. In the remaining term $a^2/Z=1+O(2^{-5Q})$. We can therefore replace $c_{ij}$, within the same additive error, by the projected coefficient
\begin{equation}\label{eq:negative}
 \langle f_0,VT^\ell V f_0\rangle
       =-\langle V f_0,T^\ell V f_0\rangle
       =-\sum_{k\ge1} |\langle f_k,Vf_0\rangle|^2\lambda_k^\ell .
\end{equation}
The first equality moves one $V$ across the inner product. The minus sign comes from $V^*=-V$. For the second, expand $Vf_0$ in the eigenbasis. The coefficient at $k=0$ vanishes since $\langle f_0,Vf_0\rangle=-\langle Vf_0,f_0\rangle$.

For adjacent spans $\ell=0$ and $T^0=I$, so even the null space contributes and the result is $-\|Vf_0\|^2$. One intervening span removes the null component. For both laws, $\lambda_1$ and $|\langle f_1,Vf_0\rangle|$ are bounded below by positive constants independent of $Q$ \cite[Sections~5.1 and~5.2]{hull}. Hence the projected coefficient is negative, with magnitude between $|\langle f_1,Vf_0\rangle|^2\lambda_1^\ell$ and $\|Vf_0\|^2\lambda_1^\ell$. Could the error from the ends mask this preference for opposite winners? The changed spans lie in an interval of length $o(Q)$, as we check below. Since $\ell=o(Q)$, even the lower bound exceeds $2^{-Q}$ for large $Q$. It dominates $2^{-5Q}\poly(Q)$, so $c_{ij}$ itself is negative for these pairs.

What about the other terms? Choosing $S$ twice gives no sign. Choosing $V$ only once in a pair gives a term in one sign. In \cite[Section~3.1]{hull} opposite height shifts of the two candidates cancel the resulting individual preferences. The first-order response to a height shift is proportional to that sign with a coefficient bounded away from zero. A group of spans per integer then compensates for the decay \cite[Lemma~6]{hull}. We derive the construction for one rate in \secref{filter}.
\par For comparison with the segments, suppose only one direction besides $f_0$ is present. In this basis take
\[
      T=\begin{pmatrix}1&0\\0&\beta\end{pmatrix},
 \qquad V=\begin{pmatrix}0&-b\\ b&0\end{pmatrix}.
\]
Then $Vf_0=bf_1$, $T^\ell Vf_0=b\beta^\ell f_1$ and $VT^\ell Vf_0=-b^2\beta^\ell f_0$. The first application of $V$ moves us out of the leading direction. The second brings us back. If the two off-diagonal entries have different magnitudes, their product replaces $-b^2$. For disjoint segments we will have to prove that this product is negative.
\subsection{What can change without changing a mode?}\label{sec:source}

Adding a site may split the probability of each hull among several answers. How much mass can we afford to lose? We extract the margin from \cite[Theorems~1 and~2 and their proofs]{hull}.

\begin{lemma}\label{lem:source}
From $a_1,\ldots,a_m$ we can compute in polynomial time integers $L,Q$ and $5L+1$ rational centres in general position for $L$ spans. Write $X$ for the set of extreme labels, $p$ for its maximum probability and $\tau=2^{-Q}$ with $Q\ge100L$ large and polynomial in the input length. Every set of probability at least $p-\tau^3$ gives signs minimizing $|\Delta|$. Read $\sigma_i$ from the first winner in the group for $a_i$. A polynomial-time computable rational threshold separates the cases $\min|\Delta|=0$ and $\min|\Delta|\ge1$ with margin $\tau^3$ on either side.

Except with probability $O(\tau^5)$, the abscissas are in known order with gaps above one, the lower hull is the end chord, and all slopes between sites tend uniformly to zero with increasing $Q$. On this same event each site is at distance at least $\delta=\tau^8$ from every line through two others.
\end{lemma}
\begin{proof}
We use \cite[Theorem~5, Lemma~6 and Propositions~8 and~9]{hull} with $b=2$ and the identity linear map. Proposition~8 treats the Gaussian. In Proposition~9 take beta exponent zero, giving the uniform disk. Write $\tau,L$ for $t,N$ there. To avoid confusion with the probability $p$, call the input parameter in Eq.~(3) there $u$. It is a sufficiently large fixed multiple of $m+\lceil\log_2(1+A)\rceil+1$, where $A=\sum_i a_i$. Then
\[
 Q=u^{12},\qquad L=2\lceil Q/1000\rceil+mu^8,\qquad
 \tau=2^{-Q},\qquad \rho=2^{-u^9/4}.
\]
The middle interval has length $mu^8\le u^9=o(Q)$, so $Q\ge100L$ for large $u$. The construction computes rational controls and labels both candidates per span. There are $L+1$ anchors and four more sites per span. How far below a mode is a set giving a wrong partition? Can we locate the threshold without a mode?

\props{The margins for search}
For a canonical list $s$ of winners, \cite[Section~3.1, Eqs.~(6)--(7)]{hull} gives its actual probability as
\[
        p_s=P_0\big(C_0+\tau^2(E(s)+e_s)\big),
 \quad P_0=\nu^L Z\ge\tau^{1/20},\quad C_0=1+o(1),
 \quad |e_s|\le\tau^{1/4}\le\rho^4 .
\]
Here $P_0,C_0$ are common to all lists and $E$ is the quadratic score there. The bound on $P_0$ uses $\nu\ge1/8$, $Z\ge1/2$ and $100L\le Q$. By Lemma~6 there, every list with $\max E-E(s)<\rho$ alternates within each group and its initial signs minimize $|\Delta|$.

Compare a list failing either condition with a list maximizing $E$. The probability loss, in units of our desired margin, is at least
\[
 \frac{P_0\tau^2(\rho-2\rho^4)}{\tau^3}
    \ \ge\ 2^{19Q/20-u^9/4}(1-2\rho^3) \ \longrightarrow\ \infty .
\]
We compare with the best attainable score. Even if no signs give $\Delta=0$, a list within $\tau^3$ of a mode must therefore recover the smallest attainable $|\Delta|$, provided the list is canonical.

\asks{Could another set of labels compete}
We use the estimates in \cite[Section~5.3, pp.~19--21]{hull} for each fixed noncanonical answer. In the Gaussian case a span without a lone winner has operator norm below $10^{-4}$. One such factor suffices. Including the error of passing to the physical sites, a fixed noncanonical answer has probability below $\nu^L/4\le P_0/2$.

For the disk, confinement keeps the anchors extreme and at least one candidate extreme per span. Two candidates can both appear only if their vertical displacements agree to $O(\tau)$ in that span. This costs $O(L\tau)=o(P_0)$ in all. There remains the possibility of one winner in every span and at least one extreme blocker.

In the unshifted model the larger of two independent candidate displacements has positive mean. At a blocker a fraction $r_0$ of the way from an anchor to the candidate, the expected edge height gains $r_0$ times this mean compared with one candidate. This observation motivates the choice of a small fixed dyadic $r_0$. We need a bound that also accounts for the adjacent spans. Write $J_i$ for the kernel for a fixed winner and both blocker outcomes in span $i$. Cauchy--Schwarz bounds the probability by
\[
       \|J_1^*\one\|
       \left(\prod_{1<i<L}\|J_i\|\right)
       \|J_L\one\| .
\]
The estimates on pp.~20--21 of \cite{hull} bound these factors by their values for $K$. Requiring a blocker to be extreme multiplies its bound by at most $1-c r_0$ for some $c>0$, including at either end. Keeping the two end vectors matters. Indeed,
\[
 0\le \|K\one\|^2\nu^{L-2}-P_0
   =\nu^L\sum_{k\ge1}|\langle\one,f_k\rangle|^2
                         (\lambda_k^2-\lambda_k^L)
   \le 2\lambda_1^2 P_0 .
\]
Since $\lambda_1^2=O(r_0^4)$, the loss of order $r_0$ dominates this excess. Bounding all factors simply by operator norms would start from $\nu^L$ instead of $P_0$. The passage to the chosen controls and physical sites costs $o(P_0)$ in this comparison.

Thus for either law some fixed $\kappa>0$ bounds each noncanonical probability by $(1-\kappa)P_0$. Since $\tau^2 E(s)=o(1)$ uniformly, the loss is at least $(\kappa-o(1))P_0>\tau^3$. This completes the search argument.

\props{Locating the threshold}
For alternating groups put $x=\Delta^2$. By \cite[Lemma~6, Eq.~(8) and Section~4.1]{hull} the probability is within $E_*$ of a line $U_*-V_*x$ with
\[
 V_*\ge\tfrac12P_0\tau^2\,2^{-u^9/16},\qquad
 E_*=P_0\tau^2(2^{-u^9/2}+\tau^{1/4}).
\]
To estimate the line, start all groups with $+1$, then reverse the first group. At $x_+=A^2$ and $x_-=(A-2a_1)^2$, \cite[Section~4.1 and Propositions~8 and~9]{hull} gives rational estimates $y_+,y_-$ of the line values within $2E_*$ in polynomial time. Put
\[
   \widehat V=\frac{y_--y_+}{x_+-x_-},\qquad
   q=y_++(x_+-1/4)\widehat V .
\]
For $3,5,6,8$ we use $22^2$ and $16^2$, whose difference is $228$. We extrapolate to $1/4$ because the minimum of $x$ is zero or at least one. How much does extrapolation magnify the errors?

Since $x_+-x_-=4a_1(A-a_1)\ge4$, we have $|\widehat V-V_*|\le E_*$. Consequently $|q-(U_*-V_*/4)|\le(2+A^2)E_*$. A mode costs at most another $E_*$. We have $A\le2^u$, so $2^{2u}$ grows too slowly to cancel the decay $2^{-u^9/2+u^9/16}$ in $E_*/V_*$. Also $\tau^3/V_*\le 2\tau^{19/20}2^{u^9/16}$. Thus for large $u$,
\[
   \left|p-q-V_*\left(\tfrac14-\min\Delta^2\right)\right|<V_*/16,
                   \qquad \tau^3<V_*/8 .
\]
If $\min\Delta^2=0$, then $p-q>3V_*/16$. Otherwise $q-p>11V_*/16$. Each $y_\pm$ is within $3E_*=o(P_0)$ of a canonical probability, hence in $(0,2P_0)$. Since $E_*<V_*$, we have $0<\widehat V\le y_-$. Thus $0<q<2(1+A^2)P_0$. At zero separation and equal heights each chosen candidate must beat its rival. These $L$ comparisons use disjoint pairs of independent draws, each succeeding with probability $1/2$. Hence $P_0\le2^{-L}$. As $L\ge u^{12}/500$ and $A\le2^u$, we get $q<1$. The gap exceeds both $\tau^3$ and $q\tau^3$.

\props{The geometric event}

For the geometry take horizontal unit $W=\tau^{-20}$ \cite[Sections~2 and~5]{hull}. Anchors start at $(iW,-Mi^2)$ with $M=1024h/r_0$ for a fixed small dyadic $r_0>0$, $h=Q^2$ for the Gaussian and $h=16$ for the disk. Moving to general position costs less than $\tau^{30}$ per coordinate \cite[Section~7.1]{hull}. \emph{Confinement} means all displacements have norm at most $h/4$. It can fail only for the Gaussian, with probability $o(\tau^5)$. Under confinement all anchors remain extreme and the end chord is the lower hull \cite[Lemma~4]{hull}.

Even at zero ideal separation, physical abscissas differ by at least $\tau^9W$. Changes of $o(\tau^9W)$ leave gaps above $\tau^9W/2$. The vertical range is polynomial in $Q$, so all slopes tend to zero. Given two sites, a third lies within $\delta$ of their line with probability $O(\delta)$ by the projection density bound. Summing over triples gives $O(L^3\delta)=o(\tau^5)$.
\end{proof}

If we add a site, require its displacement also to have norm at most $h/4$, at extra cost $o(\tau^5)$ for the Gaussian and zero for the disk. Bound the original site norms and this displacement by a power of two $B\ge1$ computable with $\poly(Q)$ bits. Put
\begin{equation}\label{eq:large}
                           R=(B/\delta)^{10}
\end{equation}
so that $R\delta$ dominates $B^2$. Both $R$ and $1/R$ have polynomial bit length. On the stated event, traverse $X$ by decreasing nominal abscissa and return along the end chord. We check below that the cycle and each new answer determine each other. Let $\epsilon$ bound the exceptional probability, including the motion of the new site when present. By \lemref{read} with $a=b=1$, the new maximum $p'_*$ satisfies $|p'_*-p|\le\epsilon$ and any new mode recovers a set of probability at least $p-2\epsilon$. Since $\epsilon=O(\tau^5)$, both losses are below $\tfrac12\tau^3$ for large $Q$. Keep $q$ and half the margin, $\eta=\tfrac12\tau^3$. This works for both tests since $q<1$.

\subsection{One circle test for two problems}\label{sec:large}

The farthest-site Voronoi diagram assigns each point of the plane to its farthest sites. Its dual, the farthest-point Delaunay triangulation, consists of triangles whose circumdisks contain every site. The extreme labels need not fix these triangles. One distant site will force a fan.

Can a disk of radius $R$ through a pair contain all other centres? Can we keep all centres out of its interior? These are the tests for $\alpha$-neighbours with $\alpha=1/R$ and $-1/R$, respectively \cite[Definition~3]{eks}. For intersection arcs and ball hull vertices see also \cite[Theorem~2.4]{martin}. We need a radius of polynomial bit length for which both tests read the ordinary hull.

\begin{theorem}\label{th:far}
Finding a mode and the two threshold tests are NP-hard for the labelled farthest-point Delaunay triangulation and its Voronoi diagram, and for the boundaries of the union and of the intersection of congruent disks. For the disks the probability of a common interior point can be made at least $1-2^{-N}$.
\end{theorem}
\begin{proof}
Add a site centred at $(0,-R)$ with realization $a$, the apex. Place the origin at the midpoint of an upper hull edge with ends $(\pm d,0)$ and second axis pointing inwards (\figref{fan}(a)). The original sites now have norm at most $2B$. Since the slopes tend to zero and $B=o(R)$, we have $a_2\ge R/2$. The circumcircle through the ends and $a$ has centre $(0,b)$ with
\[
 b=\frac{\|a\|^2-d^2}{2a_2}\ge\frac{a_2}2-\frac{d^2}{2a_2}
 \ge\frac R4-\frac{4B^2}R\ge\frac R5 .
\]
A site $z$ is inside exactly when $\|z\|^2-2bz_2<d^2$. This holds for every other original site since $z_2\ge\delta$ and $R\delta$ dominates $B^2$. The apex lies below every upper supporting line and sees only the end chord. Replace the chord by the two sides to $a$. The triangles from $a$ to the upper edges tile it. Their circumdisks contain all sites, so they form the farthest-point triangulation \cite[Sections~1 and~2 of the technical report]{far}. Equivalently, lifting $z$ to height $\|z\|^2$ makes them upper faces. The dual has one vertex per triangle, one edge per shared side and one ray per boundary side. Thus the cycle gives either answer. Deleting the apex from its labels returns $X$.
\input{fig-fan}

For disks use the original centres and radius $R$. Keep oriented arc labels as in \secref{unit}, with a special answer for an empty intersection. For any pair $(\pm d,0)$ in its own midpoint frame, the circle crossings have ordinates $b=\pm\sqrt{R^2-d^2}$. To decide which crossing survives, let $z$ be any other centre. At a crossing $(0,b)$ we have
\[
        \|z-(0,b)\|^2-R^2=\|z\|^2-d^2-2bz_2 .
\]
The first two terms together have magnitude at most $4B^2$, whereas $2|bz_2|\ge R\delta$ since $|b|\ge R/2$. Thus the crossing lies inside the disk at $z$ exactly when $z$ is on its side of the joining line.

A crossing survives on the intersection boundary if all other centres lie on its side. It survives on the union boundary if all are opposite. A pair with centres on both sides has neither kind of crossing. Exactly the hull edges give one crossing of each kind.

Under confinement all disks contain the origin in their interiors. The intersection is convex and the union star-shaped about the origin. Put $P=(-d,0)$ and $P'=(d,0)$ with the hull below this edge (\figref{fan}(b)). Walk counterclockwise with the region on the left. At the upper crossing the union boundary follows $P'$ from the right and leaves on $P$ to the left. At the lower crossing the intersection follows $P'$ from the left and leaves on $P$ to the right. Both switch from $P'$ to $P$ as on the hull, so each boundary gives exactly the hull cycle. Failure of confinement costs zero for the disk law and at most $N e^{-Q^4/32}<2^{-N}$ for the Gaussian since $N=5L+1$ and $100L\le Q$. Apply the transfer following \eqref{eq:large} to all four outputs.
\end{proof}

Return to \figref{map}. A point on the circle about $c=(0,1)$ avoids the other open disks exactly when $c$ is a nearest centre. Its cell is the triangle $3|x|\le y+4$, $y\le2$. The circle contributes an arc while it meets the interior. The farthest vertex $(0,-4)$ is five units from $c$. At radius five only this point remains and at six even it is covered.

On the same inputs, the complete graph and the full \v Cech simplex each have probability at least $1-2^{-N}$. For large $N$ any other answer has probability at most $2^{-N}<(1-2^{-N})/F$. Thus the two searches have a unique admissible answer and $1$ estimates either value within factor $F$. The boundary reduction separates much closer probabilities (\secref{end}).

\subsection{How much of a boundary did we use?}\label{sec:parity}
For each disk count its \emph{distinct} neighbours on the union or intersection boundary, separately for smaller and larger labels. Keep both counts modulo two. An absent label gives two zeros. The parity lists in \figref{parity}(a) before the move and in \figref{parity}(c) agree. Yet disk $1$ has neighbours $2,3$ in the first and $2,4$ in the second. In \figref{parity}(c) the filled square marks a union switch, the open one an intersection switch. What else do we know?
\input{fig-parity}

\begin{corollary}\label{cor:parity}
For the union boundary, both factor bounds hold for the list of parities even when the probability that some three disks have a common point is at most $2^{-N}$. For either boundary, exact search and both threshold tests for this list are NP-hard even when all disks share an interior point with probability at least $1-2^{-N}$.
\end{corollary}
\begin{proof}

In the sparse construction the intersection list is zero with probability at least $1-2^{-N}$, since a common point would belong to three disks. For the union, number the original grid points by increasing $x+y$, breaking ties arbitrarily. Direct each contact towards the larger label.

Split each vertex into incoming and outgoing copies (\figref{parity}(b)). On the good event the outgoing copy at $(x,y)$ can meet only the incoming copies at $(x+1,y)$ and $(x,y+1)$. Between consecutive diagonals the possible edges thus lie on an alternating path. Different pairs of diagonals use different copies. Two edge sets with the same parities agree since their symmetric difference would be a forest with even degrees, and any nonempty finite forest of edges has a leaf.

To recover the contacts take a leaf of the forest of \emph{possible} edges. Its parity tells us whether to keep its edge \cite[Lemma~2 of the preprint]{delfosse}. If we keep it, toggle the neighbour's parity. In either case delete the leaf and its incident edge and continue. This recovers every test.

For large disks there is no apex. Number sites by nominal abscissa. Every internal vertex of the upper chain has one neighbour on either side in label order, hence bits $(1,1)$. The end chord gives each end two neighbours on the same side, hence $(0,0)$ as for absent labels. We know the two ends before the draw on the good event. Adding them to the labels with $(1,1)$ gives precisely $X$ on either boundary. Here we recover membership first and obtain the contacts from the order.
\end{proof}

Recovering \emph{every} contact can require nearly two bits per disk. Place $N=n^2$ disks of radius $1/2$ on $\{1,\ldots,n\}^2$. Assign horizontal velocities along each row by a walk from zero with steps $\pm1$. Do the same vertically in each column. After time $t=1/(16n^2)$ each squared grid-edge length is $1+2tb+t^2(b^2+c^2)$, where $b=\pm1$ is its step and $|c|\le2n$ is the transverse velocity difference. The last term is below $t/2$, and all other distances remain above one. All $2^{2N-2n}$ patterns occur on open sets of positive probability under both laws, requiring at least $2N-2n$ bits in the worst case.

%% file: fig-span.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper,x=1.18cm,y=1.18cm]
\coordinate (A) at (0,0);
\coordinate (B) at (2.88,2.13);
\coordinate (C) at (6.4,2.4);
\coordinate (D) at (9.92,2.13);
\coordinate (E) at (12.8,0);
\draw[hiddenline] (A)--(C)--(E);
\tikzset{blocker/.style={minus,minimum size=4.84pt}}
\draw[preaction={draw=white,line width=4.2pt,line cap=butt},draw=sea!66!ink,line width=1.35pt,line cap=butt] (1.6,.85)--(1.6,1.1833333333);
\node[blocker] at (1.6,.85) {};
\draw[preaction={draw=white,line width=4.2pt,line cap=butt},draw=sea!66!ink,line width=1.35pt,line cap=butt] (3.52,1.66)--(3.52,2.1790909091);
\node[pto] at (3.52,1.66) {};
\draw[preaction={draw=white,line width=4.2pt,line cap=butt},draw=sea!66!ink,line width=1.35pt,line cap=butt] (4.8,2.05)--(4.8,2.2772727273);
\node[blocker] at (4.8,2.05) {};
\draw[preaction={draw=white,line width=4.2pt,line cap=butt},draw=sea!66!ink,line width=1.35pt,line cap=butt] (8.0,1.55)--(8.0,2.2772727273);
\node[blocker] at (8.0,1.55) {};
\draw[preaction={draw=white,line width=4.2pt,line cap=butt},draw=sea!66!ink,line width=1.35pt,line cap=butt] (9.28,1.66)--(9.28,2.1790909091);
\node[pto] at (9.28,1.66) {};
\draw[preaction={draw=white,line width=4.2pt,line cap=butt},draw=sea!66!ink,line width=1.35pt,line cap=butt] (11.2,.85)--(11.2,1.1833333333);
\node[blocker] at (11.2,.85) {};
\draw[markline] (A)--(B)--(C)--(D)--(E);
\node[pt,label=above:$x$] at (A) {};
\node[plus,label={[text depth=2.4pt]above:{winner\enspace $s_i=+1$}}] at (B) {};
\node[pt,fill=iris,label=above:$\textcolor{deepiris}{\boldsymbol y}$] at (C) {};
\node[plus,label={[text depth=2.4pt]above:{winner\enspace $s_{i+1}=-1$}}] at (D) {};
\node[pt,label=above:$z$] at (E) {};
\node[font=\normalsize,inner sep=0pt,anchor=base east] (kernelOne) at (5.735,.26) {$\displaystyle\int K_i^+(x,\textcolor{deepiris}{\boldsymbol y})$};
\node[font=\normalsize,inner sep=0pt,anchor=base west] (kernelTwo) at (6.375,.26) {$\displaystyle K_{i+1}^-(\textcolor{deepiris}{\boldsymbol y},z)\,\dd\Phi(\textcolor{deepiris}{\boldsymbol y})$};
\node[font=\normalsize,anchor=base] at (6.055,.26) {$\boldsymbol{\cdot}$};
\draw[arr,draw=iris,line width=.77pt] (6.37,2.22) to[out=-113,in=90] (5.493,.547);
\draw[arr,draw=iris,line width=.77pt] (6.43,2.22) to[out=-67,in=90] (7.312,.547);
\draw[decorate,draw=iris,decoration={brace,mirror,amplitude=3.5pt}] (4.43,.045)--(7.87,.045);
\node[anchor=base,inner sep=0pt] at (6.15,-.44) {Fix $\textcolor{deepiris}{\boldsymbol y}$, then multiply};
\node[pto] (rivalkey) at (.799,-.348) {};
\node[anchor=west] at (.927,-.348) {rival};
\node[blocker] at (2.232,-.348) {};
\node[anchor=west] at (2.361,-.348) {blocker};
\draw[markline] (8.177,-.348)--(8.581,-.348);
\node[anchor=west] at (8.621,-.348) {test edge};
\draw[hiddenline] (10.319,-.348)--(10.72,-.348);
\node[anchor=west] at (10.77,-.348) {chord};
\draw[draw=sea!66!ink,line width=1.35pt,line cap=butt] (11.971,-.466)--(11.971,-.230);
\node[anchor=west] at (12.051,-.348) {gap};
\end{tikzpicture}
\caption{Two spans in the vertical model. Each has blockers at $1/4,3/4$ and candidates at $9/20,11/20$. The anchor shifts are $x=y=z=0$. All four candidates clear their chords. Bars give the gaps below the proposed edges. In the second span one blocker lies above the chord and one below. Given $x,y,z$, the spans are independent. Fix also the proposed winners' heights to separate the rival and blocker tests. With $x,z$ fixed, average the product over $y$ once. The integral counts only the local edge tests.}\label{fig:span}
\end{figure}

%% file: fig-fan.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\ftitle{2.47}{0}{(a) A farthest-point triangle}
\begin{scope}[shift={(2.47,-1.06)},scale=.935]
  \coordinate (P) at (-1,0);
  \coordinate (Q) at (1,0);
  \coordinate (a) at (0,-4.72);
  \coordinate (l) at (-1.92,-1.12);
  \coordinate (r) at (1.86,-1.26);
  \pgfmathsetmacro{\centre}{(4.72^2-1)/(2*4.72)}
  \pgfmathsetmacro{\rr}{4.72-\centre}
  \draw[draw=iris,line width=.88pt,fill=lavender] (0,-\centre) circle (\rr);
  \draw[draw=ink,line width=.83pt,fill=white,fill opacity=.78] (a)--(l)--(P)--(Q)--(r)--cycle;
  \draw[draw=sea,line width=1.27pt,fill=sea,fill opacity=.14] (P)--(a)--(Q)--cycle;
  \draw[soft] (0,-.175)--(.175,-.175)--(.175,0);
  \draw[hiddenline] (0,0)--(0,-\centre);
  \draw[draw=faded,dash pattern=on 3.2pt off 2.1pt,line width=.69pt] (l)--(r);
  \node[pt,label=above left:$P$] at (P) {};
  \node[pt,label=above right:$P'$] at (Q) {};
  \node[pt,fill=rust,minimum size=5.9pt,label=below:$a$] at (a) {};
  \foreach \v in {l,r} \node[pt] at (\v) {};
  \node[pto] at (-.45,-.96) {};
  \node[pto] at (.44,-.82) {};
  \draw[draw=iris,line width=1.17pt] (-.09,-\centre)--(.09,-\centre)
    (0,{-\centre-.09})--(0,{-\centre+.09});
  \node[anchor=north,inner sep=6.45pt] at (0,-\centre) {$o$};
\end{scope}
\ftitle{10.78}{0}{(b) Three new centres. Enter on $P'$ and leave on $P$}
\pgfmathsetmacro{\bb}{sqrt(2.22^2-1)}
\pgfmathsetmacro{\thetaPP}{acos(1/2.22)}
\foreach \caseid/\x/\name in {1/8.05/Union,2/13.57/Intersection}{
  \node[anchor=base,inner sep=0pt] at (\x,-.68) {\name\ \ifnum\caseid=1 (upper crossing)\else (lower crossing)\fi};
  \begin{scope}[shift={(\x,-3.00)},scale=.768]
    \coordinate (g1) at (-1,0);
    \coordinate (g2) at (1,0);
    \coordinate (g3) at (0,-.95);
    \foreach \i in {1,2}\fill[sea,opacity=.08] (g\i) circle (2.22);
    \fill[sea,opacity=.18] (g3) circle (2.22);
    \ifnum\caseid=2
      \begin{scope}
        \clip (g1) circle (2.22);
        \clip (g2) circle (2.22);
        \fill[lavender,opacity=.74] (g3) circle (2.22);
        \fill[pattern=north west lines,pattern color=iris!36] (g3) circle (2.22);
      \end{scope}
    \fi
    \foreach \i in {1,2,3}{
      \draw[draw=faded!93,line width=.53pt,dash pattern=on 2.3pt off 1.8pt] (g\i) circle (2.22);
      \begin{scope}
        \ifnum\caseid=1
          \foreach \j in {1,2,3}{
            \ifnum\i=\j\else
              \pgfseteorule\clip (-3.30,-3.23) rectangle (3.30,2.32) (g\j) circle (2.22);
            \fi
          }
          \draw[draw=sea,line width=1.24pt] (g\i) circle (2.22);
        \else
          \foreach \j in {1,2,3}{
            \ifnum\i=\j\else\clip (g\j) circle (2.22);\fi
          }
          \draw[draw=iris,line width=1.24pt] (g\i) circle (2.22);
        \fi
      \end{scope}
    }
    \draw[draw=faded!74,line width=.49pt,dash pattern=on 2.2pt off 2pt] (0,\bb)--(0,-\bb);
    \draw[draw=ink,line width=.78pt] (g1)--(g2);
      \ifnum\caseid=1
      \def\ang{66}
    \else
      \def\ang{203}
    \fi
    \draw[draw=rust!77!ink,line width=.93pt,preaction={draw=white,line width=2.67pt}] (g2)--++(\ang:2.22);
    \draw[draw=rust!77!ink,line width=.76pt] (g2) ++(\ang:2.22) ++({\ang+90}:.106)--++({\ang-90}:.212);
    \foreach \i in {1,2,3}\node[pt,minimum size=4.8pt] at (g\i) {};
    \tikzset{centrename/.style={inner sep=1.05pt,fill=white,fill opacity=.91,
      text opacity=1,rounded corners=1.4pt}}
    \node[centrename,anchor=base] at (-.70,.24) {$P$};
    \node[centrename,anchor=base] at (.70,.24) {$P'$};
    \node[centrename,anchor=west] at (.22,-.95) {$C$};
    \ifnum\caseid=1
      \def\fanarcs{1/78/{180-\thetaPP}/93,-1/\thetaPP/102/87}
      \def\fanlabels{-1.16/1.47/P,1.16/1.47/P'}
      \def\activeord{\bb}
    \else
      \def\fanarcs{1/209/{180+\thetaPP}/221,-1/{360-\thetaPP}/331/319}
      \def\fanlabels{-1.30/-1.74/P',1.30/-1.74/P}
      \def\activeord{-\bb}
    \fi
    \foreach \cx/\fromang/\toang/\headang in \fanarcs{
      \draw[draw=ink,line width=1.42pt]
        (\cx,0) ++(\fromang:2.22) arc[start angle=\fromang,end angle=\toang,radius=2.22];
      \begin{scope}[shift={(\cx,0)},rotate=\headang]
        \fill[ink] (2.22,0) ++(0,3.88pt) -- ++(-3.69pt,-7.94pt)
          -- ++(3.69pt,1.58pt) -- ++(3.69pt,-1.58pt) -- cycle;
      \end{scope}
    }
    \foreach \lx/\ly/\lab in \fanlabels
      \node[inner sep=0pt,anchor=base] at (\lx,\ly) {$\boldsymbol{\lab}$};
    \node[minus,minimum size=5.8pt] at (0,\activeord) {};
    \node[minus,minimum size=5.1pt,draw=rust,fill=white,line width=.93pt] at (0,{-1*(\activeord)}) {};
  \end{scope}
}
\end{tikzpicture}
\caption{In (a), the circumdisk of $PP'a$ with centre $o$ contains every site. We place $a$ on the perpendicular bisector of $PP'$ for clarity. The dashed chord closes the old hull. Open circles are interior sites. In (b), we use three centres and no apex. The darker disk about $C$ covers only the lower crossing of the other two circles. Keep the region on your left. Reach the upper square from the right on the union and the lower one from the left on the hatched intersection. The drawn radius joins $P'$ to the incoming arc.}\label{fig:fan}
\end{figure}

%% file: fig-parity.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\tikzset{diskname/.style={circle,fill=white,draw=ink,inner sep=0pt,minimum size=13pt,text=black},
 firstdisk/.style={diskname,fill=mist!70,draw=ink,line width=1.05pt,double=white,double distance=.7pt,text=black,font=\small\bfseries},
 switchpoint/.style={pt,minimum size=4.4pt,line width=.46pt},
 changed/.style={diskname,draw=rust,fill=apricot!55,text=black,font=\small\bfseries,line width=1.1pt},
 changeat/.style={rectangle,fill=rust,draw=white,line width=.52pt,inner sep=0pt,minimum size=5.5pt},
 num/.style={inner sep=0pt,font=\small\bfseries,text=black}}
\newcommand{\densecentres}{%
 \coordinate (d1) at (-1.0000000,0.0000000);
 \coordinate (d2) at (-0.8250000,0.4990000);
 \coordinate (d3) at (0.8310000,0.4610000);
 \coordinate (d4) at (1.0000000,-0.0500000);}
\newcommand{\commonpart}[1]{%
  \begin{scope}
    \foreach \i in {1,...,4}\clip (d\i) circle (1.65);
    \fill[lavender] (d1) circle (1.65);
    \fill[pattern=north east lines,pattern color=iris!50!white] (d1) circle (1.65);
  \end{scope}
  \foreach \i/\aa/\bb in {1/349.8950704/411.2490613,2/298.8145862/331.4532494,3/207.6870154/238.5563587,4/125.8867464/188.9135724}{
    \ifnum\i=1
      \draw[draw=ink,line width=1.6pt] (d\i) ++(\aa:1.65) arc (\aa:\bb:1.65);
    \else
      \draw[draw=iris,line width=.86pt] (d\i) ++(\aa:1.65) arc (\aa:\bb:1.65);
    \fi
  }
  \foreach \x/\y in {0.6244053/-0.2894949,-0.0297384/-0.9467036,-0.6300733/-0.3056583}
    \node[pto,draw=iris,minimum size=#1,line width=.83pt] at (\x,\y) {};
  \node[changeat,draw=rust,fill=white,line width=1pt,minimum size=4.32pt] at (0.0327948,1.2867925) {};
}
\newcommand{\drawunion}[2]{%
  \foreach \i in {1,...,4} \fill[tint] (#1\i) circle(#2);
  \if a#1
    \foreach \i in {1,...,4}
      \draw[draw=faded!75!white,line width=.5pt,dash pattern=on 0pt off 1.55pt] (#1\i) circle(#2);
  \fi
  \foreach \i in {1,...,4}{
    \begin{scope}
      \foreach \j in {1,...,4}{
        \ifnum\i=\j\else
          \pgfseteorule\clip (-4,-4) rectangle (4,4) (#1\j) circle(#2);
        \fi
      }
      \ifnum\i=1
        \draw[draw=ink,line width=1.9pt] (#1\i) circle(#2);
      \else
        \draw[draw=sea,line width=1.06pt] (#1\i) circle(#2);
      \fi
    \end{scope}
  }
}
\newcommand{\sparseview}[2]{%
  \begin{scope}[shift={(#1,3.139)},x=32.0378031pt,y=32.0378031pt]
    \coordinate (a1) at (-.5,-.5);
    \coordinate (a2) at (-.5,.5);
    \coordinate (a3) at (.5,-.5);
    \coordinate (a4) at (.5,.5);
    \coordinate (aend) at (-.4,.8);
    \ifnum#2=1 \coordinate (a2) at (aend);\fi
    \drawunion{a}{.57}
    \draw[markline] (a1)--(a3);
    \draw[draw=ink,line width=1.08pt] (a2)--(a4)--(a3);
    \foreach \t in {.2263214,.7736786}{
      \node[changeat] at (0,-\t) {};
      \node[switchpoint] at (\t,0) {};
    }
    \ifnum#2=0
      \draw[markline,line width=1.9pt] (a1)--(a2);
      \foreach \t in {.2263214,.7736786}{
        \node[switchpoint] at (-\t,0) {};
        \node[switchpoint] at (0,\t) {};
      }
      \draw[draw=ink,line width=.62pt] (a2)--(-1.094,1.161);
      \node[diskname] at (-1.094,1.161) {2};
      \begin{scope}[shift={(aend)},rotate=71.56505118]
        \draw[draw=rust,line width=1.35pt,line cap=butt,preaction={draw=white,line width=2.6pt}]
           (-.316227766,0)--(-.09,0);
        \filldraw[fill=white,draw=white,line width=.93pt,line join=round]
           (0,0) -- (-.162,.083) -- (-.131,0) -- (-.162,-.083) -- cycle;
        \fill[rust]
           (0,0) -- (-.162,.083) -- (-.131,0) -- (-.162,-.083) -- cycle;
      \end{scope}
      \node[pt,minimum size=3.05pt] at (a2) {};
    \else
      \node[switchpoint] at (-.04994999,.35015004) {};
      \node[switchpoint] at (.14994999,.94984996) {};
      \draw[draw=ink,line width=.62pt] (a2)--(-.994,1.461);
      \node[diskname] at (-.994,1.461) {2};
      \node[pt,minimum size=3.05pt] at (a2) {};
    \fi
    \node[firstdisk] at (a1) {1};
    \node[changed] at (a3) {3};
    \node[diskname] at (a4) {4};
  \end{scope}
}
\ftitle{2.718}{5.57}{(a) Move $2$. Can $\boldsymbol\circ$ escape?}
\ftitle{7.16}{5.57}{(b) Grid candidates}
\ftitle{12.515}{5.57}{(c) Union and intersection ($r=1.65$)}
\foreach \x/\state/\moved in {1.38/{Before, 2 cycles}/0,4.11/{After, 1 cycle}/1}{
  \node[inner sep=0pt] at ({\x+.281*\moved},5.065) {\state};
  \sparseview{\x}{\moved}
  \begin{scope}[shift={(\x,3.139)},x=32.0378031pt,y=32.0378031pt]
    \ifnum\moved=1
      \draw[draw=iris!67!ink,line width=1.45pt,line cap=round,line join=round]
         (0,0)--(-.15,.15)--(-.800,.15);
      \fill[iris!67!ink] (-.930,.15)--(-.742,.232)--(-.773,.15)--(-.742,.068)--cycle;
    \fi
    \filldraw[fill=white,draw=iris!67!ink,line width=1.18pt] (0,0) circle[radius=.075];
  \end{scope}
}
\node[inner sep=0pt,text=black] at (7.16,5.065) {Before $\to$ after};
\begin{scope}[shift={(7.16,-.414)}]
  \tikzset{copy/.style={diskname,minimum size=17pt},
    leafcopy/.style={copy,minimum size=18.6pt,draw=sea,fill=tint!55,line width=.98pt,double=white,double distance=1.15pt},
    rootcopy/.style={copy,fill=mist!70,draw=ink,line width=1.1pt,double=white,double distance=.8pt,text=black,font=\small\bfseries}}
  \draw[hiddenline,draw=faded,line width=.93pt,line cap=butt,dash pattern=on 3.42pt off 2.37pt,dash phase=.728pt] (-1.13,4.34)--(0,4.34);
  \draw[hiddenline,line cap=butt,line width=.93pt] (0,4.34)--(1.13,4.34) (-1.13,3.04)--(1.13,3.04);
  \foreach \x/\topcopy/\bottomcopy/\p/\kind in
      {-1.13/L_2/R_2/1/leafcopy,0/R_1/L_4/0/rootcopy,1.13/L_3/R_3/1/copy}{
    \node[\kind] at (\x,4.34) {$\topcopy$};
    \node[copy] at (\x,3.04) {$\bottomcopy$};
    \node[num] at (\x,3.628) {\p};
    \ifdim\x pt<1pt
      \node[num] at (\x,4.928) {$\boldsymbol{\p}\! \to\! \boldsymbol{\the\numexpr1-\p\relax}$};
    \else
      \node[num] at (\x,4.928) {\p};
    \fi
  }
  \node[inner sep=0pt] at (0,1.875) {$L_1=R_4=0$};
\end{scope}
\begin{scope}[shift={(11.015,3.061)},x=21.2257559pt,y=21.2257559pt]
  \densecentres
  \drawunion{d}{1.65}
  \commonpart{3.35pt}
  \draw[soft] (d1)--(d2)--(d3)--(d4)--cycle;
  \foreach \i in {1,...,4}{
    \draw[draw=ink,line width=.91pt,preaction={draw=white,line width=1.3pt}]
      (d\i) ++(-.063,0)--++(.126,0) (d\i) ++(0,-.063)--++(0,.126);
  }
  \foreach \x/\y in {-2.4494053/0.7884949,0.0357384/1.9067036,2.4610733/0.7166583}
    \node[switchpoint] at (\x,\y) {};
  \node[changeat] at (-0.0327948,-1.3367925) {};
  \foreach \i/\pos in {1/{(-1.73,0)},2/{(-1.4720000,1.0380000)},3/{(1.4720000,0.9900000)},4/{(1.74,-.05)}}{
    \draw[draw=ink,line width=.6pt,shorten <=3.24pt] (d\i)--\pos;
  }
  \node[firstdisk] at (-1.73,0) {1};
  \node[diskname] at (-1.4720000,1.0380000) {2};
  \node[diskname] at (1.4720000,0.9900000) {3};
  \node[changed] at (1.74,-.05) {4};
  \foreach \i/\ang in {1/216.000000,2/106.000000,3/74.000000,4/329.000000}{
    \begin{scope}[shift={(d\i)},rotate=\ang]
      \ifnum\i=1 \def\edgeink{ink}\else\def\edgeink{sea}\fi
      \fill[\edgeink] (1.65,0) ++(0,2.846pt) -- ++(-2.471pt,-5.692pt)
        -- ++(2.471pt,1.114pt) -- ++(2.471pt,-1.114pt) -- cycle;
    \end{scope}
  }
  \coordinate (rimthree) at (d3); \coordinate (rimfour) at (d4);
  \coordinate (itop) at (0.0327948,1.2867925);
  \coordinate (ibase) at (-0.0297384,-0.9467036);
\end{scope}
\begin{scope}[shift={(14.752,3.061)},x=42.4515118pt,y=42.4515118pt]
  \densecentres
  \coordinate (etop) at (0.0327948,1.2867925);
  \coordinate (ebase) at (-0.0297384,-0.9467036);
  \tikzset{detail/.style={draw=iris!86!white,line width=.64pt,line cap=butt,
           dash pattern=on 2pt off 1.6pt}}
  \begin{scope}
  \pgfseteorule\clip (-5,-5) rectangle (4,5) ($(rimthree)+(21.0673pt,27.2283pt)$) circle[radius=2.31pt];
  \draw[detail,preaction={draw=white,line width=1.16pt,dash pattern=on 2.15pt off 1.85018pt},dash pattern=on 2.15pt off 1.85018pt,shorten <=4.15pt,shorten >=4.15pt] (itop)--(etop);
  \end{scope}
  \begin{scope}
  \pgfseteorule\clip (-5,-5) rectangle (4,5) ($(rimfour)+(5.9044pt,-34.5034pt)$) circle[radius=2.61pt];
  \draw[detail,preaction={draw=white,line width=1.16pt,dash pattern=on 2.15pt off 2.06922pt},dash pattern=on 2.15pt off 2.06922pt,shorten <=3.50pt,shorten >=3.8pt]
     (ibase) .. controls ++(.76,-.62) and ++(-.52,-.067) .. (ebase);
  \end{scope}
  \commonpart{4pt}
  \node[fill=white,inner sep=1.35pt,text=black] at (0,.20) {$\bigcap_{i=1}^4 D_i$};

  \node[inner sep=0pt,text=black] at (-.759,.559) {$\boldsymbol4$};
  \node[inner sep=0pt] at (.759,.559) {$\boldsymbol1$};
  \node[inner sep=0pt] at (-0.32991,-1.19100) {$3$};
  \node[inner sep=0pt] at (0.29733,-1.19100) {$2$};
  \foreach \i/\ang in {1/27.000000,2/315.133918,3/223.121687,4/146.000000}{
    \begin{scope}[shift={(d\i)},rotate=\ang]
      \ifnum\i=1 \def\arccol{ink}\else\def\arccol{iris}\fi
      \fill[\arccol] (1.65,0) ++(0,3.16304pt) -- ++(-3.01384pt,-6.32608pt)
        -- ++(3.01384pt,1.31296pt) -- ++(3.01384pt,-1.31296pt) -- cycle;
    \end{scope}
  }
\end{scope}
\node[inner sep=0pt,text=black] at (13.374,2.879) {$\boldsymbol{\times 2}$};
\begin{scope}[yshift=-1.138cm,x=1pt,y=1pt]
  \tikzset{tab/.style={inner sep=0pt},name/.style={tab,anchor=west},
    branch/.style={line width=.84pt,draw=iris!86!ink},
    endbranch/.style={branch,-{Latex[length=3.6pt,width=3.9pt]}}}
  \newcommand{\otherarc}[1]{\rlap{\textcolor{rust}{\rule[-1.85pt]{5.75pt}{.85pt}}}\boldsymbol{#1}}
  \node[name] at (1,54) {Case};
  \foreach \x/\i/\style in {58/1/firstdisk,76/2/diskname,94/3/diskname,112/4/diskname}
    \node[\style] at (\x,54) {\i};
  \node[tab] at (132,54) {$L_2$};
  \node[tab] at (150,54) {$R_1$};
  \node[tab] at (190,54) {Test $\{1,2\}$};
  \node[tab] at (249,54) {$L_2\oplus R_1$};
  \node[tab] at (341,54) {Next edge at $1$};
  \node[tab] at (416,54) {Neighbours of $1$};
  \draw[soft,draw=faded!74!white] (1,44.25)--(451,44.25);
  \draw[soft,draw=faded!66!white] (1,14.5)--(451,14.5);
  \fill[lavender,rounded corners=1.75pt] (49,16.85) rectangle (85,41.8) (123,16.85) rectangle (156,41.8);
  \draw[soft,draw=faded!65!white] (122,41.8)--(122,16.85) (122,11.6)--(122,1.2);
  \draw[branch] (156,36.6)--(163.5,36.6)--(163.5,22)--(156,22) (163.5,29.3)--(172,29.3);
  \draw[draw=ink,line width=.84pt] (156,6.4)--(172,6.4);
  \foreach \state/\y/\a/\p/\source/\nextdisk in
         {(c) Dense/36.6/0/1/{hull gives}/4,
          (a) Before/22/0/1/{grid forces}/3,
          (a) After/6.4/1/0/{grid forces}/3}{
    \node[name] at (1,\y) {\state};
    \node[tab] at (58,\y) {0\textbf{\a}};
    \node[tab] at (76,\y) {\textbf{\p}1};
    \node[tab] at (94,\y) {11};
    \node[tab] at (112,\y) {00};
    \node[tab] at (132,\y) {$\boldsymbol{\p}$};
    \node[tab] at (150,\y) {$\boldsymbol{\a}$};
    \node[name] at (303,\y) {\source};
    \node[tab] at (366,\y) {$\{1,\nextdisk\}$};
    \node[tab] at (416,\y) {$\{\ifnum\p=1 2,\fi\otherarc{\nextdisk}\}$};
  }
  \foreach \y/\a/\p/\action in {29.3/0/1/keep,6.4/1/0/drop}{
    \node[tab,text=black] at (190,\y) {\textbf{\action}};
    \node[tab] at (249,\y) {$\boldsymbol{\p}\oplus\boldsymbol{\a}=1$};
  }
  \draw[branch] (276,29.3)--(284,29.3) (284,36.6)--(284,22);
  \foreach \y in {36.6,22} \draw[endbranch] (284,\y)--(295,\y);
  \draw[endbranch,draw=ink] (276,6.4)--(295,6.4);
\end{scope}
\node[inner sep=0pt] at (10.952,1.342) {Hull\enspace $1\to4\to3\to2\to1$};
\node[inner sep=0pt] at (1.38,1.461) {$1<1.14$};
\node[inner sep=0pt] at (4.11,1.461) {$\sqrt{1.7}>1.14$};
\pgfresetboundingbox
\path[use as bounding box] (0,-1.138) rectangle (15.91,5.907);
\end{tikzpicture}
\caption{$L_i,R_i$ count distinct smaller and larger arc neighbours modulo two. In (a), label the initial unit grid by increasing $x+y$, $2$ before $3$. At $r=0.57$, moving $2$ by $(0.1,0.3)$ breaks only $\{1,2\}$, and the open circle $\circ$ escapes left. In (b), dashes give possible $L_j,R_i$ pairs ($i<j$). Keep $\{1,2\}$ if $L_2=1$ and drop it otherwise. Replace $R_1$ by $L_2\oplus R_1$, then delete $L_2$. The grid leaves only $L_3$ at $R_1$, forcing $\{1,3\}$. In (c), $L_4$ is also possible. Label centres (crosses) by increasing $x$ and read $(1,1)$ pairs by decreasing $x$ ($x_3>x_2$). Squares mark $\{1,3\}$ in (a) and $\{1,4\}$ in (c).}\label{fig:parity}
\end{figure}

%% file: filter.tex
\section{Compensating for the distance between choices}\label{sec:filter}

Can disjoint segments reproduce the negative interaction in \eqref{eq:negative}? For the hull, keeping only the leading eigenfunction \emph{between} the two choices would give zero, since $\langle f_0,Vf_0\rangle=0$. We could do so at the two outer ends of the product because the resulting error was smaller than the interaction we kept.

For segments a second coordinate will carry the interaction. Its contribution decreases by a factor $\beta$ at each intervening step. Yet in $(3-5-6+8)^2$ the coefficients of $3\cdot5$ and $3\cdot8$ have equal magnitude. We first show how to compensate for the extra distance from $3$ to $8$. We then identify the required coefficient in a product of matrices.

\subsection{Three consecutive signs per integer}\label{sec:three}

Suppose each extra position between two signs multiplies their interaction by $0<\beta\le1/2$. Give sign $s_j$ at position $j$ weight $w_j\ge0$ and consider
\begin{equation}\label{eq:pair}
 E(s)=-\sum_{j<\ell}s_js_\ell w_j w_\ell\,\beta^{\ell-j-1}.
\end{equation}
Why three signs? Try eight consecutive positions for four equal integers at $\beta=1/2$. Call a word \emph{encoded} if its signed weights are
\[
 \sigma_1(12,18),\quad \sigma_2(-2,7),\quad
 \sigma_3(7,-2),\quad \sigma_4(18,12).
\]
The interaction between any two blocks $i,j$ is $-36\sigma_i\sigma_j$. For example the first two give $-(6+18)(-2+7/2)=-36$ before the signs. Within each block the contribution is constant. Thus $(-,+,+,-)$ is optimal among encoded words.

But all eight signs are free in \eqref{eq:pair}. In this balanced word change only the third entry from $-2$ to $2$. The other entries, weighted by their distances from the third, sum to
\[
           -6-18+7+7/2-2/4-18/8-12/16=-17 .
\]
The score increases by $-4(-17)=68$, or $34$ after multiplication by $\beta$ as in \texttt{DETAILS.md}. The resulting pair $(2,7)$ encodes neither choice for the second integer.

The obstruction persists for four ordered, disjoint pairs at $0<\beta\le1/2$, with arbitrary gaps of zero weight. Suppose each block allows a fixed pair of signed weights or its negative, and the six interactions are exactly $-B\sigma_i\sigma_j$ for a common $B>0$. In the word for $(-,+,+,-)$ try two separate flips, the first sign of block two and the last of block three. At least one beats every encoded word \cite[\texttt{DETAILS.md}, \emph{Why three signs?}]{lib}. This comparison concerns this particular encoding and exact matching of the six coefficients.

A third sign enforces alternation. We specialize the initial weights and both targets in \cite[Section~4, Eq.~(10)]{hull} to one input-dependent rate. For inverse-square decay see \cite[Eq.~(2.1) and Section~3]{chen}.

For the $m\ge2$ integers of \secref{spectral}, fix $p_0\ge8$ and put $p=\max\{p_0,m+\lceil\log_2(1+\sum_i a_i)\rceil\}$. Set
\[
        D=p^2,\qquad j_i=J+1+(i-1)D,\qquad L=2J+mD ,
\]
reserving $J$ positions at each end. We are given polynomially bounded $J$ and precision $b$ in unary.

\begin{lemma}\label{lem:three}
There are weights in $[0,2]$ supported on the three positions starting at each $j_i$ for which every word within $B/4$ of the maximum score alternates on each triple, where
$B=\beta^{D(m+1)-3}$. For alternating triples, with $\sigma_i=s_{j_i}$,
\[
                 E(s)=E_0-\tfrac12 B\left(\sum_i a_i\sigma_i\right)^2 .
\]
Hence each such near-maximum word minimizes $|\Delta|$. If we can compute $\beta$ within $2^{-b}$ in time polynomial in $p$ and $b$, the same holds for the weights, $E_0$ and $B$.
\end{lemma}
\begin{proof}
Start with weights $(\beta,1+\beta^2,\beta)$. For signs $+,-,+$ the polynomial of signed weights is
\[
          P(z)=\beta-(1+\beta^2)z+\beta z^2=(\beta-z)(1-\beta z).
\]
Before weighting, the three terms are in the ratios $1:\beta:\beta^2$ for a sign to the left, and $\beta^2:\beta:1$ for a sign to the right. Both weighted sums vanish since $P(\beta)=P(1/\beta)=0$. Add $u_i,v_i$ to the end weights, obtaining $P_i$. Write $P_i^*(z)=z^2 P_i(1/z)$. Choose $u_i,v_i$ so that
\begin{equation}\label{eq:moments}
 \binom{P_i(\beta)}{P_i^*(\beta)}
   =\begin{pmatrix}1&\beta^2\\ \beta^2&1\end{pmatrix}\binom{u_i}{v_i}
   =a_i\binom{\beta^{D(m+1-i)}}{\beta^{Di}} .
\end{equation}
Since $1-\beta^4\ge15/16$, both corrections are bounded in modulus by $e=2^{p+1}\beta^D\le\beta\,2^{p+2-D}$. Thus the weights lie in $[0,2]$.

To sum all nine interactions between alternating triples $i<j$, let $q_{i,r}$ be the coefficient of $z^r$ in $P_i$, for $r=0,1,2$. Position $j_i+r$ has signed weight $\sigma_i q_{i,r}$. The exponent in its interaction with position $j_j+s$ is
\[
      D(j-i)+s-r-1=(2-r)+[D(j-i)-3]+s .
\]
The first part counts the steps to the right end of triple $i$. The last counts the steps from the left end of triple $j$. We can now sum separately over $r$ and $s$. The first sum gives $\sum_r q_{i,r}\beta^{2-r}=P_i^*(\beta)$ and the last gives $P_j(\beta)$. The full interaction is
\[
 -\sigma_i\sigma_j P_i^*(\beta)\,\beta^{D(j-i)-3}P_j(\beta)
        =-B a_i a_j\sigma_i\sigma_j .
\]
In \figref{three} the gap exponent gains $2D$ as that of $P_j(\beta)$ loses $2D$. The total is $D(m+1)-3$ for every pair. Add $B\sum_i a_i^2/2$ to the constant within-triple terms to obtain $E_0$.
\input{fig-three}

Why must triples alternate? Fix the middle sign. With the initial weights, breaking alternation at one end loses $2\beta(1+\beta^2)-2\beta^3=2\beta$, and at both ends $4\beta(1+\beta^2)$. We must compare this internal loss with everything that the two corrections and the other triples could change.

Within a triple each product changes by at most $4e$ because the weights stay in $[0,2]$. The three pairs per triple thus cost at most $12pe$ over the whole word. Across triples the exponent is at least $D-3$. Fewer than $9p^2/2$ products of magnitude at most four contribute at most $18p^2\beta^{D-3}$ in modulus. Together these bounds are less than $\beta/4$ per word. Indeed after division by $\beta$ they are at most $12p\,2^{p+2-D}+18p^2\,2^{4-D}$, for $D=p^2$ and $p\ge8$.

Repair a broken triple by changing its offending ends. We pay the bound once for the old word and once for the repaired word, so the gain is at least $2\beta-2(\beta/4)>\beta\ge B$. With alternation, distinct squared discrepancies differ by at least one and thus cost at least $B/2$ in score. Either loss exceeds $B/4$.

On $[0,1]$ a power amplifies error by at most its exponent. These exponents are polynomial and the inverse in \eqref{eq:moments} is bounded, so polynomially many extra bits suffice.
\end{proof}

\subsection{Recognizing the score in two dimensions}\label{sec:matrix}

Two matrices per step can encode \Part. Jantsch, Piribauer and Baier use approximate rotations \cite[Proposition~7]{jantsch}. In the proof of \cite[Theorem~3]{campos}, $m$ bits select factors with product $z$, giving joint probability $2^{-m}z(1-z)$. Drop the common factor $2^{-m}$ and put
\[
 M(x)=\begin{pmatrix}x^2&x(1-x)\\0&x\end{pmatrix}.
 \qquad M(x)M(y)=M(xy).
\]
The product for choices $I,M(x)$ has $z(1-z)$ at top right. Our unperturbed step preserves one coordinate and shrinks the other.

Take $p^{-C}\le\beta\le1/2$ for fixed $C$, so $B\ge2^{-O(p^3\log p)}$. Put $t=2^{-p^6}$ and $J=8p^6$. Then $L=O(p^6)$ and $\sqrt t\le2^{-\Omega(p^6)}B$. Write $O_{\poly}(v)$ for a bound of $\poly(p)v$, also in norm.
\par A common quadratic correction in the leading entry disappears on normalization. One that changes with the sign would bias a choice. We cancel this bias before comparing words.

\Needspace{19\baselineskip}
\begin{lemma}\label{lem:matrix}
Suppose the step for sign $s=\pm1$ and $0\le v\le 2t$ has the expansion
\begin{equation}\label{eq:step}
 T_s(v)=T+s v V+v^2(U+s V')+O_{\poly}(v^{5/2}),
 \qquad T=\begin{pmatrix}1&0\\0&\beta\end{pmatrix}.
\end{equation}
Index the rows and columns by $0,1$. Assume $V_{00}=V'_{00}=0$, and
\[
             \gamma=\det V=-V_{01}V_{10}\ge p^{-C'}
\]
for fixed $C'$. All entries are polynomially bounded, and $\beta,\gamma$ are computable as in \lemref{three}. For bounded vectors $l,r$ common to all words, with $l_0r_0$ bounded below by a positive constant, give a word weight
\[
            W_s=l\trans T_{s_1}(tw_1)\cdots T_{s_L}(tw_L)r.
\]
Use the weights of \lemref{three}. Suppose each word gives a distinct answer with probability within $2^{-L}t^3$ of $W_s/\sum_{s'}W_{s'}$, and the total mass of other answers is at most $2^{-L}t^3$. Then, for a sufficiently large initial constant in $p$, every mode comes from a unique word whose signs at the $j_i$ minimize $|\Delta|$. Both threshold tests are NP-hard if an input with these answer probabilities can be constructed in polynomial time.
\end{lemma}
\begin{proof}
The $J$ unchanged factors at each end multiply the second coordinate by $\beta^J\le t^8$. The middle product has bounded norm since each factor has norm at most $1+O_{\poly}(t)$. Thus, after division by $l_0r_0$, we need only the upper left entry, up to an error $O(t^8)$.

In each factor keep $T$ or take a \emph{change}, any other term of \eqref{eq:step}. A single linear change contributes zero since $V_{00}=0$. A lone quadratic change gives $U_{00}t^2w_j^2$ since $V'_{00}=0$. To read two linear changes, start on the right in coordinate zero. At position $\ell$ only $V_{10}$ can move us out. The $\ell-j-1$ intervening factors multiply that component by $\beta^{\ell-j-1}$. To finish in coordinate zero at $j$ we must take $V_{01}$ (\figref{two}). The coefficient is
\[
               (VT^{\ell-j-1}V)_{00}
                     =-\gamma\beta^{\ell-j-1}\qquad (j<\ell).
\]
\par
\input{fig-two}
Thus the divided weight $D_s=W_s/(l_0r_0)$ satisfies
\[
 D_s=1+t^2(C_0+\gamma E(s))+O_{\poly}(t^{5/2}),
 \qquad C_0=U_{00}\sum_j w_j^2 .
\]
A single remainder costs $O_{\poly}(t^{5/2})$ summed over positions. Two changes other than two linear ones cost $O_{\poly}(t^3)$ in all. For $k\ge3$ changes we have at most $L^k$ choices, each of norm at most $(C(p)t)^k$ for a polynomial $C$. The geometric series from $k=3$ on costs $O_{\poly}(t^3)$.

Let $\overline D$ be the average of $D_s$ over all $2^L$ words. For $j<\ell$, changing only $s_j$ pairs opposite contributions to the average of $s_js_\ell$. Thus $E$ averages to zero, including the words that break alternation. The uniform error bound also bounds the average error. Consequently
\[
 \overline D=1+t^2 C_0+O_{\poly}(t^{5/2}),\qquad
 \frac{D_s}{\overline D}
  =1+\frac{t^2\gamma E(s)+O_{\poly}(t^{5/2})}{\overline D}.
\]
Replacing the last denominator by one costs $O_{\poly}(t^4)$. Now $W_s/\sum_{s'}W_{s'}=2^{-L}D_s/\overline D$. Multiplying the allowed error in the actual answer probability $p_s$ by $2^L$ costs at most $t^3$. We obtain
\begin{equation}\label{eq:word}
                  2^L p_s=1+t^2\gamma E(s)+O_{\poly}(t^{5/2}).
\end{equation}
The bound on total mass outside the $2^L$ distinct answers gives $\sum_s p_s\ge 1-2^{-L}t^3$. Their largest probability is at least their average, hence at least $(1-2^{-L}t^3)2^{-L}$. For small $t$ this exceeds $2^{-L}t^3$, so every mode has a unique preimage. Compare its probability with that of a word maximizing $E$. By \eqref{eq:word}, after multiplying by $2^L$, a score loss of $B/4$ would cost $t^2\gamma B/4$. The two error terms together are $O_{\poly}(t^{5/2})$. Dividing by $t^2\gamma B$ leaves $O_{\poly}(\sqrt t)/(\gamma B)=o(1)$ by our choice of $t$. Thus the loss is below $B/4$ for large $p$, and \lemref{three} applies.

For the threshold choose a rational within $2^{-L}t^3$ of
\[
                 2^{-L}\big[1+t^2\gamma(E_0-B/4)\big].
\]
The best score is $E_0$ if $\Delta$ can vanish, and at most $E_0-B/2$ otherwise. The ideal separation on either side is therefore $2^{-L}t^2\gamma B/4$. The same comparison absorbs the error in \eqref{eq:word} and the rounding error, leaving a margin of at least $2^{-L}t^3$. The required precision uses $O(L+p^6)$ bits plus polynomially many guard bits for products. Take $\eta=2^{-L-1}t^3$ for both strict tests since the threshold lies in $(0,1)$. The constructed instance fixes the answer law and hence its maximum even with several modes.
\end{proof}

\asks{Which terms distinguish the two sums}
Take the four integers in \figref{three}. Start with alternating triples whose first signs give $3-5-6+8=0$. Reverse every sign in the last two triples. We now have $3-5+6-8=-4$. By \lemref{three} the score drops by $B\cdot4^2/2=8B$. Only pairs with one position on each side of the gap between the second and third triples can contribute to this difference.

Consider the upper left entry used in the proof of \lemref{matrix}, after keeping only coordinate~$0$ at the two outer ends. Replace the product $T^r$ of the $r$ unchanged steps in the middle gap by $\operatorname{diag}(1,0)$. Each nonzero pair term across the gap uses coordinate~$1$ there (\figref{two}). The replacement sets all these contributions to zero. The upper left entries for the two words now agree through second order. The discarded term was precisely what allowed us to compare them.

\props{A positive example}
Take $\beta=1/2$, $l=r=(1,0)\trans$ and $T_s(v)=T+svV$ with $V_{01}=1$, $V_{10}=-1$ and zero diagonal. Then $\gamma=1$. In coordinates $(x+y,x-y)$ the factors and ends become
\[
  \begin{pmatrix}3/4&1/4-sv\\1/4+sv&3/4\end{pmatrix},
  \qquad l\trans=(1/2,1/2),\qquad r=(1,1)\trans .
\]
The two choices are transposes with positive entries for $0\le v\le1/8$. We can see the effect of a single intervening step exactly. In the original basis,
\[
              l\trans T_s(v)\,T\,T_{s'}(v)r=1-ss'\beta v^2 .
\]
Replacing the middle $T$ by $\operatorname{diag}(1,0)$ gives one for all four choices of signs.

For the reduction take $v=tw_j$ at step $j$. These values are rational by \eqref{eq:moments}. Summing over both signs gives $2T$ in the original basis, so $\sum_s W_s=2^L$. Thus \lemref{matrix} applies to the exact probabilities $2^{-L}W_s$.

For search we must also recover the word efficiently. In \secref{strip} we obtain the matrices from moving endpoints and check the sign of $\det V$ before changing basis.

%% file: fig-three.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\node[anchor=west,font=\small\bfseries,inner sep=0pt] at (-.21,3.30) {Triples};
\draw[draw=faded!60,line width=.5pt] (-.20,2.82)--(15.27,2.82);
\foreach \x/\integer/\s/\t in {2.93/3/+/{-},5.86/5/-/{+},8.79/6/-/{+},11.72/8/+/{-}}{
  \node[font=\small\bfseries] at (\x-.66,3.30) {\integer};
  \node[circle,fill=tint,text=black,draw=sea,line width=1.25pt,font=\small\bfseries,inner sep=0pt,minimum size=14pt] at (\x,3.30) {$\s$};
  \foreach \dx/\sign in {.58/\t,1.16/\s}
    \node[circle,fill=mist!70,draw=faded!55,line width=.45pt,text=black,inner sep=0pt,minimum size=14pt] at (\x+\dx,3.30) {$\sign$};
}
\node at (14.50,3.30) {$\Delta=0$};
\foreach \y/\pair/\x/\m/\h/\wt/\coef in {2.19/{1,2}/6.781/D/3D/+15/-5,-.45/{1,4}/11.381/3D/D/-24/+8}{
 \node at (.66,\y) {$(\pair)$};
 \draw[draw=faded!67,line width=.5pt] (1.37,\y-.41)--(1.37,\y+.41);
 \node[anchor=east,inner sep=1.5pt,font=\normalsize] at (2.25,\y) {$-\Bigl[$};
 \fill[sea!21!white] (2.25,\y-.42) rectangle (4.55,\y+.42);
 \fill[apricot!54!white] (4.55,\y-.42) rectangle (\x,\y+.42);
 \fill[iris!16!white] (\x,\y-.42) rectangle (13.681,\y+.42);
 \draw[soft] (2.25,\y-.42) rectangle (13.681,\y+.42) (4.55,\y-.42)--(4.55,\y+.42) (\x,\y-.42)--(\x,\y+.42);
 \foreach \midpoint/\factor in {3.40/{(+3\beta^D)},{.5*(4.55+\x)}/{\beta^{\m-3}},{.5*(13.681+\x)}/{(\coef\beta^{\h})}}{
  \node[inner sep=0pt,font=\normalsize] at ({\midpoint},\y) {$\factor$};
 }
 \foreach \p in {4.55,\x}\node[inner sep=0pt,minimum size=11pt,circle,fill=white] at (\p,\y) {$\times$};
 \node[anchor=west,inner sep=1.5pt] at (13.681,\y) {$\Big] ={\wt B}$};
}
\foreach \x/\val in {2.25/0,4.55/100,6.781/197,11.381/397,13.681/497}{
  \draw[soft] (\x,1.13)--(\x,.93) node[below,inner sep=2pt] {$\val$};
}
\draw[soft] (2.25,1.03)--(13.681,1.03);
\node[align=center,inner sep=0pt] at (.79,.90) {Cumulative\\exponent};
\foreach \x in {6.781,11.381}
  \draw[draw=iris,line width=.64pt] (\x,1.20)--(\x,1.65) (\x,.47)--(\x,.09);
\draw[draw=iris,{Stealth[length=4pt]}-{Stealth[length=4pt]},line width=.88pt]
 (6.781,1.40)--(11.381,1.40) node[midway,fill=white,inner sep=3pt] {$2D=200$};
\end{tikzpicture}
\caption{The first sign in each triple has a thick outline. Together they give $3-5-6+8=0$. We omit signs of weight zero. For $(i,j)=(1,2)$ and $(1,4)$, multiply $\sigma_iP_i^*(\beta)$, the gap factor and $\sigma_jP_j(\beta)$, then reverse the sign. The widths give exponents $Di$, $D(j-i)-3$ and $D(5-j)$ for the example $D=100$. The gap counts positions strictly between triples. It gains $2D$ as the last exponent loses $2D$. Both bars end at $497$, so $B=\beta^{5D-3}=\beta^{497}$.}\label{fig:three}
\end{figure}

%% file: fig-two.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\tikzset{rowstate/.style={circle,fill=white,draw=ink,inner sep=0pt,minimum size=14pt,line width=.85pt,text=black},
         rowone/.style={rowstate,fill=tint,draw=sea,line width=1.15pt,double=white,double distance=.7pt,text=black,font=\small\bfseries}}
\foreach \a/\b/\kw in {0/2.86/{Step $j$},2.86/7.04/{$m=\ell-j-1\geq 0$},7.04/9.90/{Step $\ell$},10.20/13.01/{End factors},13.12/15.57/{Add rows}}{
 \node[anchor=base,font=\small\bfseries] at ({(\a+\b)/2},2.31) {\kw};
 \draw[draw=faded!60,line width=.49pt] (\a+.07,2.12)--(\b-.07,2.12);
}
\foreach \x/\y/\k in {0/1.29/0,2.86/1.29/0,7.04/1.29/0,9.90/1.29/0,0/.10/0,2.86/.10/1,7.04/.10/1,9.90/.10/0}{
  \ifnum\k=1
   \node[rowone] at (\x,\y) {$1$};
  \else
   \node[rowstate] at (\x,\y) {$0$};
  \fi
}
\foreach \x in {0,7.04}{
 \draw[draw=rust,line width=.77pt] (\x+.25,1.29)--(\x+1.26,1.29) (\x+1.60,1.29)--(\x+2.61,1.29);
 \node[text=black,inner sep=0pt] at (\x+1.43,1.29) {$\times$};
 \node[anchor=south] at (\x+1.43,1.36) {$V_{00}=0$};
}
\draw[arr,draw=faded] (3.127,1.29)--(6.773,1.29) node[midway,above,text=black] {$T_{00}^m=1$};
\draw[arr,draw=iris,line width=1.28pt,line cap=butt,dash pattern=on 4.3pt off 1.8pt] (.267,.10)--(2.55,.10) node[midway,above,text=black] {$V_{01}$};
\draw[arr,draw=sea,line width=1.45pt] (3.17,.10)--(6.73,.10) node[midway,above,font=\normalsize,text=black] {$T_{11}^m=\beta^m$};
\draw[arr,draw=iris,line width=1.28pt,line cap=butt,dash pattern=on 4.3pt off 1.8pt] (7.35,.10)--(9.633,.10) node[midway,above,text=black] {$V_{10}$};
\node at (11.605,1.29) {$0\cdot 0=0$};
\node[text=black] at (11.605,.10) {$V_{01}V_{10}=-\gamma$};
\node at (14.345,1.29) {$0$};
\node[font=\normalsize] at (14.345,.10) {$-\gamma\beta^m$};
\node[inner sep=0pt] at (14.345,.746) {$\boldsymbol+$};
\end{tikzpicture}
\caption{Each arrow goes from a row index to a column index. A double circle marks state $1$. A dashed arrow changes state. The proof applies the factors from right to left. Multiply along each path and add to get $(VT^mV)_{00}=-\gamma\beta^m$. Since $T$ is diagonal, the middle index stays fixed for $m$ steps, each worth $1$ above or $\beta$ below. For $\ell=j+1$ the empty product is $1$, giving $-\gamma$. For $\ell=j+2$ we get $-\gamma\beta$.}\label{fig:two}
\end{figure}

%% file: strip.tex
\section{A trapezoidal map of disjoint segments}\label{sec:strip}

Without crossings, where can a sweep read a sign? Put every segment across one vertical line. Given the order of the endpoint abscissas, the vertical order on that line determines the whole sweep. All insertions precede all removals and every active order is a subsequence. Predicting even the common order is hard.

For independent heights with common log-concave error density $f$, sorting the centres gives a most likely order \cite[Theorem~4.1]{nomakuchi}. Indeed for $a\le b$ and $x\le y$,
\[
 f(x-a)f(y-b)\ge f(x-b)f(y-a).
\]
The left arguments lie between the right ones and have the same sum. This verifies the \emph{decreasing in transposition} condition. Remove inversions and integrate over ordered heights. For Gaussians of equal variance see also \cite[Theorem~1 of the author version]{palmer}. The disk marginal is concave on its support, hence log-concave. For segments one height mixes two endpoints. Disjointness also requires the same order at both ends of each overlap.

Perturb endpoints independently as in \secref{model}. We condition on disjoint closed segments. We may further require a common vertical transversal, either somewhere or at a given rational abscissa. We require positive probability for the conditioning event. An \emph{unlabelled table} lists, for each endpoint, its mate and both vertical targets, up to renaming. Wettstein's diagram \cite[Definition~2 and p.~4 of the preprint]{wettstein} lists, from left to right, the endpoints visible below and above each matching edge and both lists at infinity. His drawings preserve left endpoints.

\begin{theorem}\label{th:strip}
Under each of these conditioning rules, finding a mode and both threshold tests are NP-hard for the labelled trapezoidal map, even for just the downward targets. The same holds for the unlabelled table of both targets and for Wettstein's diagram, whether renaming preserves left endpoints or may exchange the ends of each segment. With a common transversal the hardness includes the labelled order on it. The nominal segments can already be disjoint and meet a common vertical line.
\end{theorem}

Acceptance can be rare. We integrate over heights to apply \lemref{matrix}. To check how the geometry survives conditioning, take \lemref{det} as stated and continue at \secref{real}.

\subsection{A single segment followed by a pair}\label{sec:stack}

Raising a long segment gives more room below it and less above. To measure the effect, put alternately one and two short segments in the gaps.

Measure horizontal distance $z$ in units of a large $W$ and height in noise units. Take $p,t$ and $L=O(p^6)$ from \lemref{matrix}. For $c=1/2$ and $W\gg H\gg H_1\gg1$ put
\[
 y_j(z)=j(2c+Hz),\qquad m_j(z)=y_j(z)+c+(H-H_1)z .
\]
Draw $2L+1$ long segments called \emph{carriers} near $y_j$, $0\le j\le 2L$, from just left of zero to far beyond five. In gap $j$ just above carrier $j$, the reference line $m_j$ has lower and upper clearances $c+(H-H_1)z$ and $c+H_1z$. Both grow large near four. At $z=v/H$ they are $c+(1-H_1/H)v$ and $c+(H_1/H)v$. Thus mainly the lower one varies near zero.

For $1\le i\le L$ draw one segment in gap $2i-2$ on the reference line from near zero to near four. In gap $2i-1$ start $B_i^\pm$ on the reference line at $\pm v_i/H$ and end them near four at offsets $\pm d_i$, with $v_i,d_i\ge0$ of order at most $t$. Nest the projection of $B_i^+$ strictly inside that of $B_i^-$ and raise $B_i^+$ slightly. Set $s_i=+1$ when the inner segment $B_i^+$ lies above the outer one $B_i^-$. For $v_i>0$ the later start gives $B_i^+$ more room below (clearance $c+v_i$ in the ideal comparison), favouring $-1$. The offset at the other end favours $+1$.

Add $q=p^8$ auxiliary segments on each side of each carrier, running from near three to near five (\figref{stack}(a)). At three their heights are widely spaced in a fixed order. At five they almost agree with the carrier. Disjointness requires the same order at both ends. In the ideal comparisons near five the carrier error $X_j$ must have the middle rank among $2q+1$ independent vertical errors, in the order fixed at three. This concentrates $X_j$ near zero. The carrier is so long that the same $X_j$, its left endpoint error, serves at zero, three, four and five.

\input{fig-stack}

\props{Reading a word}
Assume the endpoint abscissas occur in known order. All segments cross $z=7/2$ in a fixed order except within pairs. The word determines every wall by a sweep in both directions.

The inner segment's left endpoint sees the outer segment below exactly for $+1$ (\figref{stack}(b)). Thus the labelled downward targets recover the word.

If all labels are lost, how do we even find the two segments for position $i$? Direct each wall between two segments upwards. All these arrows respect the common vertical order, since two disjoint segments keep their order throughout their overlap. Moreover, every two consecutive segments in the common order share a wall. At the later of their two starts both are present. Any segment between them there would still separate them at $z=7/2$.

Consequently the arrows contain a directed path through all the segments. A topological sort has only one possible result. Count from the bottom in this order. Before the first pair come two carriers, their $4q$ auxiliary segments and one single segment. Thus the pair occupies positions $4q+4,4q+5$, counting from one. Each subsequent pair is $4q+5$ positions farther up. We know which one is higher. To tell which one is inner, examine the endpoints. Both ends of the inner segment see the outer one and neither end of the outer sees the inner. Thus the sign is positive exactly when the higher segment has the two views. This polynomial-time test permits exchanging endpoint names. Wettstein's lists give the same targets. Hence \lemref{read} applies in both directions on the good event.

\subsection{Integrating over the carrier heights}\label{sec:integrate}

The ideal order tests near five use disjoint groups. In each, fix the complete order, putting the carrier error $X_j$ in the middle. Given $X_j=x$, the $q$ errors below it must all be smaller than $x$, and only one of their $q!$ equally likely orders is allowed. The errors above it meet an independent requirement. Thus the density of the carrier error together with success in this group is
\[
 \phi(x)\,\frac{\Phi(x)^q}{q!}\,
              \frac{(1-\Phi(x))^q}{q!}.
\]
Its integral is $1/(2q+1)!$ since all orders have the same probability. Given success in all groups, the $X_j$ remain independent with common density proportional to $\phi(x)[\Phi(x)(1-\Phi(x))]^q$. The factorials disappear on normalization. We need them again when estimating the cost of conditioning. Restrict each $X_j$ for now to $I=[-1/8,1/8]$ and call the resulting common law $\mu$. We bound the lost probability in \lemref{det}.

Let $x,y\in I$ be the errors of the carriers below and above a gap. The height error of a single short segment at its start must belong to $(x-c,c+y)$. Denote its probability by
\begin{equation}\label{eq:single}
              K(x,y)=\Phi(c+y)-\Phi(x-c).
\end{equation}
Put $K_v(x,y)=\Phi(c+y)-\Phi(x-c+v)$. In a pair with $v_i=v$, the upper limit $c+y$ is common to both errors. The outer segment has lower limit $x-c+v$, the inner one $x-c-v$. Thus their intervals have probabilities $K_v,K_{-v}$. Compare the two errors where the inner segment starts.

For $+1$ the inner error is higher, so both errors lie in the narrow interval. Either order there is equally likely. For $-1$ start with both errors in the wider interval, the outer error higher. This counts a forbidden pair exactly when the higher error falls below $x-c+v$. Then \emph{both} errors lie in the extra part of the wider interval. Subtracting this ordered region gives
\begin{equation}\label{eq:areas}
       P_+(v)=\tfrac12 K_v(x,y)^2,\qquad
       P_-(v)=\tfrac12 K_{-v}^2-\tfrac12(K_{-v}-K_v)^2 .
\end{equation}
Here we square function values. In \secref{ends}, $K^2$ meant composition. Applying $\Phi$ gives uniform coordinates, hence two areas (\figref{areas}) with sum $K_vK_{-v}$.
\input{fig-areas}

At the right the same order must hold. Write $\varepsilon_1,\varepsilon_2$ for the independent vertical errors of the outer and inner right endpoints. The offsets are $-d,d$, respectively, so the inner segment is above the outer one with probability $\Psi(d)=\Pr(\varepsilon_1-\varepsilon_2<2d)$. By symmetry the kernel for sign $s$ is
\[
           A_s(v,d)=P_s(v)\Psi(sd),\qquad
           A=A_s(0,0)=K(x,y)^2/4.
\]
Consider one single segment and the following pair. If the three successive carrier errors are $x,z,y$, their joint comparison probability is $K(x,z)A_s(v,d)(z,y)$ by independence of the short segments. We must average the product over the \emph{same} $z$ in both factors. This is composition of kernels, now integrating against $\mu$. Repeating the operation, up to the common probability of the carrier restrictions, the joint weight of a word and acceptance is
\begin{equation}\label{eq:wordop}
 \big\langle\one,(K A_{s_1})\cdots(K A_{s_L})\one\big\rangle_\mu .
\end{equation}
Here $A_{s_i}$ stands for $A_{s_i}(v_i,d_i)$. Why put a single segment first? By \eqref{eq:single},
\[
      (K f)(x)=\int\Phi(c+y)f(y)\dd\mu(y)
                     -\Phi(x-c)\int f(y)\dd\mu(y).
\]
Whatever function $f$ the later gaps supply, only the two displayed integrals are needed at $x$. This is the reason for alternating singles and pairs. The next step can be computed with a $2\times2$ matrix even though the carrier heights vary continuously.

\subsection{Why the interaction is negative}\label{sec:det}

Asymmetry in \eqref{eq:single} prevents direct use of \eqref{eq:negative}. One determinant gives the decay rate $\beta$. Once we balance the orders, another gives $\gamma$ and hence the sign of the interaction.

The single segment leaves a function in the span of $1$ and $\Phi(x-c)$. Centre the second function and change its sign. For $X$ of law $\mu$ put $a(x)=\Phi(c-x)-\E\Phi(c-X)$ and $h=2\E\Phi(c-X)-1$. With $u(x)=(1,a(x))\trans$, symmetry gives
\[
 K(x,y)=h+a(x)+a(-y)=u(x)\trans \Gamma u(-y),\qquad
 \Gamma=\begin{pmatrix} h&1\\1&0\end{pmatrix}.
\]
For any continuous kernel $B$ define two ordinary matrices using independent $X,Y$ of law $\mu$,
\begin{equation}\label{eq:compress}
 C_B=\E[u(-X) B(X,Y)u(Y)\trans],\qquad M_B=\Gamma C_B.
\end{equation}
To follow the two integrations, let the next part of the drawing have weight $w(y)=u(y)\trans\zeta$. Integrating the pair first gives $(Bw)(z)=\int B(z,y)u(y)\trans\zeta\,\dd\mu(y)$. For the single segment substitute the formula for $K(x,z)$ to get
\[
 (KBw)(x)=u(x)\trans\Gamma
 \left[\int\!\!\int u(-z)B(z,y)u(y)\trans\,\dd\mu(y)\dd\mu(z)\right]\zeta.
\]
The bracket is $C_B$. In particular the minus sign belongs to $z$, the height shared by $K$ and $B$. Each further pair of gaps changes just the two coordinates of $\zeta$.

With $e_0=(1,0)\trans$ the rightmost function is $\one=u(\cdot)\trans e_0$. At the left end $\E u(X)=e_0$ by centring. Thus \eqref{eq:wordop} equals $e_0\trans M_{A_{s_1}}\cdots M_{A_{s_L}} e_0$. Also $\det M_B=-\det C_B$ since $\det\Gamma=-1$.

\begin{lemma}\label{lem:det}
For either law, the conditional probability that a given carrier error leaves $I$ after the order test is $e^{-\Omega(q)}$. For all large $q$ there exist $\nu>0$, an invertible matrix $S$ and real $\kappa,\lambda$ such that for $0\le v\le1/8$ and $d=\kappa v+\lambda v^2$, the matrices $T_s(v)=S^{-1}M_{A_s(v,d)}S/\nu$ have expansion \eqref{eq:step}, uniformly in $q$, with $V_{00}=V'_{00}=0$. The quantities $\kappa,\lambda,\nu^{-1},S,S^{-1},U,V,V'$ are uniformly bounded, and $\kappa$ and $S_{00}(S^{-1})_{00}$ are bounded below by a positive constant. Both $\beta$ and $\gamma$ are positive of order $q^{-2}$.
\end{lemma}
\begin{proof}
The size of a carrier error controls both determinants. For the unperturbed pair we need the decay rate of the second coordinate. For the change we need to know whether two distant choices favour agreement.

\props{The middle rank}
Before truncation put $z=\Phi(x)$. Since $\dd z=\phi(x)\dd x$, the density in this new variable is proportional to
\[
 [z(1-z)]^q=4^{-q}\big(1-4(z-1/2)^2\big)^q
       \le4^{-q}\exp\big(-4q(z-1/2)^2\big).
\]
The integral is $O(4^{-q}/\sqrt q)$. On $|z-1/2|\le1/(4\sqrt q)$ the power in parentheses is at least $(1-1/(4q))^q\ge3/4$, giving the matching lower bound. This small interval lies inside $\Phi(I)$ for large $q$. Outside $\Phi(I)$, $|z-1/2|$ exceeds a fixed positive constant. Dividing the resulting tail bound by the lower bound for the integral gives $\sqrt q\,e^{-\Omega(q)}=e^{-\Omega(q)}$.

We now work with the truncated law $\mu$. The density $\phi$ is bounded above and away from zero on $I$, so $|x|$ and $|\Phi(x)-1/2|$ are comparable there. Put $u=\sqrt q\,(z-1/2)$. The unnormalized absolute moment of order $j$ is at most
\[
 C_j 4^{-q}q^{-(j+1)/2}
        \int_{\mathbb R}|u|^j e^{-4u^2}\,\dd u .
\]
Divide by the integral over $\Phi(I)$, of order $4^{-q}/\sqrt q$. On $1/8\le |u|\le1/4$ we retain a fixed fraction of the mass and $x^2$ is at least a constant times $1/q$. Thus
\[
    \E X^2=\Theta(q^{-1}),\qquad \E |X|^j=O(q^{-j/2})\quad(1\le j\le 6).
\]

\props{One determinant formula}
Put $f=\phi(c)>0$ and $b=-\E[Xa(X)]$. On $c-I=[3/8,5/8]$ both densities are smooth. Expand $\Phi(c-x)=\Phi(c)-fx+O(x^2)$. Since $\E X=0$, subtracting the mean gives
\[
 a(x)=-fx+O(x^2+q^{-1}),\qquad
 b=f\E X^2+O(\E|X|^3+q^{-1}\E|X|)\sim f\E X^2.
\]
Thus $b$ has order $q^{-1}$. By symmetry $\E a(-X)=\E a(X)=0$, but
\[
                  \E[Xa(-X)]=b,\qquad \E[Xa(X)]=-b .
\]
These opposite signs will occur in different entries.

Suppose $B$ and its derivatives through order three are uniformly bounded on $I^2$, even if $B$ depends on $q$. Use $B_0,B_x,B_y,B_{xy}$ for the value and derivatives at the origin. We claim that
\[
 C_B=\begin{pmatrix}
 B_0+O(q^{-1})&-bB_y+O(q^{-3/2})\\
 bB_x+O(q^{-3/2})&-b^2 B_{xy}+O(q^{-5/2})
 \end{pmatrix}.
\]
For the top left entry take the expectation of $B_0+B_x X+B_y Y+O(X^2+Y^2)$. Both linear terms vanish. For the lower left entry multiply the same expansion by $a(-X)$. Centring removes $B_0$ and independence removes $B_yY$. This leaves $bB_x$. The remainder has expected magnitude
\[
 O\big(\E[|a(-X)|X^2]+\E|a(-X)|\,\E Y^2\big)=O(q^{-3/2}),
\]
since $|a(x)|=O(|x|+q^{-1})$. For the upper right entry use $a(Y)$ in place of $a(-X)$, giving $-bB_y$.

In the lower right entry, integration against $a(Y)$ removes terms in $X$ alone, and $a(-X)$ removes those in $Y$ alone. We may replace $B(x,y)$ by
\[
 \begin{aligned}
 B(x,y)-B(x,0)-B(0,y)+B_0
 &=\int_0^x\int_0^y\partial_{xy}B(s,z)\dd z\dd s\\
 &=xy\big[B_{xy}+O(|x|+|y|)\big].
 \end{aligned}
\]
The main term has mean $b(-b)B_{xy}$ after multiplication by $a(-X)a(Y)$. For the rest put $b_j=\E[|X|^j|a(X)|]$. The moment bounds give $b_1=O(q^{-1})$ and $b_2=O(q^{-3/2})$. Independence bounds the remainder by $O(b_1 b_2)=O(q^{-5/2})$.

In the determinant of $C_B$ each product has order at most $q^{-2}$. An off-diagonal error $O(q^{-3/2})$ multiplies an entry of order at most $q^{-1}$. Recalling the minus sign from $\det\Gamma$, we obtain
\begin{equation}\label{eq:bothdet}
              \det M_B=b^2(B_0B_{xy}-B_xB_y)+O(q^{-5/2}).
\end{equation}

\props{The two eigenvalues}
If the coefficient of $b^2$ vanishes, \eqref{eq:bothdet} alone leaves the sign open. For $A(x,y)=K(x,y)^2/4$ put $h_*=K(0,0)=2\Phi(c)-1>0$. We have $K_x=-f$, $K_y=f$ and $K_{xy}=0$ at zero. Hence $A_0=h_*^2/4$, $A_x=-h_* f/2$, $A_y=h_* f/2$ and $A_{xy}=-f^2/2$. In particular $A_0A_{xy}-A_xA_y=-h_*^2 f^2/8+h_*^2 f^2/4>0$. Since $h\to h_*$, multiplication by $\Gamma$ now gives
\[
    \det M_A\sim b^2 h_*^2 f^2/8,\qquad
    M_A\longrightarrow
      \begin{pmatrix} h_*^3/4&0\\ h_*^2/4&0\end{pmatrix}.
\]
Write $M=M_A$. Its trace tends to $h_*^3/4>0$ and its determinant tends to zero from above. The discriminant $(\tr M)^2-4\det M$ is therefore positive for large $q$. The larger eigenvalue $\nu$ tends to $h_*^3/4$. The smaller one equals $\det M/\nu$. Writing it as $\nu\beta$ gives $\beta=\det M/\nu^2=\Theta(q^{-2})$.

To see that the change of basis does not magnify the errors, take the two columns of $S$ to be
\[
 \binom{1}{M_{10}/(\nu-M_{11})},\qquad
 \binom{-M_{01}/(M_{00}-\nu\beta)}{1}.
\]
Use row two for the first eigenvector and row one for the second. The other row follows from the characteristic equation. Both denominators tend to $h_*^3/4$. The columns tend to $(1,1/h_*)\trans$ and $(0,1)\trans$, so $S,S^{-1}$ stay bounded and $S_{00}(S^{-1})_{00}\to1$.

\props{Balancing the two orders}
Write $\mathcal T(B)=S^{-1}M_B S/\nu$, so $\mathcal T(A)=T$. This linear map takes a uniform error in the kernel to a matrix error of the same order, since $\mu$ is a probability law and $u,\Gamma,S,S^{-1},\nu^{-1}$ stay bounded.

There are two changes to make, one at each end of the short segments. At the starts put $g_x=\phi(x-c)$ and expand
\[
        K_{\pm v}=K\mp v g_x-v^2\phi'(x-c)/2+O(v^3).
\]
The expansion is uniform since $x-c\pm v$ stays inside $[-3/4,-1/4]$. In \eqref{eq:areas} the subtracted square is $4v^2g_x^2+O(v^3)$ before multiplication by $1/2$. Multiplying also by $\Psi(0)=1/2$, we find
\[
 A_s(v,0)=A+s v D+v^2(D_2+s E)+O(v^3),\qquad
 D=-K(x,y)\phi(x-c)/2,\quad E=\phi(x-c)^2/2 ,
\]
with $D_2=-\big(\phi(x-c)^2+K(x,y)\phi'(x-c)\big)/4$ for both signs.

At the right endpoints we need $2\Psi(sd)$, the ratio to the probability at $d=0$. For the Gaussian, $\Psi(d)=\Phi(\sqrt2\,d)$. For the uniform disk, $\phi$ has an unbounded derivative near $1$ and $-1$. We avoid differentiating there. The density $g$ of $\varepsilon_1-\varepsilon_2$ is $g(z)=\int\phi(x+z)\phi(x)\dd x$. Expanding a square and translating the integral of $\phi^2$ gives
\[
     g(0)-g(z)=\tfrac12\int_{\mathbb R} \big(\phi(x+z)-\phi(x)\big)^2\dd x
                  = O(|z|^{3/2}).
\]
For the last estimate, the Gaussian density has bounded derivative. The disk density, extended by zero, is $1/2$-H\"older because $(1-x^2)_+$ is Lipschitz and $|\sqrt a-\sqrt b|\le\sqrt{|a-b|}$ for $a,b\ge0$. Thus for small $z$ the uniform norm of the difference is $O(\sqrt{|z|})$ in both cases.

Each density increases up to zero and decreases afterwards. Its total variation is $2\phi(0)$. For $z>0$ bound $|\phi(x+z)-\phi(x)|$ by the variation on $[x,x+z]$ and integrate in $x$. Each point of variation is counted over a set of $x$ of length $z$. Hence the integral of the absolute difference is at most $2\phi(0)|z|$, also for negative $z$ by translation. Multiplying the two bounds gives the claimed $O(|z|^{3/2})$. Since $\Psi(sd)-1/2=\int_0^{2sd}g(z)\dd z$, we obtain
\[
   2\Psi(sd)=1+s r d+O(|d|^{5/2}),\qquad
   r=4\int \phi^2=
   \begin{cases}2/\sqrt\pi&\text{for the Gaussian},\\
                 64/(3\pi^2)&\text{for the uniform disk}.
   \end{cases}
\]
Now take $d=\kappa v+\lambda v^2$. In the product $A_s(v,0)\,2\Psi(sd)$ the two linear terms give a mixed term $s^2r\kappa v^2 D$. This is independent of $s$. For bounded $\kappa,\lambda$ we get \eqref{eq:step} with
\[
 V=\mathcal T(D)+r\kappa T,\qquad
 U=\mathcal T(D_2+r\kappa D),\qquad
 V'=\mathcal T(E)+r\lambda T.
\]
We want to cancel an individual preference at both orders, keeping the off-diagonal entries of $V$. Since $T_{00}=1$, the choices
\[
       \kappa=-\mathcal T(D)_{00}/r,\qquad
       \lambda=-\mathcal T(E)_{00}/r
\]
give $V_{00}=V'_{00}=0$.

For any fixed smooth kernel $B$ we have $C_B\to B_0e_0e_0\trans$. Thus $C_B-(B_0/A_0)C_A\to0$. Multiplication by the bounded matrices in $\mathcal T$ gives $\mathcal T(B)_{00}\to B_0/A_0$, since $\mathcal T(A)_{00}=1$. In particular $\kappa,\lambda$ converge and the limit of $\kappa$ is positive since $D_0<0$. This verifies the assumed bounds. The integrated error at the right endpoints is $O(v^{5/2})$ and all other discarded terms are $O(v^3)$. The bounds are uniform for large $q$.

\props{The sign of the interaction}
Put $F=D+r\kappa A$. We have $V=\mathcal T(F)$, so
\[
                  \gamma=\det V=\det M_F/\nu^2 .
\]
Since $r\kappa\to-D_0/A_0$, we have $F_0=o(1)$. The kernels $F$ have uniformly bounded derivatives through order three on $I^2$, so $F_0 F_{xy}=o(1)$. In \eqref{eq:bothdet} it remains to determine the sign of $-F_xF_y$. At the origin the gradient of $F$ tends to
\[
       \nabla D-\frac{D_0}{A_0}\nabla A
           = A_0\nabla(D/A),\qquad
       \frac{D}{A}=\frac{-2\phi(x-c)}{K(x,y)}.
\]
The two derivatives of this last quotient at the origin are
\[
 (D/A)_x=-\frac{2\phi'(-c)}{h_*}-\frac{2f^2}{h_*^2}<0,
 \qquad
 (D/A)_y=\frac{2f^2}{h_*^2}>0 .
\]
Here $K_x=-f$, $K_y=f$ and $\phi'(-1/2)>0$ for both laws. Thus $-F_xF_y$ tends to a strictly positive constant. In \eqref{eq:bothdet} the main term has order $q^{-2}$ and dominates the $O(q^{-5/2})$ error. Dividing by $\nu^2$ gives $\gamma=\Theta(q^{-2})>0$.
\end{proof}

Thus $V_{01}V_{10}=-\gamma<0$. Opposite signs gain at second order (\figref{two}). Each intervening pair costs a factor $\beta$, which \lemref{three} compensates for.

%% file: fig-stack.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
\begin{scope}[x=1.12cm,y=1cm]
  \ftitle{3.29}{5.36}{(a) Ranks from below ($q=1$)}
  \fill[mist] (5.94,1.73) rectangle (6.91,3.262);
  \draw[hiddenline,draw=ink,-{Latex[length=1.85mm,width=1.28mm]}] (3.5,-.59)--(3.5,4.61);
  \node[inner sep=0pt] at (3.5,4.835) {Rank at $z=7/2$};
  \foreach \n in {0,1,2}{
    \draw[draw=ink,line width=1.07pt] (-.26,{\n*(1.29-.18*.26)})--(5.32,{\n*(1.29+.18*5.32)});
    \foreach \x in {5.43,5.55,5.67}\fill[ink] (\x,{\n*(1.29+.18*\x)}) circle(.72pt);
    \foreach \v in {-1,1}{
      \draw[draw=iris,line width=.72pt] (3,{\n*(1.29+.18*3)+\v*.464}) node[pto,draw=iris] {}--(5,{\n*(1.29+.18*5)+\v*.144});
    }
  }
  \node[anchor=east,text=black,inner sep=1pt] at (2.78,4.17) {auxiliary};
  \draw[draw=ink,line width=1pt] (0,.54) node[pt] {}--(4,1.02) node[pt] {};
  \draw[altline,line cap=butt,dash pattern=on 5.45pt off 1.8pt] (-.17,{1.75-.268*.17}) node[minus,solid,line width=.6pt] {}--(4.17,{1.75+.268*4.17}) node[minus,solid,line width=.6pt] {};
  \draw[markline] (.17,{2.015+.302*.17}) node[plus] {}--(3.83,{2.015+.302*3.83}) node[plus] {};
  \node[inner sep=0pt,text=black] at (2.188,3.029) {$B_1^+$};
  \node[inner sep=0pt,text=black] at (2.188,2.031) {$B_1^-$};
  \node[anchor=base] at (1.45,.17) {carrier};
  \draw[arr,draw=faded] (-.26,-.78)--(5.22,-.78) node[right] {$z$};
  \foreach \x in {0,3,4,5}{\draw[soft] (\x,-.69)--(\x,-.87) node[below] {$\x$};}
  \foreach \h/\r in {0/2,1.92/6,3.84/11}{
    \draw[draw=ink,line width=1.2pt] (6.03,\h)--(6.29,\h);
    \node[inner sep=0pt] at (6.65,\h) {\r};
  }
  \foreach \h/\r in {-.384/1,.384/3,1.536/5,2.304/7,3.456/10,4.224/12}{
    \node[pto,draw=iris,minimum size=4.7pt] at (6.16,\h) {};
    \node[inner sep=0pt] at (6.65,\h) {\r};
  }
  \node[pt] at (6.16,.96) {};
  \node[inner sep=0pt] at (6.65,.96) {4};
  \node[inner sep=0pt,anchor=east] at (5.81,.96) {single};
  \foreach \h/\r/\style/\col/\name in {2.688/8/minus/black/{outer},3.072/9/plus/black/{inner}}{
    \node[\style] at (6.16,\h) {};
    \node[inner sep=0pt,font=\small\bfseries,text=\col] at (6.65,\h) {\r};
    \node[inner sep=0pt,anchor=east,text=\col] at (5.81,\h) {\name};
  }
  \node at (6.41,4.835) {Rank};
\end{scope}
\begin{scope}[shift={(8.46,0)},x=1.12cm,y=1cm]
  \ftitle{3.06}{5.36}{(b) Look down from the circled end}
  \foreach \yy/\ord/\ii/\oo/\hi/\lo in {2.35/{+1}/1.96/1.17/9/8,-.75/{-1}/1.17/1.96/8/9}{
    \begin{scope}[shift={(0,\yy)}]
      \fill[mist] (5.919,-.19) rectangle (6.49,2.15);
      \fill[mist] (3.417,-.19) rectangle (3.583,2.21);
      \draw[draw=faded,dotted,line width=.56pt] (3.5,-.19)--(3.5,2.21);
      \node[inner sep=0pt] at (3.5,2.46) {Cut at $z=7/2$};
      \draw[draw=ink,line width=1.07pt] (-.26,0)--(5.32,0);
      \foreach \x in {5.43,5.55,5.67} \fill[ink] (\x,0) circle(.72pt);
      \draw[draw=iris,line width=.72pt] (3,.61) node[pto,draw=iris] {}--(5,.17);
      \draw[altline,line cap=butt,dash pattern=on 5.45pt off 1.8pt] (-.17,\oo) node[minus,solid,line width=.6pt] {}--(4.17,\oo) node[minus,solid,line width=.6pt] {};
      \draw[markline] (.17,\ii) node[plus] {}--(3.83,\ii) node[plus] {};
      \node[inner sep=0pt] at (1.79,1.565) {$s_1=\ord$};
      \node[inner sep=0pt] at (1.055,.226) {carrier};
      \node[inner sep=0pt,anchor=east,text=black] at (2.76,.607) {auxiliary ($z\simeq 3$)};
      \node[inner sep=0pt,anchor=east,text=black] at (5.802,\ii) {inner $B_1^+$};
      \node[inner sep=0pt,anchor=east,text=black] at (5.802,\oo) {outer $B_1^-$};
      \node[inner sep=0pt] at (6.19,2.46) {Rank};
      \foreach \y/\r in {0/6,.5/7} \node[inner sep=0pt] at (6.19,\y) {\r};
      \node[inner sep=0pt,font=\small\bfseries,text=black] at (6.19,\ii) {\hi};
      \node[inner sep=0pt,font=\small\bfseries,text=black] at (6.19,\oo) {\lo};
      \draw[arr,draw=ink!78!white,shorten <=3.4pt] (3.83,\ii)--(3.83,\oo);
      \ifnum\hi=9
        \draw[arr,line width=1.42pt,-{Latex[length=2.30mm,width=1.61mm]},shorten <=4pt] (.17,\ii)--(.17,\oo);
      \else
        \draw[arr,line width=1.42pt,-{Latex[length=2.30mm,width=1.61mm]},shorten <=4pt] (.17,\ii)--(.17,0);
        \draw[arr,draw=ink!78!white,shorten <=4pt] (.17,\ii)--(.17,\oo);
        \draw[arr,draw=iris,line cap=butt,dash pattern=on 1.5pt off 1.3pt,shorten <=3.4pt] (3.83,\ii)--(3.83,.4274);
      \fi
      \draw[draw=white,line width=3.2pt] (.17,\ii) circle(4.65pt);
      \draw[draw=ink,line width=.84pt] (.17,\ii) circle(5.2pt);
    \end{scope}
  }
\end{scope}
\end{tikzpicture}
\caption{In (a), $q=1$ auxiliary per side of each carrier gives $3+1+3$ segments below the pair at ranks $8,9$. For $q=p^8$, pair $i$ has ranks $(4q+5)i-1$ and $(4q+5)i$. Carriers extend to $R^{12}$. We enlarge the gaps and spread ends near $0$ and $4$. See Table~\ref{tab:positions} for positions and Section~\ref{sec:real} for the multiples of $R^2$ added to $Wz$. In (b), we redraw ranks $6$ to $9$ at $z=7/2$ for $q=1$, preserving endpoint order in $z$. Slopes may change. The thick ray from $B_1^+$ hits $B_1^-$ for $s_1=+1$. For $s_1=-1$ it hits the carrier. Long dashes join the square endpoints of the outer segment. An auxiliary starting near $3$ stops the vertical ray with short dashes. The two solid rays between the paired segments identify the inner one. Both its ends see the outer segment. Neither outer end sees the inner segment.}\label{fig:stack}
\end{figure}

%% file: fig-areas.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper]
  \ftitle{2.245}{5.37}{(a) Which segment is higher?}
  \fill[iris!16!white] (0,1.27)--(1.27,1.27)--(4.49,4.49)--(0,4.49)--cycle;
  \fill[sea!16!white] (1.27,1.27)--(4.49,1.27)--(4.49,4.49)--cycle;
  \draw[draw=iris!73!ink,line width=.77pt,dash pattern=on 2.1pt off 1.84pt] (1.27,1.27)--(1.27,4.49);
  \node[align=center] at (3.35,2.09) {$P_+$\\inner higher};
  \node[align=center] at (2.46,3.885) {$P_-$\\outer higher};
  \fill[pattern=north west lines,pattern color=rust!65!white] (0,0)--(1.27,1.27)--(0,1.27)--cycle;
  \draw[draw=rust!71!white,line width=.78pt] (0,0)--(1.27,1.27);
  \node[anchor=west,text=black,inner sep=0pt] at (1.91,.82) {Exclude $\tfrac12 \delta_v^2$};
  \draw (0,1.27) rectangle (4.49,4.49);
  \draw[draw=iris,line width=1.1pt] (1.27,1.27)--(4.49,4.49);
  \draw[hiddenline] (1.27,1.27)--(1.27,0) (4.49,1.27)--(4.49,0);
  \draw[preaction={draw=white,line width=2.55pt},draw=rust!68!ink,line width=.82pt] (.396,.82)--(1.76,.82);
  \node[circle,inner sep=0pt,minimum size=4pt,fill=rust!68!ink,draw=white,line width=.75pt] at (.396,.82) {};
  \draw[arr] (0,0)--(0,4.92);
  \draw[arr] (0,0)--(5.07,0);
  \foreach \x/\n in {1.27/\delta_v,4.49/K_{-v}}{
    \draw (\x,0)--(\x,-.075) node[below,inner sep=2pt] {$\n$};
    \draw (0,\x)--(-.075,\x) node[left,inner sep=2pt] {$\n$};
  }
  \node[inner sep=0pt] at (-.22,-.25) {$0$};
  \node[rotate=90] at (-1.02,2.60) {$u(\text{outer error})$};
  \node at (2.82,-.32) {$u(\text{inner error})$};
  \node[anchor=base] at (2.245,-1.04) {$P_-=\tfrac12 K_{-v}^2-\tfrac12\delta_v^2$};
  \begin{scope}[shift={(6.36,0)}]
    \ftitle{4.15}{5.37}{(b) Which part of $P_-$ has no match?}
    \fill[lavender] (0,1.27) rectangle (1.27,4.49);
    \fill[pattern=north east lines,pattern color=iris!45] (0,1.27) rectangle (1.27,4.49);
    \draw[draw=iris,line width=1.25pt] (0,1.27) rectangle (1.27,4.49);
    \node[text=black,font=\small\bfseries,fill=white,inner sep=1.8pt] at (.635,2.88) {$\delta_v K_v$};
    \foreach \x/\col in {1.27/{iris!16!white},5.08/{sea!16!white}}{
       \begin{scope}[shift={(\x,1.27)}]
         \filldraw[fill=\col] (0,0)--(0,3.22)--(3.22,3.22)--cycle;
         \draw[draw=iris,line width=1.1pt] (0,0)--(3.22,3.22);
         \node at (1.01,2.21) {$\tfrac12 K_v^2$};
       \end{scope}
    }
    \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,1.10)--(4.49,1.10) node[below=4pt,midway] {$P_-$};
    \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (5.08,1.10)--(8.30,1.10) node[below=4pt,midway] {Reflected $P_+$};
    \foreach \x/\y/\w in {0/1.27/\delta_v,1.27/4.49/K_v,5.08/8.30/K_v}{
      \draw[soft] (\x,4.71)--(\x,4.91) (\y,4.71)--(\y,4.91)
        (\x,4.81)--(\y,4.81) node[midway,fill=white,inner xsep=3pt,inner ysep=0pt] {$\w$};
    }
    \draw[decorate,decoration={brace,amplitude=4pt}] (-.14,1.27)--(-.14,4.49) node[left=4pt,midway] {$K_v$};
    \node[anchor=base] at (4.15,-.28) {$\delta_v=K_{-v}-K_v$};
    \node[anchor=base] at (4.15,-1.04) {$P_--P_+=\delta_v K_v$};
  \end{scope}
\end{tikzpicture}
\caption{Fix $x,y\in I$ and a small $v>0$. Under $u(t)=\Phi(t)-\Phi(x-c-v)$, the inner and outer intervals become $(0,K_{-v})$ and $(\delta_v,K_{-v})$. We enlarge $\delta_v$ for clarity. In (a), the rectangle has area $P_-+P_+=K_vK_{-v}$. These are ideal left-end probabilities before acceptance. The hatched triangle lies outside. Reflect the triangle for $P_+$ across the diagonal in (a). In (b), only the hatched strip in $P_-$ has no match. Multiply $P_s$ by $\Psi(sd)$, the probability of the same order at the right end, for ideal acceptance of this pair with sign $s$.}\label{fig:areas}
\end{figure}

%% file: real.tex
\subsection{Realizing the comparisons with uncertain endpoints}\label{sec:real}

The scales in Table~\ref{tab:positions} must control the geometric error even compared with the probability of \emph{all} auxiliary orders. We truncate carrier heights only after these tests succeed.

\begin{proof}[Proof of \thref{strip}]
Take $v_i=tw_i$ and $d_i=\kappa v_i+\lambda v_i^2$ from Lemmas~\ref{lem:three} and~\ref{lem:det}. Both are nonnegative for large $p$. Put
\[
        R=2^{p^{20}},\qquad H=R^6,\quad H_1=R^3,\quad W=R^{20}.
\]
In the table use $y_j(z),m_j(z)$ of \secref{stack} at abscissa $Wz$. Single $i$ uses $j=2i-2$ and pair $i$ uses $j=2i-1$. We then separate ties and lift the inner segment.
\begin{table}[!htbp]
\centering
\caption{Segment endpoints before separating ties. Start and end give $z$. The offsets are signed vertical distances from the indicated line in units of noise.}\label{tab:positions}
\renewcommand{\arraystretch}{1.18}
$\begin{array}{lccccc}
 \toprule
 &\text{line}&\text{start}&\text{end}&\text{offset at start}&\text{offset at end}\\
 \midrule
 \text{carrier}&y_j&-1/(4H)&R^{12}&0&0\\
 \text{single segment}&m_j&0&4&0&0\\
 B_i^\pm&m_j&\pm\widehat v_i/H&4&0&\pm d_i\\
 \text{auxiliary }(\pm a),\ 1\le a\le q&y_j&3&5&\pm a H_1/(4q)&\pm aR^{-5}\\
 \bottomrule
\end{array}$
\end{table}

Choose $\widehat v_i$ a nonnegative multiple of $R^{-10}$ within $2R^{-10}$ of $v_i$. Break ties by adding successive multiples of $R^2$ to $Wz$. In each pair make $B_i^+$ start later and end earlier than $B_i^-$. Evaluate each reference line at the new abscissa and add the offset in the table. For the two offsets $\pm d_i$ use opposite signs of the same nonnegative rational within $R^{-12}$ of $d_i$. Finally raise both ends of $B_i^+$ by $R^{-5}$.

For example, before breaking ties the left endpoint of $B_i^+$ in row three has coordinates
\[
 \left(W\widehat v_i/H,\ m_{2i-1}(\widehat v_i/H)\right).
\]
At its new abscissa $x'$ the height becomes $m_{2i-1}(x'/W)+R^{-5}$. Even for $v_i=d_i=0$ the inner segment starts later, ends earlier and stays above the outer one.

Distinct short segment starts were at least $WR^{-10}/H=R^4$ apart. The $O(Lq)$ tie offsets preserve their order. Translation by $-7W/2$ places the common transversal $z=7/2$ at abscissa zero.

\props{Comparing the two drawings}
Use the same displacements in both drawings. Except with probability $2^{-\Omega(p^{20})}$ their norms are at most $R$. Then even the new gaps of $R^2$ preserve the order of abscissas, and the transversal persists.

Carrier $j$ has nominal slope $jH/W$. Moving an endpoint horizontally by at most $R$ therefore changes its height relative to this line by at most $2LHR/W$. Over the short and auxiliary segments the interpolation fraction is at most $6R^{-12}$. The right endpoint error contributes at most $O(R^{-11})$, leaving the same height error $X_j+O(R^{-10})$ throughout this region. Separating ties changes relevant reference heights by at most $O((L+1)H(Lq+1)R^2/W)=o(R^{-10})$.

At the starts of $B_i^\pm$ the lower clearances are $c\pm v_i+O(R^{-3})$ and the upper ones $c+O(R^{-3})$ because $H_1/H=R^{-3}$. For a single segment take $v_i=0$. Between the two starts the outer segment's height relative to its reference line changes by $O(R/H)$. Indeed their separation in $z$ is $O(1/H)$ and the outer segment's run exceeds three. The endpoint deviations from the reference line are $O(R)$. Thus the interval tests and the order at the first common abscissa use the left errors within $O(R^{-2})$. Near four the right endpoints differ in $z$ by $O((Lq+1)R^2/W)$. The same tolerance covers the right errors and the rise $R^{-5}$.

\asks{Which comparisons are necessary}
Near three the auxiliary family of a carrier has fixed order with spacing $H_1/(4q)$ before motion, much larger than $R$. Disjointness requires this order at the last common abscissa of each pair near five, including comparisons with the carrier. There the offsets $aR^{-5}$ and changes from evaluating at that common abscissa cost $O(R^{-2})$ in all. Near four each short segment lies strictly between its two carriers. It must therefore start in its gap. Also the two members of a pair must keep their order throughout their overlap. We have used no restriction to $I$ in obtaining these necessary comparisons.

\asks{When do they suffice}
Suppose all $X_j$ lie in $I$. At $z=-1/(4H)$ adjacent carrier lines are $1+Hz=3/4$ apart. At the later start the gap is at least $3/4-2(1/8)-o(1)>0$, and near the right ends it is much larger. The difference of two heights is affine on the overlap. It is therefore positive throughout if positive at both ends. This keeps carriers apart, confines each short segment to its gap and keeps the two members of a pair apart. Different gaps have a carrier between them.

In the auxiliary region the carriers are at least $2H$ apart. Each auxiliary segment is within $H_1/4+O(R)$ of its own carrier, whereas each overlapping short segment stays at distance at least $(3-o(1))H_1$ vertically from both its carriers. These bounds separate different auxiliary families and exclude intersections with short segments. Within one family the fixed orders at both ends suffice by the same affine argument.

At zero displacement the actual drawing is disjoint. The auxiliary offsets are strictly ordered at both ends. Even if $\widehat v_i=d_i=0$, the rise $R^{-5}$ puts $B_i^+$ strictly above $B_i^-$ throughout their overlap.

\props{The cost of conditioning}
Let $G$ denote success of all ideal auxiliary orders. Independence gives
\[
               \Pr(G)=((2q+1)!)^{-(2L+1)}
                        \ge 2^{-O(p^{14}\log p)} .
\]
The ideal experiment requires $G$, all carrier errors in $I$ and success of the tests for some word. Count rejection as one extra answer.

First set aside any displacement of norm above $R$ and all near ties in the ideal tests. Each near tie requires two independent vertical errors to differ from each other by a specified number within $O(R^{-2})$. Conditioning on one error and using the bounded density of the other gives $O(R^{-2})$ per test. Summing over polynomially many comparisons, including the tail cost, gives $2^{-\Omega(p^{20})}$.

On all remaining draws, failure of $G$ forces rejection in both experiments. Given $G$ and carrier errors in $I$, the comparisons just proved give the same answer. By \lemref{det}, the chance of a carrier outside $I$ given $G$ is at most $(2L+1)e^{-\Omega(q)}$. Hence the probability of any disagreement is at most
\[
        \delta=2^{-\Omega(p^{20})}+\Pr(G)(2L+1)e^{-\Omega(q)}.
\]
Let $a,a'$ be the ideal and actual acceptance probabilities. Truncation retains at least half the mass given $G$. On $I$ the intervals at the starts have lengths bounded below and lie inside the support. The right orders have probabilities near $1/2$. Thus even for a fixed word each of the $2L$ factors has a positive constant lower bound. Hence $a\ge\Pr(G)2^{-O(L)}$. We show below that $\delta=o(a)$, so $a'\ge a-\delta>0$.

For any set of answers write $x,x'$ for its ideal and actual conditional probabilities. The joint probabilities with acceptance, $ax,a'x'$, differ by at most $\delta$, as do $a,a'$. Thus
\[
      a|x-x'|\le |ax-a'x'|+x'|a'-a|\le2\delta .
\]
In the two contributions to $2\delta/a$ we get, respectively,
\[
 2^{-\Omega(p^{20})+O(p^{14}\log p)+O(L)}
 \qquad\text{and}\qquad
 (2L+1)\,2^{-\Omega(q)+O(L)} .
\]
The first error can occur before any successful order test. The second was charged only on $G$, so $\Pr(G)$ cancels in that term. Charging both the reciprocal of $\Pr(G)$ would lose the second estimate. Dividing these bounds by $2^{-L}t^3$ adds only $L+3p^6$ to each exponent. Since $q=p^8$ and $L=O(p^6)$, both ratios tend to zero. Hence $|x-x'|<2^{-L}t^3$ for large $p$. This proves both error bounds of \lemref{matrix}, by taking one intended answer and then the set of all unintended answers. The argument works under each conditioning rule since the transversal persists on the displacement box.

\props{Polynomial bit length}
For $A,D,E$, \eqref{eq:compress} uses at most two integrations on $I$. The unnormalized density $\phi(x)[\Phi(x)(1-\Phi(x))]^q$ has integral at least $2^{-O(q)}$. We need $\phi,\Phi$ only on $[-5/8,5/8]$.

Use the exponential series for the Gaussian and the binomial series for $\sqrt{1-x^2}$ for the disk. The latter tail is bounded by a geometric sum of ratio $(5/8)^2$. Integrate from zero, using $\Phi(0)=1/2$. Compute $\pi$ by Machin's formula and square roots by bisection. Exact polynomial products and integrals take polynomial time in $p$ and the precision.

For clarity, let $Z_\mu$ be the integral of the unnormalized density. A requested error $2^{-b}$ in an expectation allows an error of order $2^{-b}Z_\mu$ in both numerator and denominator when the integrand is bounded. Indeed, if the denominator error is below $Z_\mu/2$, division amplifies the two errors by at most a constant times $1/Z_\mu$. For two integrations use $Z_\mu^2$. There are only constantly many such operations, including centring. Before division, expanding a difference of products one factor at a time costs at most a polynomial in $q$ for the bounded probability factors. Thus $b+O(q+\log(q+1))$ bits of accuracy suffice.

We can also avoid choosing eigenvectors numerically. Put
\[
        P=\frac{M_A-\nu\beta I_2}{\nu-\nu\beta}.
\]
In the basis $S$, this is $\operatorname{diag}(1,0)$, so $\tr(P M_B/\nu)=\mathcal T(B)_{00}$ by invariance of trace. This supplies the two entries defining $\kappa,\lambda$. Use the quadratic formula and bisection for the eigenvalues and $\det M_F/\nu^2$ for $\gamma$. The eigenvalue gap and $\nu$ stay bounded away from zero. Thus $\beta,\kappa,\lambda,\gamma$ are computable in polynomial time. For $\widehat v_i$ approximate $v_i$ within $R^{-10}/2$ and round to the nearest nonnegative grid point. No equality test on reals is needed.

Finally, in the basis of \lemref{det}, \eqref{eq:wordop} equals $\nu^L W_s$ with $l=S\trans e_0$ and $r=S^{-1}e_0$. Both vectors are bounded and $l_0r_0=S_{00}(S^{-1})_{00}\to1$. The common factors $\nu^L$ and the probability of the carrier restrictions cancel when we divide by the sum over words. Both $\beta$ and $\gamma$ have order $q^{-2}=p^{-16}$. Thus \lemref{matrix} supplies the two thresholds. For search, \secref{stack} recovers the word in polynomial time, and the signs at the $j_i$ minimize $|\Delta|$ for every mode.
\end{proof}

\subsection{If the segments are almost surely disjoint}\label{sec:certain}

What if acceptance is certain? Gaussian noise can put both ends of a segment on either side of the line. Under the disk law certainty fixes the order. High probability alone need not do so.

\begin{proposition}\label{prop:certain}
Let $E$ be the event that the segments are pairwise disjoint and meet $x=0$. Under the disk law, if $\Pr(E)=1$, their vertical order is almost surely the order of the nominal segments.

For all sufficiently large $N$ divisible by four there is a rational instance that works for both laws. It has $\Pr(E)\ge1-2^{-N}$ and $2^{N/4}$ distinct orders each of conditional probability within $2^{-N}$ of $2^{-N/4}$. All remaining orders together have conditional probability at most $2^{-N}$.
\end{proposition}
\begin{proof}
Move all endpoints along straight paths from their centres within the open displacement disks. Every segment strictly straddles $x=0$ throughout. Otherwise small changes could put both ends on one side on an open set of positive probability. A change of order requires a tie interior to both segments. If collinear, rotate one slightly about the meeting point. Either way, a crossing persists on an open set, again a contradiction. Thus the order stays fixed on a set of full measure.

For the second assertion put $K=2^{3N}$. For $h=4Ki$, $1\le i\le N/4$, use two segments with ends
\[
    (-K,h),\ (K^3,h)
    \qquad\text{and}\qquad
    (-K^3,h+1/K),\ (K,h+1/K).
\]
The vertical errors at the two ends nearest $x=0$ give one independent fair comparison per pair.

For displacements of norm at most $K/2$ different pairs stay separated, every segment crosses the line and absolute slopes are at most $1/K^2$. Each height on a pair's overlap of length at most $3K$ differs from its near-end height by at most $3/K$. Thus near-end errors differing by more than $7/K$ decide the order throughout. By bounded projection density these conditions fail with probability at most $Ne^{-K^2/8}+O(N/K)<2^{-2N}$.

Let $H$ be this good event. On $H$ the signs give the order and $E$ holds. For any set of orders let $m$ be the probability of $H$ and a prediction in that set. The prediction law assigns it at least $m$ and the conditional law at least $m/\Pr(E)\ge m$. Thus the laws share mass at least $\Pr(H)\ge1-2^{-2N}$ and differ by at most $2^{-2N}$ on any set. Take each predicted order and then the complement of all predicted orders.
\end{proof}

Hence returning any of the $2^{N/4}$ orders loses at most a factor
$(2^{-N/4}+2^{-2N})/(2^{-N/4}-2^{-2N})\le1+3\cdot2^{-7N/4}$
for large $N$. The hardness in \thref{strip} depends on probability differences that survive removal of the common scale. A small maximum alone gives no such result.

%% file: ending.tex
\FloatBarrier
\section{What determines the reach of the two reductions?}\label{sec:end}

How good are the two lists in \figref{levels} as predictions? Let the $41$ centres move independently, each uniformly in a disk of radius $0.03$ about its nominal position. At radius $0.52$ the list of $80$ arcs survives with probability above $98\%$, even though a single contact can fail with conditional probability above $5\%$. At radius five the list of ten arcs is certain, although the boundary of the intersection can change. We explain these differences and then ask how accurately the two reductions must account for dependence.

\asks{How many arcs remain}
The coordinates in \href{https://github.com/tashimir/modal-geometry/blob/main/illustrations/sites.tsv}{\texttt{illustrations/sites.tsv}} use units of $10^{-5}$. We use their axes. In \figref{levels} we rotate the plane $91.5^\circ$ clockwise. The square is site $29$ and the diamond is site $40$, counting from zero. Scaling all lengths by $100/3$ gives unit noise.

Tree edges stay shorter than $0.989+0.06$, all other pairs longer than $1.13-0.06$. Thus the spanning tree stays fixed. Contacts at radius $0.52$ form a subforest, so no three disks meet. Ignore tangencies, which have probability zero. If all contacts survive, convexity keeps them throughout the straight motion and the switches stay in order.

A tree with $k>0$ edges gives one cycle of $2k$ arcs. Start with one edge. Adding a leaf replaces one exposed arc by three, the new label between two copies of the old. At the diamond we read $29,40,29$. Losing just this contact leaves one cycle of $78$ arcs and a full circle, hence $79$ arcs. Losing a different contact can give a different total. Move site $0$ down and site $1$ up by $0.0296$. Only their contact breaks. The two trees with $7$ and $32$ edges give $14$ and $64$ arcs. Counting the $39$ contacts misses this difference.

\asks{What if the square is fixed}
Each shift is uniform in a disk of radius $a=0.03$. Move the square first. If it lands within $1.01$ of the nominal diamond, the moving diamond stays within $1.04$ of the square. The remaining cap covers about $7.27\%$ of the square's disk.

In \figref{levels}(c) all $41$ centres move. To isolate one contact, take the shift of the square from the third drawing, $(-0.01110,-0.02665)$, about $0.00113$ inside its disk. The vector to the nominal diamond is now $(0.39467,0.93658)$, of length $d\simeq1.01634$. In \figref{motion}(a) we turn this vector to point right. Shifting the diamond by $s$ along this axis gives distance $d+s$ for $|s|\le a$.

Keep the other $39$ centres at their nominal positions. In \figref{motion}(b) and \figref{motion}(c), the switches move but the labels stay the same. In \figref{motion}(d), $d+s>1.04$ isolates the diamond. All other tree edges stay shorter than $0.989+0.03<1.04$. The EMST stays fixed.

\input{fig-motion}

Now let the diamond move throughout its disk. The inner edge of the hatched cap in \figref{motion}(a) is an arc of radius $1.04$. Write $F(d,r)$ for the fraction of a disk of radius $a$ outside a disk of radius $r$ at centre distance $d$. It vanishes for $d\le r-a$. For $r-a<d<r+a$ let $\alpha,\beta$ be the angles opposite $r,a$ in the triangle of sides $a,r,d$. Subtracting two sectors and adding twice the triangle area gives
\[
       F(d,r)=1-\frac{a^2\alpha+r^2\beta-ad\sin\alpha}{\pi a^2}.
\]
For this position of the square $F(d,1.04)$ lies between $5.7147\%$ and $5.7148\%$, using the unrounded distance.

For the mean over all shifts of the square, let $d_0$ be the nominal distance and $r_j=1.01+j\,10^{-5}$ for $0\le j\le748$. The fraction of square positions at distances in $[r_j,r_{j+1}]$ from the nominal diamond is $F(d_0,r_j)-F(d_0,r_{j+1})$. Multiply by $F(r_j,1.04)$ or $F(r_{j+1},1.04)$ for lower and upper bounds, since the risk increases with distance. Below $r_0$ it is zero and $r_{748}>d_0+a$. Summing gives a mean between $0.16008\%$ and $0.16072\%$. Fixing the square at the chosen position increases the risk by a factor of about $36$.

Fix all shifts except that of the diamond. If the other $39$ contacts survive, the conditional probability of the cycle in \figref{levels}(a) is $1-F(d,1.04)$, with $d$ measured from the displaced square to the nominal diamond. Otherwise it is zero.

For a tree edge of nominal length $\ell$, move one end at a time. If the distance goes from $x$ to $y$, write $y-x=a(1-u)$ with shortfall $u\ge0$. For shortfalls $u,v$ the final distance is $\ell+a(2-u-v)$. We lose contact exactly when $\tau=u+v<\eta=\max\{0,(\ell-0.98)/a\}<0.3$. Both steps then increase the distance from $x>0.98$.

A circle of radius $y$ about the stationary end meets the noise disk in an arc of angle $2\theta$. Since $|\dd y|=a\dd u$, the arc length gives density $g_x(u)=2y\theta/(\pi a)$. For $0<u<0.3$ and $x>0.98$, use $4xy\sin^2(\theta/2)=a^2u(2-u)$ to get
\[
 1\le\frac{\pi g_x(u)}{2\sqrt{u(2-u)}}=
 \sqrt{\frac yx}\frac{\theta/2}{\sin(\theta/2)}
 \le\frac{2y}{\sqrt{(x+y)^2-a^2}}\le\sqrt{101/98}.
\]
Use $\theta/2\le\tan(\theta/2)$ and increase $y$ to $x+a$. By rotational symmetry and independence the joint density of $(u,\tau)$ is $g_\ell(u)g_{\ell+a(1-u)}(\tau-u)$, with $v=\tau-u$. Hence, up to a multiplier between one and $101/98$, the integrand is
\[
 \frac8{\pi^2}\sqrt{u(\tau-u)}\sqrt{(1-u/2)(1-v/2)}.
\]
The second square root lies between $1-0.27\tau$ and $1-\tau/4$. Indeed its square is $1-\tau/2+uv/4$, with $0\le uv\le \tau^2/4$ and $0\le \tau<0.3$. For fixed $\tau$, integration of the first square root over $0\le u\le \tau$ gives the area $\pi \tau^2/8$ of a semicircle of radius $\tau/2$. Thus the loss lies between
\[
 \int_0^\eta\frac{\tau^2(1-0.27\tau)}{\pi}\dd \tau
 \qquad\text{and}\qquad \frac{101}{98}\int_0^\eta\frac{\tau^2(1-\tau/4)}{\pi}\dd \tau.
\]
For the marked pair $0.98747<\ell<0.98748$, so the risk lies between $0.155\%$ and $0.162\%$. Round each $\ell$ up to five decimals. Ten terms vanish. The thirty upper bounds sum to less than $1.98\%$. The union bound gives the cycle in \figref{levels}(a) probability above $98\%$. It is the unique mode. The file \href{https://github.com/tashimir/modal-geometry/blob/main/illustrations/probability.py}{\texttt{probability.py}} checks these bounds by interval arithmetic.

The factor near $36$ concerns one pair. With all $41$ centres moving, compare the complete cycle to the answer in \figref{motion}(d). Let $A,B$ denote the loss of contact of $29$ with $40,15$, respectively. They are disjoint. For vectors $v,w$ from $29$ to $40,15$ before motion and a shift $u$ of $29$,
\[
 \|v-u\|^2+\|w-u\|^2\le \|v\|^2+\|w\|^2+2a^2+2a\|v+w\|<2(1.01)^2.
\]
At least one contact survives even after $40$ and $15$ move. Let $E$ mean that the other $38$ edges survive. The only other neighbour of $29$ is $39$. That edge has length below $0.98$ and always survives. Since $40$ is a leaf, $E$ depends only on the other $39$ shifts. Thus $A$ is independent of $E$.

The first answer occurs exactly on $E\setminus(A\cup B)$. The second occurs exactly on $E\cap A$, since $A$ rules out $B$. Cancelling $\Pr(E)$ gives
\[
 \frac{\Pr(\text{first answer})}{\Pr(\text{second answer})}
     =\frac{1-\Pr(A)-\Pr(B\mid E)}{\Pr(A)}.
\]
Here $\Pr(E)>0.98$ and the distance to $15$ is below $0.98309$, giving $\Pr(B)<0.00012$. Use $0\le\Pr(B\mid E)\le0.00012/0.98$ and the strip bounds for $\Pr(A)$. The first answer is between $621$ and $624$ times as likely as the second.

\asks{Why do the same ten arcs persist}
At radius five the outer cycle is certain. Each hull edge forms with any third site a triangle whose three altitudes exceed $0.39$. In any strip containing the triangle, order the vertices along the strip. The perpendicular through the middle vertex meets the opposite side. Thus every width exceeds $0.39$. Each projection changes by at most $0.03$, so every width stays above $0.33$ even as the edge turns. All ten edges persist.

Write $d_i$ for the displaced centres. The largest nominal distance to the origin is below $3.74$, so $\|d_i\|<3.77$. For a convex combination $x=\sum_i\lambda_i d_i$, the value $\|x\|^2=\sum_i\lambda_i(x\cdot d_i)$ is a weighted average. Hence $x\cdot d_j\ge\|x\|^2$ for some $j$. Then $\|x-d_j\|^2\le\|d_j\|^2-\|x\|^2<3.77^2$. The hull lies inside the union.

A switch $y$ has two nearest sites at distance five. Its nearest point $z$ in the hull is unique, so $z$ cannot be a vertex. Thus $z$ lies inside an edge perpendicular to $yz$. Since the edge is shorter than $3.5$, one endpoint lies within $1.75$ of $z$ and at least five from $y$. By Pythagoras $\|y-z\|\ge\sqrt{25-1.75^2}>4.67$. All other sites lie more than $0.33$ beyond the supporting line on the inward side, hence farther than $4.67+0.33=5$ from $y$. Only the endpoints remain. Conversely their outer crossing is exposed by the same bounds. Each edge gives one switch, in hull order.

The dashed rim in \figref{levels}(b) can change. Circles $32,33$ cross near $(0.77457,-1.23883)$ below their centres. This crossing is within $4.973$ of $31$ and $4.66$ of the other $38$ centres. Raise $31$ by $0.029$. Its distance exceeds five, removing this switch. Both outcomes persist under small shifts.

\asks{Which choices survive}
In \figref{levels}(a) the $40$ intersecting pairs give the tree. In \figref{levels}(b) all $820$ pairs meet. In counterclockwise order, the diamond lies between sites $39$ and $31$. Exchange labels $29$ and $40$ in this drawing. The graph stays complete. On the boundary the neighbours of $39$ change from $38,40$ to $38,29$ and its bits from $(1,1)$ to $(0,0)$.

Grouping outcomes can reverse a comparison (\figref{four}). In \corref{parity} the bits suffice because the probability of a decoding error is negligible on the scale of the gap.

\asks{When can we neglect weak dependence}
In \figref{motion} fixing one centre sharply increases the risk of losing a contact. When does simplifying a joint probability preserve the order of the answers we need to distinguish?

In one copy of the EMST construction, \lemref{agree} gives a fixed relative loss for any sign change on a straight chain. The perturbation estimate in the proof of \lemref{tilt} preserves this loss up to $o(1)$. We may therefore fix one sign per chain when comparing candidates for the mode. By \eqref{eq:ends}, treating the ends of a straight portion of length $l$ separately gives a relative error of $O(2^{-l/2})$. There are $O(n)$ portions, each of length at least $n$. On the scale of \eqref{eq:chainscore}, the total error from this step is $O(n2^{-n/2})=o(n^{-12})$. A unit gain in the independent-set score is worth $2n^{-12}$. Both junctions still use the same column sign, so opposite bar signs still earn their reward.

For disjoint segments, try separating the first two triples from the last two in \secref{matrix}. The score drops by $8B$ when we pass from $3-5-6+8$ to $3-5+6-8$. By \eqref{eq:word}, on multiplying the probabilities by $2^L$ this gives a difference of $8t^2\gamma B$ up to an error $O_{\poly}(t^{5/2})=o(t^2\gamma B)$ for the inputs in \lemref{matrix}. Keeping only the leading direction in the middle gap would erase this entire second-order gain. Higher-order terms might still distinguish the words. The sign also matters. A positive coefficient of $\Delta^2$ would favour putting all the integers on one side.

For hulls \eqref{eq:negative} allows us to keep just the leading direction at the two outer ends. Between the choices, that direction contributes zero to the pair coefficient.

\props{Limits of the comparison}
Different observations use different properties of the law. The stars in \secref{ranks} use only ranks of i.i.d.\ heights. The distance tests use reflections but allow dependent perpendicular projections. For segments we use the density near $c$ and the law of the difference of two errors. A tail bound alone supplies none of these properties.

The first reduction amplifies an inverse-polynomial relative advantage. With an exponentially small advantage $\xi>0$, even $k$ independent repetitions give a ratio at most $(1+\xi)^k\le e^{k\xi}=1+o(1)$ for polynomial $k$.

Every canonical set in \lemref{source} has probability $(1+o(1))P_0$. In \eqref{eq:word} every intended word has probability $(1+o(1))2^{-L}$, uniformly since $|E(s)|\le 4L^2$. Thus even the nominal order (all signs positive in \secref{real}) meets any fixed factor greater than one for large $p$. In discrete inference, de Campos \cite[Theorem~9]{campos} gives a fully polynomial approximation scheme for marginal maximization on networks of bounded treewidth and bounded state size.

\section{Conclusion}\label{sec:conclusion}

The same output can be hard to predict for two different reasons. In sparse unions, disk arcs can reveal the contact graph. Amplifying the advantage of a larger independent set gives NP-hardness of search and value within a factor $2^{N^{1-\varepsilon}}$. In dense unions, the arcs can reveal the extreme centres. The cycle probabilities encode \Part, giving NP-hardness of exact search and both threshold tests. For trapezoidal maps we obtain the factor bounds if crossings are allowed and hardness of exact search and both tests under disjointness. Encoding balance also handles orders on a common transversal. Computing the probability scale of the construction in \cite{del} adds the value bound for Delaunay triangulations and ordinary Voronoi diagrams under both laws. Both factor bounds hold for EMSTs, Kruskal forests with a fixed positive number of components, disk intersection graphs, \v Cech and full alpha complexes. The hull reduction \cite{hull} extends to farthest-point Delaunay and Voronoi diagrams and to intersection boundaries. For fixed rational $a\ge0$, we use \cite[Theorems~1 and~2, Proposition~9]{hull} to extend \thref{far} and the dense case of \corref{parity} to densities proportional to $(1-\|z\|^2)^a$ on the unit disk \cite{lib}.

How much information can we discard? For union boundaries, two bits per disk suffice for both proofs. The Lean companion \cite{lib} gives \href{https://github.com/tashimir/modal-geometry/blob/main/GUIDE.md\#further-applications}{further examples}. In the first reduction, the components of a nearest-neighbour graph can reveal each terminal's choice of anchor. Even this partition suffices for the factor bound for search. In a motorcycle graph, riders leave tracks and stop on hitting a track left by another rider. The same bound holds when we record only which track stops each rider. For trees, keeping the labels changes what we maximize. When centres coincide, the $N!/a(T)$ labellings of a tree shape $[T]$ are equally likely, where $a(T)$ counts its automorphisms. Thus $p(T)=a(T)\Pr([T])/N!$. To find a labelled mode, multiply each shape probability by its number of symmetries. The $60^\circ$ angle bound gives degree at most six in an EMST. Hence $a(T)\le N6^{N-1}$, with $N$ choices for the root image and at most six per child. Any fixed labelled tree, even a mode, appears in $m$ draws with probability at most $mN6^{N-1}/N!$, which tends to zero for polynomial $m$.

Which labelled trees are most likely as the EMST of $N$ independent uniform points in a disk? Stars are most likely on complete graphs with i.i.d.\ continuous edge weights \cite{babson}, yet are impossible here for $N\ge8$. Now take rational centres with a unique EMST. Under independent standard Gaussian noise, can we estimate its survival probability to relative error $\delta$ with success probability at least $2/3$ in time polynomial in the input size and $1/\delta$? Shrink the centres towards zero, keeping the Gaussian draws fixed. The nominal tree is unchanged. At zero, edge lengths are almost surely distinct, so their order stabilizes. The limit is the probability of that tree under Gaussian noise with all centres at zero. For general centres under the same law, can we find a labelled hull cycle of probability at least $c p_*$ for some constant $c>0$ in deterministic polynomial time \cite[Section~8]{hull}? The same guarantee for Delaunay triangulations would imply $\mathrm P=\mathrm{NP}$.

%% file: fig-motion.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1bp,y=1bp,inner sep=0pt,outer sep=0pt,text=black,font=\small,
  line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (454,208);
\node[anchor=base] at (75.00000,196.00000) {\textbf{(a)} Positions of centre $40$};
\fill[fill=tint] (138.00000,119.00000)
 .. controls (138.00000,122.14306) and (137.76479,125.28171) .. (137.29634,128.38966)
 .. controls (136.82789,131.49762) and (136.12752,134.56616) .. (135.20109,137.56958)
 .. controls (134.27465,140.57300) and (133.12476,143.50288) .. (131.76104,146.33468)
 .. controls (130.39732,149.16647) and (128.82359,151.89225) .. (127.05304,154.48916)
 .. controls (125.28250,157.08608) and (123.32009,159.54686) .. (121.18227,161.85088)
 .. controls (119.04445,164.15491) and (116.73720,166.29572) .. (114.27986,168.25538)
 .. controls (111.82252,170.21505) and (109.22197,171.98807) .. (106.50000,173.55960)
 .. controls (103.77803,175.13113) and (100.94227,176.49676) .. (98.01648,177.64505)
 .. controls (95.09069,178.79333) and (92.08307,179.72106) .. (89.01882,180.42046)
 .. controls (85.95456,181.11985) and (82.84227,181.58896) .. (79.70800,181.82384)
 .. controls (76.57373,182.05872) and (73.42627,182.05872) .. (70.29200,181.82384)
 .. controls (67.15773,181.58896) and (64.04544,181.11985) .. (60.98118,180.42046)
 .. controls (57.91693,179.72106) and (54.90931,178.79333) .. (51.98352,177.64505)
 .. controls (49.05773,176.49676) and (46.22197,175.13113) .. (43.50000,173.55960)
 .. controls (40.77803,171.98807) and (38.17748,170.21505) .. (35.72014,168.25538)
 .. controls (33.26280,166.29572) and (30.95555,164.15491) .. (28.81773,161.85088)
 .. controls (26.67991,159.54686) and (24.71750,157.08608) .. (22.94696,154.48916)
 .. controls (21.17641,151.89225) and (19.60268,149.16647) .. (18.23896,146.33468)
 .. controls (16.87524,143.50288) and (15.72535,140.57300) .. (14.79891,137.56958)
 .. controls (13.87248,134.56616) and (13.17211,131.49762) .. (12.70366,128.38966)
 .. controls (12.23521,125.28171) and (12.00000,122.14306) .. (12.00000,119.00000)
 .. controls (12.00000,115.85694) and (12.23521,112.71829) .. (12.70366,109.61034)
 .. controls (13.17211,106.50238) and (13.87248,103.43384) .. (14.79891,100.43042)
 .. controls (15.72535,97.42700) and (16.87524,94.49712) .. (18.23896,91.66532)
 .. controls (19.60268,88.83353) and (21.17641,86.10775) .. (22.94696,83.51084)
 .. controls (24.71750,80.91392) and (26.67991,78.45314) .. (28.81773,76.14912)
 .. controls (30.95555,73.84509) and (33.26280,71.70428) .. (35.72014,69.74462)
 .. controls (38.17748,67.78495) and (40.77803,66.01193) .. (43.50000,64.44040)
 .. controls (46.22197,62.86887) and (49.05773,61.50324) .. (51.98352,60.35495)
 .. controls (54.90931,59.20667) and (57.91693,58.27894) .. (60.98118,57.57954)
 .. controls (64.04544,56.88015) and (67.15773,56.41104) .. (70.29200,56.17616)
 .. controls (73.42627,55.94128) and (76.57373,55.94128) .. (79.70800,56.17616)
 .. controls (82.84227,56.41104) and (85.95456,56.88015) .. (89.01882,57.57954)
 .. controls (92.08307,58.27894) and (95.09069,59.20667) .. (98.01648,60.35495)
 .. controls (100.94227,61.50324) and (103.77803,62.86887) .. (106.50000,64.44040)
 .. controls (109.22197,66.01193) and (111.82252,67.78495) .. (114.27986,69.74462)
 .. controls (116.73720,71.70428) and (119.04445,73.84509) .. (121.18227,76.14912)
 .. controls (123.32009,78.45314) and (125.28250,80.91392) .. (127.05304,83.51084)
 .. controls (128.82359,86.10775) and (130.39732,88.83353) .. (131.76104,91.66532)
 .. controls (133.12476,94.49712) and (134.27465,97.42700) .. (135.20109,100.43042)
 .. controls (136.12752,103.43384) and (136.82789,106.50238) .. (137.29634,109.61034)
 .. controls (137.76479,112.71829) and (138.00000,115.85694) .. (138.00000,119.00000)--cycle;
\fill[fill=apricot] (124.33505,79.82025)
 .. controls (126.28382,82.27413) and (128.04679,84.86999) .. (129.60928,87.58621)
 .. controls (131.17178,90.30243) and (132.52945,93.13144) .. (133.67098,96.04969)
 .. controls (134.81250,98.96794) and (135.73472,101.96728) .. (136.42993,105.02276)
 .. controls (137.12515,108.07823) and (137.59143,111.18132) .. (137.82490,114.30618)
 .. controls (138.05837,117.43104) and (138.05837,120.56896) .. (137.82490,123.69382)
 .. controls (137.59143,126.81868) and (137.12515,129.92177) .. (136.42993,132.97724)
 .. controls (135.73472,136.03272) and (134.81250,139.03206) .. (133.67098,141.95031)
 .. controls (132.52945,144.86856) and (131.17178,147.69757) .. (129.60928,150.41379)
 .. controls (128.04679,153.13001) and (126.28382,155.72587) .. (124.33505,158.17975)
 .. controls (124.80366,132.06202) and (124.80366,105.93798) .. (124.33505,79.82025)--cycle;
\fill[pattern=north east lines,pattern color=rust!74!black] (124.33505,79.82025)
 .. controls (126.28382,82.27413) and (128.04679,84.86999) .. (129.60928,87.58621)
 .. controls (131.17178,90.30243) and (132.52945,93.13144) .. (133.67098,96.04969)
 .. controls (134.81250,98.96794) and (135.73472,101.96728) .. (136.42993,105.02276)
 .. controls (137.12515,108.07823) and (137.59143,111.18132) .. (137.82490,114.30618)
 .. controls (138.05837,117.43104) and (138.05837,120.56896) .. (137.82490,123.69382)
 .. controls (137.59143,126.81868) and (137.12515,129.92177) .. (136.42993,132.97724)
 .. controls (135.73472,136.03272) and (134.81250,139.03206) .. (133.67098,141.95031)
 .. controls (132.52945,144.86856) and (131.17178,147.69757) .. (129.60928,150.41379)
 .. controls (128.04679,153.13001) and (126.28382,155.72587) .. (124.33505,158.17975)
 .. controls (124.80366,132.06202) and (124.80366,105.93798) .. (124.33505,79.82025)--cycle;
\draw[draw=rust,line width=.80pt] (124.33505,158.17975)
 .. controls (124.80366,132.06202) and (124.80366,105.93798) .. (124.33505,79.82025);
\draw[draw=ink,line width=.85pt] (138.00000,119.00000)
 .. controls (138.00000,122.14306) and (137.76479,125.28171) .. (137.29634,128.38966)
 .. controls (136.82789,131.49762) and (136.12752,134.56616) .. (135.20109,137.56958)
 .. controls (134.27465,140.57300) and (133.12476,143.50288) .. (131.76104,146.33468)
 .. controls (130.39732,149.16647) and (128.82359,151.89225) .. (127.05304,154.48916)
 .. controls (125.28250,157.08608) and (123.32009,159.54686) .. (121.18227,161.85088)
 .. controls (119.04445,164.15491) and (116.73720,166.29572) .. (114.27986,168.25538)
 .. controls (111.82252,170.21505) and (109.22197,171.98807) .. (106.50000,173.55960)
 .. controls (103.77803,175.13113) and (100.94227,176.49676) .. (98.01648,177.64505)
 .. controls (95.09069,178.79333) and (92.08307,179.72106) .. (89.01882,180.42046)
 .. controls (85.95456,181.11985) and (82.84227,181.58896) .. (79.70800,181.82384)
 .. controls (76.57373,182.05872) and (73.42627,182.05872) .. (70.29200,181.82384)
 .. controls (67.15773,181.58896) and (64.04544,181.11985) .. (60.98118,180.42046)
 .. controls (57.91693,179.72106) and (54.90931,178.79333) .. (51.98352,177.64505)
 .. controls (49.05773,176.49676) and (46.22197,175.13113) .. (43.50000,173.55960)
 .. controls (40.77803,171.98807) and (38.17748,170.21505) .. (35.72014,168.25538)
 .. controls (33.26280,166.29572) and (30.95555,164.15491) .. (28.81773,161.85088)
 .. controls (26.67991,159.54686) and (24.71750,157.08608) .. (22.94696,154.48916)
 .. controls (21.17641,151.89225) and (19.60268,149.16647) .. (18.23896,146.33468)
 .. controls (16.87524,143.50288) and (15.72535,140.57300) .. (14.79891,137.56958)
 .. controls (13.87248,134.56616) and (13.17211,131.49762) .. (12.70366,128.38966)
 .. controls (12.23521,125.28171) and (12.00000,122.14306) .. (12.00000,119.00000)
 .. controls (12.00000,115.85694) and (12.23521,112.71829) .. (12.70366,109.61034)
 .. controls (13.17211,106.50238) and (13.87248,103.43384) .. (14.79891,100.43042)
 .. controls (15.72535,97.42700) and (16.87524,94.49712) .. (18.23896,91.66532)
 .. controls (19.60268,88.83353) and (21.17641,86.10775) .. (22.94696,83.51084)
 .. controls (24.71750,80.91392) and (26.67991,78.45314) .. (28.81773,76.14912)
 .. controls (30.95555,73.84509) and (33.26280,71.70428) .. (35.72014,69.74462)
 .. controls (38.17748,67.78495) and (40.77803,66.01193) .. (43.50000,64.44040)
 .. controls (46.22197,62.86887) and (49.05773,61.50324) .. (51.98352,60.35495)
 .. controls (54.90931,59.20667) and (57.91693,58.27894) .. (60.98118,57.57954)
 .. controls (64.04544,56.88015) and (67.15773,56.41104) .. (70.29200,56.17616)
 .. controls (73.42627,55.94128) and (76.57373,55.94128) .. (79.70800,56.17616)
 .. controls (82.84227,56.41104) and (85.95456,56.88015) .. (89.01882,57.57954)
 .. controls (92.08307,58.27894) and (95.09069,59.20667) .. (98.01648,60.35495)
 .. controls (100.94227,61.50324) and (103.77803,62.86887) .. (106.50000,64.44040)
 .. controls (109.22197,66.01193) and (111.82252,67.78495) .. (114.27986,69.74462)
 .. controls (116.73720,71.70428) and (119.04445,73.84509) .. (121.18227,76.14912)
 .. controls (123.32009,78.45314) and (125.28250,80.91392) .. (127.05304,83.51084)
 .. controls (128.82359,86.10775) and (130.39732,88.83353) .. (131.76104,91.66532)
 .. controls (133.12476,94.49712) and (134.27465,97.42700) .. (135.20109,100.43042)
 .. controls (136.12752,103.43384) and (136.82789,106.50238) .. (137.29634,109.61034)
 .. controls (137.76479,112.71829) and (138.00000,115.85694) .. (138.00000,119.00000)--cycle;
\draw[draw=ink,line width=.55pt] (12.00000,119.00000)--(138.00000,119.00000);
\node[anchor=base,text=deepsea] at (62.00000,136.00000) {Contact};
\node[anchor=base] at (75.00000,79.00000) {$a=0.03$};
\draw[draw=deeprust,line width=.62pt] (104.00000,155.00000)--(117.00000,155.00000)--(129.00000,135.00000);
\node[anchor=base,anchor=base east,text=deeprust] at (101.00000,152.00000) {No contact};
\filldraw[fill=white,draw=ink,line width=.9pt] (30.38000,119.00000)--(33.00000,121.62000)--(35.62000,119.00000)--(33.00000,116.38000)--cycle;
\draw[draw=ink,line width=.5pt] (33.00000,115.40000)--(39.00000,106.30000);
\node[anchor=base] at (39.00000,96.00000) {$-0.020$};
\node[anchor=base] at (201.00000,196.00000) {\textbf{(b)} $s=-0.020$};
\begin{scope}
\clip[] (156.00000,49.00000) rectangle (246.00000,189.00000);
\fill[fill=tint] (198.39093,49.00000)
 .. controls (201.47532,57.99459) and (203.96185,67.18321) .. (205.83426,76.50577)
 .. controls (207.70668,85.82833) and (208.96087,95.26446) .. (209.58866,104.75245)
 .. controls (210.21645,114.24044) and (210.21645,123.75956) .. (209.58866,133.24755)
 .. controls (208.96087,142.73554) and (207.70668,152.17167) .. (205.83426,161.49423)
 .. controls (203.96185,170.81679) and (201.47532,180.00541) .. (198.39093,189.00000)--(156.00000,189.00000)--(156.00000,49.00000)--cycle;
\fill[fill=apricot] (203.60907,49.00000)
 .. controls (200.52468,57.99459) and (198.03815,67.18321) .. (196.16574,76.50577)
 .. controls (194.29332,85.82833) and (193.03913,95.26446) .. (192.41134,104.75245)
 .. controls (191.78355,114.24044) and (191.78355,123.75956) .. (192.41134,133.24755)
 .. controls (193.03913,142.73554) and (194.29332,152.17167) .. (196.16574,161.49423)
 .. controls (198.03815,170.81679) and (200.52468,180.00541) .. (203.60907,189.00000)--(246.00000,189.00000)--(246.00000,49.00000)--cycle;
\fill[fill=ink!29!white] (201.00000,57.12912)
 .. controls (203.99985,67.15305) and (206.26670,77.38189) .. (207.78261,87.73468)
 .. controls (209.29853,98.08748) and (210.05950,108.53681) .. (210.05950,119.00000)
 .. controls (210.05950,129.46319) and (209.29853,139.91252) .. (207.78261,150.26532)
 .. controls (206.26670,160.61811) and (203.99985,170.84695) .. (201.00000,180.87088)
 .. controls (198.00015,170.84695) and (195.73330,160.61811) .. (194.21739,150.26532)
 .. controls (192.70147,139.91252) and (191.94050,129.46319) .. (191.94050,119.00000)
 .. controls (191.94050,108.53681) and (192.70147,98.08748) .. (194.21739,87.73468)
 .. controls (195.73330,77.38189) and (198.00015,67.15305) .. (201.00000,57.12912)--cycle;
\draw[draw=ink!72!white,line width=.57pt,dash pattern=on 2.3pt off 2.3pt] (201.00000,57.12912)
 .. controls (203.99985,67.15305) and (206.26670,77.38189) .. (207.78261,87.73468)
 .. controls (209.29853,98.08748) and (210.05950,108.53681) .. (210.05950,119.00000)
 .. controls (210.05950,129.46319) and (209.29853,139.91252) .. (207.78261,150.26532)
 .. controls (206.26670,160.61811) and (203.99985,170.84695) .. (201.00000,180.87088);
\draw[draw=sea,line width=1.2pt] (198.39093,49.00000)
 .. controls (199.31414,51.69224) and (200.18400,54.40247) .. (201.00000,57.12912);
\draw[draw=sea,line width=1.2pt] (201.00000,180.87088)
 .. controls (200.18400,183.59753) and (199.31414,186.30776) .. (198.39093,189.00000);
\draw[draw=ink!72!white,line width=.57pt,dash pattern=on 2.3pt off 2.3pt] (201.00000,57.12912)
 .. controls (198.00015,67.15305) and (195.73330,77.38189) .. (194.21739,87.73468)
 .. controls (192.70147,98.08748) and (191.94050,108.53681) .. (191.94050,119.00000)
 .. controls (191.94050,129.46319) and (192.70147,139.91252) .. (194.21739,150.26532)
 .. controls (195.73330,160.61811) and (198.00015,170.84695) .. (201.00000,180.87088);
\draw[draw=rust,line width=1.2pt] (203.60907,49.00000)
 .. controls (202.68586,51.69224) and (201.81600,54.40247) .. (201.00000,57.12912);
\draw[draw=rust,line width=1.2pt] (201.00000,180.87088)
 .. controls (201.81600,183.59753) and (202.68586,186.30776) .. (203.60907,189.00000);
\filldraw[draw=white,fill=ink,line width=.72pt] (201.00000,57.12912) circle[radius=2.58bp];
\filldraw[draw=white,fill=ink,line width=.72pt] (201.00000,180.87088) circle[radius=2.58bp];
\end{scope}
\draw[draw=faded,line width=.44pt] (156.00000,49.00000) rectangle (246.00000,189.00000);
\node[anchor=base] at (176.00000,116.00000) {$29$};
\node[anchor=base] at (226.00000,116.00000) {$40$};
\node[anchor=base] at (201.00000,31.00000) {$0.99634 < 1.04$};
\node[anchor=base] at (201.00000,14.00000) {\textbf{80}};
\filldraw[fill=white,draw=ink,line width=.9pt] (72.38000,119.00000)--(75.00000,121.62000)--(77.62000,119.00000)--(75.00000,116.38000)--cycle;
\draw[draw=ink,line width=.5pt] (75.00000,115.40000)--(75.00000,106.30000);
\node[anchor=base] at (75.00000,96.00000) {$0$};
\node[anchor=base] at (302.00000,196.00000) {\textbf{(c)} $s=0$};
\begin{scope}
\clip[] (257.00000,49.00000) rectangle (347.00000,189.00000);
\fill[fill=tint] (295.24093,49.00000)
 .. controls (298.32532,57.99459) and (300.81185,67.18321) .. (302.68426,76.50577)
 .. controls (304.55668,85.82833) and (305.81087,95.26446) .. (306.43866,104.75245)
 .. controls (307.06645,114.24044) and (307.06645,123.75956) .. (306.43866,133.24755)
 .. controls (305.81087,142.73554) and (304.55668,152.17167) .. (302.68426,161.49423)
 .. controls (300.81185,170.81679) and (298.32532,180.00541) .. (295.24093,189.00000)--(257.00000,189.00000)--(257.00000,49.00000)--cycle;
\fill[fill=apricot] (308.75907,49.00000)
 .. controls (305.67468,57.99459) and (303.18815,67.18321) .. (301.31574,76.50577)
 .. controls (299.44332,85.82833) and (298.18913,95.26446) .. (297.56134,104.75245)
 .. controls (296.93355,114.24044) and (296.93355,123.75956) .. (297.56134,133.24755)
 .. controls (298.18913,142.73554) and (299.44332,152.17167) .. (301.31574,161.49423)
 .. controls (303.18815,170.81679) and (305.67468,180.00541) .. (308.75907,189.00000)--(347.00000,189.00000)--(347.00000,49.00000)--cycle;
\fill[fill=ink!29!white] (302.00000,73.23061)
 .. controls (304.17461,83.25050) and (305.63235,93.41263) .. (306.36215,103.63978)
 .. controls (307.09195,113.86692) and (307.09195,124.13308) .. (306.36215,134.36022)
 .. controls (305.63235,144.58737) and (304.17461,154.74950) .. (302.00000,164.76939)
 .. controls (299.82539,154.74950) and (298.36765,144.58737) .. (297.63785,134.36022)
 .. controls (296.90805,124.13308) and (296.90805,113.86692) .. (297.63785,103.63978)
 .. controls (298.36765,93.41263) and (299.82539,83.25050) .. (302.00000,73.23061)--cycle;
\draw[draw=ink!72!white,line width=.57pt,dash pattern=on 2.3pt off 2.3pt] (302.00000,73.23061)
 .. controls (304.17461,83.25050) and (305.63235,93.41263) .. (306.36215,103.63978)
 .. controls (307.09195,113.86692) and (307.09195,124.13308) .. (306.36215,134.36022)
 .. controls (305.63235,144.58737) and (304.17461,154.74950) .. (302.00000,164.76939);
\draw[draw=sea,line width=1.2pt] (295.24093,49.00000)
 .. controls (297.96319,56.93857) and (300.22005,65.02918) .. (302.00000,73.23061);
\draw[draw=sea,line width=1.2pt] (302.00000,164.76939)
 .. controls (300.22005,172.97082) and (297.96319,181.06143) .. (295.24093,189.00000);
\draw[draw=ink!72!white,line width=.57pt,dash pattern=on 2.3pt off 2.3pt] (302.00000,73.23061)
 .. controls (299.82539,83.25050) and (298.36765,93.41263) .. (297.63785,103.63978)
 .. controls (296.90805,113.86692) and (296.90805,124.13308) .. (297.63785,134.36022)
 .. controls (298.36765,144.58737) and (299.82539,154.74950) .. (302.00000,164.76939);
\draw[draw=rust,line width=1.2pt] (308.75907,49.00000)
 .. controls (306.03681,56.93857) and (303.77995,65.02918) .. (302.00000,73.23061);
\draw[draw=rust,line width=1.2pt] (302.00000,164.76939)
 .. controls (303.77995,172.97082) and (306.03681,181.06143) .. (308.75907,189.00000);
\filldraw[draw=white,fill=ink,line width=.72pt] (302.00000,73.23061) circle[radius=2.58bp];
\filldraw[draw=white,fill=ink,line width=.72pt] (302.00000,164.76939) circle[radius=2.58bp];
\end{scope}
\draw[draw=faded,line width=.44pt] (257.00000,49.00000) rectangle (347.00000,189.00000);
\node[anchor=base] at (277.00000,116.00000) {$29$};
\node[anchor=base] at (327.00000,116.00000) {$40$};
\node[anchor=base] at (302.00000,31.00000) {$1.01634 < 1.04$};
\node[anchor=base] at (302.00000,14.00000) {\textbf{80}};
\filldraw[fill=white,draw=ink,line width=.9pt] (131.18000,119.00000)--(133.80000,121.62000)--(136.42000,119.00000)--(133.80000,116.38000)--cycle;
\draw[draw=ink,line width=.5pt] (130.40000,117.60000)--(105.60000,106.30000);
\node[anchor=base] at (105.60000,96.00000) {$+0.028$};
\node[anchor=base] at (403.00000,196.00000) {\textbf{(d)} $s=+0.028$};
\begin{scope}
\clip[] (358.00000,49.00000) rectangle (448.00000,189.00000);
\fill[fill=tint] (390.43093,49.00000)
 .. controls (393.51532,57.99459) and (396.00185,67.18321) .. (397.87426,76.50577)
 .. controls (399.74668,85.82833) and (401.00087,95.26446) .. (401.62866,104.75245)
 .. controls (402.25645,114.24044) and (402.25645,123.75956) .. (401.62866,133.24755)
 .. controls (401.00087,142.73554) and (399.74668,152.17167) .. (397.87426,161.49423)
 .. controls (396.00185,170.81679) and (393.51532,180.00541) .. (390.43093,189.00000)--(358.00000,189.00000)--(358.00000,49.00000)--cycle;
\fill[fill=apricot] (415.56907,49.00000)
 .. controls (412.48468,57.99459) and (409.99815,67.18321) .. (408.12574,76.50577)
 .. controls (406.25332,85.82833) and (404.99913,95.26446) .. (404.37134,104.75245)
 .. controls (403.74355,114.24044) and (403.74355,123.75956) .. (404.37134,133.24755)
 .. controls (404.99913,142.73554) and (406.25332,152.17167) .. (408.12574,161.49423)
 .. controls (409.99815,170.81679) and (412.48468,180.00541) .. (415.56907,189.00000)--(448.00000,189.00000)--(448.00000,49.00000)--cycle;
\draw[draw=sea,line width=.70pt] (390.43093,49.00000)
 .. controls (393.51532,57.99459) and (396.00185,67.18321) .. (397.87426,76.50577)
 .. controls (399.74668,85.82833) and (401.00087,95.26446) .. (401.62866,104.75245)
 .. controls (402.25645,114.24044) and (402.25645,123.75956) .. (401.62866,133.24755)
 .. controls (401.00087,142.73554) and (399.74668,152.17167) .. (397.87426,161.49423)
 .. controls (396.00185,170.81679) and (393.51532,180.00541) .. (390.43093,189.00000);
\draw[draw=rust,line width=.70pt] (415.56907,49.00000)
 .. controls (412.48468,57.99459) and (409.99815,67.18321) .. (408.12574,76.50577)
 .. controls (406.25332,85.82833) and (404.99913,95.26446) .. (404.37134,104.75245)
 .. controls (403.74355,114.24044) and (403.74355,123.75956) .. (404.37134,133.24755)
 .. controls (404.99913,142.73554) and (406.25332,152.17167) .. (408.12574,161.49423)
 .. controls (409.99815,170.81679) and (412.48468,180.00541) .. (415.56907,189.00000);
\end{scope}
\draw[draw=faded,line width=.44pt] (358.00000,49.00000) rectangle (448.00000,189.00000);
\node[anchor=base] at (378.00000,116.00000) {$29$};
\node[anchor=base] at (428.00000,116.00000) {$40$};
\node[anchor=base] at (403.00000,31.00000) {$1.04434 > 1.04$};
\node[anchor=base] at (403.00000,14.00000) {\textbf{78 and 1}};
\node[anchor=base,anchor=base east] at (143.00000,31.00000) {Distance between centres};
\node[anchor=base,anchor=base east] at (143.00000,14.00000) {Labels per cycle};
\end{tikzpicture}
\caption{Disks $29$ and $40$ from \figref{levels}(a) have radius $0.52$. Fix the shift of $29$ at $(-0.01110,-0.02665)$. In (a), the horizontal axis points from the new position of $29$ towards the original position of $40$. Diamonds mark shifts $s$ along this diameter. The hatched cap gives all shifts that break the contact. In (b)-(d), the windows have the same scale and are centred halfway between the two sites. The other $39$ centres stay fixed. Distances are rounded to five decimals. In (b) and (c), the two dots mark the switches $29,40,29$. In (d), the distance exceeds the diameter $1.04$. The two arcs of $29$ on either side of $40$ merge. Disk $40$ forms its own cycle. The spanning tree stays fixed.}\label{fig:motion}
\end{figure}

%% file: references.tex
\FloatBarrier
\Needspace{12\baselineskip}

%% file: main.bbl
\begin{thebibliography}{99}
\small
\raggedright
\setlength{\itemsep}{2pt plus 1pt}

\bibitem{abam}
M. A. Abam, S. Alipour, M. Ghodsi and M. Mahdian.
\href{https://doi.org/10.1016/j.tcs.2019.01.035}{Visibility testing and counting for uncertain segments}. \emph{Theoret. Comput. Sci.} 779 (2019), 1--7.

\bibitem{nn}
P. K. Agarwal, B. Aronov, S. Har-Peled, J. M. Phillips, K. Yi and W. Zhang.
\href{https://doi.org/10.1145/2955098}{Nearest-neighbor searching under uncertainty II}.
\emph{ACM Trans. Algorithms} 13 (2016), article 3.

\bibitem{sky}
A. Agrawal, Y. Li, J. Xue and R. Janardan.
\href{https://doi.org/10.1016/j.comgeo.2020.101609}{The most-likely skyline problem for stochastic points}. \emph{Comput. Geom.} 88 (2020), article 101609. Also \href{https://2017.cccg.ca/proceedings/Session3A-paper1.pdf}{CCCG 2017}.

\bibitem{aurzada} F. Aurzada, S. Mukherjee and O. Zeitouni.
\href{https://doi.org/10.1214/20-AIHP1114}{Persistence exponents in Markov chains}. \emph{Ann. Inst. H. Poincar\'e Probab. Statist.} 57 (2021), 1411--1441.

\bibitem{babson}
E. Babson, M. Duchin, A. Iseli, P. Poggi-Corradini, D. Thurston and J. Tucker-Foltz.
\href{https://doi.org/10.1002/rsa.70063}{Models of random spanning trees}.
\emph{Random Structures \& Algorithms} 68, Article e70063, 2026.
Also \href{https://arxiv.org/abs/2407.20226v2}{arXiv:2407.20226v2}.

\bibitem{campos}
C. P. de Campos.
\href{https://ijcai.org/proceedings/2011/0351.pdf}{New complexity results for MAP in Bayesian networks}.
In \emph{Proc. IJCAI}, pages 2100--2106, 2011.

\bibitem{del}
P. M. M. de Castro.
\href{https://arxiv.org/abs/2611.35020v2}{Finding most likely Delaunay triangulations of imprecise points is NP-hard}.
Preprint, arXiv:2611.35020v2, 2026. See also the \href{https://github.com/tashimir/most-likely-delaunay-triangulations/blob/cfbefd24d7bd38627fd78f5d51ad9fdc2efffc20/lean/MostLikelyDelaunay/ComplementsVoronoi.lean}{Lean supplement on Voronoi search}.

\bibitem{hull}
P. M. M. de Castro.
\href{https://doi.org/10.5281/zenodo.25654433}{Most probable convex hulls under a common displacement law}.
Preprint, Zenodo, version 1, 2026. doi:10.5281/zenodo.25654433.

\bibitem{lib}
P. M. M. de Castro.
\emph{ModalGeometry. Lean~4 library for most likely geometric structures on imprecise points}. Version~1.0.0. Zenodo, 2027. \mbox{\href{https://doi.org/10.5281/zenodo.25933111}{doi:10.5281/zenodo.25933111}}. \href{https://github.com/tashimir/modal-geometry}{Source code, proof guide and illustrations}.

\bibitem{chen}
Y. Chen and Y. Xia.
\href{https://arxiv.org/abs/2612.06647v1}{A rank-one linear term makes orthogonal trace minimization NP-hard}.
Preprint, arXiv:2612.06647v1, 2026.

\bibitem{clark}
K. L. Clarkson and P. W. Shor.
\href{https://doi.org/10.1007/BF02187740}{Applications of random sampling in computational geometry, II}.
\emph{Discrete Comput. Geom.} 4 (1989), 387--421.

\bibitem{bruijn}
N. G. de Bruijn.
\href{https://pure.tue.nl/ws/files/2321535/597546.pdf}{Permutations with given ups and downs}.
\emph{Nieuw Arch. Wisk.} (3) 18 (1970), 61--65.

\bibitem{delfosse}
N. Delfosse and G. Z\'emor.
\href{https://doi.org/10.1103/PhysRevResearch.2.033042}{Linear-time maximum likelihood decoding of surface codes over the quantum erasure channel}.
\emph{Phys. Rev. Research} 2 (2020), 033042. \href{https://arxiv.org/abs/1703.01517v1}{Preprint}.

\bibitem{edels}
H. Edelsbrunner.
\href{https://doi.org/10.1007/BF02574053}{The union of balls and its dual shape}. \emph{Discrete Comput. Geom.} 13 (1995), 415--440.

\bibitem{eks}
H. Edelsbrunner, D. G. Kirkpatrick and R. Seidel.
\href{https://doi.org/10.1109/TIT.1983.1056714}{On the shape of a set of points in the plane}.
\emph{IEEE Trans. Inform. Theory} 29 (1983), 551--559.

\bibitem{far}
D. Eppstein.
\href{https://doi.org/10.1016/0925-7721(92)90013-I}{The farthest point Delaunay triangulation minimizes angles}.
\emph{Computational Geometry} 1, 143--148, 1992.
Also \href{https://ics.uci.edu/~eppstein/pubs/Epp-TR-90-45.pdf}{Technical Report 90-45}, University of California, Irvine, 1990.

\bibitem{eveson}
S. P. Eveson and R. D. Nussbaum.
\href{https://doi.org/10.1017/S0305004100072911}{An elementary proof of the Birkhoff--Hopf theorem}.
\emph{Math. Proc. Cambridge Philos. Soc.} 117 (1995), 31--55.

\bibitem{rect}
J. Fern\'andez Goycoolea, L. H. Herrera, P. P\'erez-Lantero and C. Seara.
\href{https://arxiv.org/abs/2612.33493v1}{Rectilinear convex hull of uncertain points}.
Preprint, arXiv:2612.33493v1, 2026.

\bibitem{gitik}
R. Gitik, O. Bartal and L. Joskowicz.
\href{https://doi.org/10.1016/j.comgeo.2020.101744}{Euclidean minimum spanning trees with independent and dependent geometric uncertainties}.
\emph{Comput. Geom.} 96 (2021), article 101744.

\bibitem{iriarte}
B. Iriarte.
\href{https://doi.org/10.1287/moor.2016.0845}{Graph orientations and linear extensions}.
\emph{Math. Oper. Res.} 42 (2017), 1219--1229. \href{https://arxiv.org/abs/1405.4880v2}{Preprint}.

\bibitem{jantsch}
S. Jantsch, J. Piribauer and C. Baier.
\href{https://doi.org/10.4204/EPTCS.346.3}{Witnessing subsystems for probabilistic systems with low tree width}.
In \emph{GandALF 2021}, EPTCS 346, 35--51, 2021.

\bibitem{kam}
P. Kamousi, T. M. Chan and S. Suri.
\href{https://doi.org/10.1145/1998196.1998206}{Stochastic minimum spanning trees in Euclidean spaces}. In \emph{SoCG 2011}, 65--74.

\bibitem{karp}
R. M. Karp.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Reducibility among combinatorial problems}.
In R. E. Miller and J. W. Thatcher, eds., \emph{Complexity of Computer Computations}, 85--103, Plenum, 1972.

\bibitem{leipold}
H. Leipold, E. A. Lazar, K. A. Brakke and D. J. Srolovitz.
\href{https://doi.org/10.1088/1742-5468/2016/04/043103}{Statistical topology of perturbed two-dimensional lattices}. \emph{J. Stat. Mech. Theory Exp.} (2016), 043103. Also \href{https://arxiv.org/abs/1509.03280v1}{arXiv:1509.03280v1}.

\bibitem{lucas}
A. Lucas.
\href{https://doi.org/10.3389/fphy.2014.00005}{Ising formulations of many NP problems}. \emph{Front. Phys.} 2 (2014), article 5. \href{https://arxiv.org/abs/1302.5843v3}{Author version}.

\bibitem{majumdar} S. N. Majumdar and D. Dhar.
\href{https://doi.org/10.1103/PhysRevE.64.046123}{Persistence in a stationary time series}. \emph{Phys. Rev. E} 64 (2001), 046123. Also \href{https://arxiv.org/abs/cond-mat/0106365v1}{arXiv:cond-mat/0106365v1}.

\bibitem{martin}
P. Mart\'in, H. Martini and M. Spirova.
\href{https://doi.org/10.55016/ojs/cdm.v12i2.62481}{Ball hulls, ball intersections, and 2-center problems for gauges}. \emph{Contrib. Discrete Math.} 12(2) (2017), 146--157.

\bibitem{helly}
J. Matou\v{s}ek.
\href{https://homepages.math.uic.edu/~suk/helly.pdf}{Lectures on Discrete Geometry}. Springer, 2002.

\bibitem{mohar}
B. Mohar.
\href{https://doi.org/10.1006/jctb.2000.2026}{Face covers and the genus problem for apex graphs}. \emph{J. Combin. Theory Ser. B} 82 (2001), 102--117.

\bibitem{nomakuchi}
K. Nomakuchi and T. Sakata.
\href{https://doi.org/10.1007/BF00053957}{Characterization of conditional covariance and unified theory in the problem of ordering random variables}.
\emph{Ann. Inst. Statist. Math.} 40 (1988), 93--99.

\bibitem{palmer}
A. W. Palmer, A. J. Hill and S. J. Scheding.
\href{https://doi.org/10.1109/ICRA.2018.8460981}{Modelling resource contention in multi-robot task allocation problems with uncertain timing}.
In \emph{Proc. ICRA}, 3693--3700, 2018.
\href{https://arxiv.org/abs/1607.04358v3}{Author version}.

\bibitem{park}
J. D. Park and A. Darwiche.
\href{https://doi.org/10.1613/jair.1236}{Complexity results and approximation strategies for MAP explanations}. \emph{J. Artificial Intelligence Res.} 21 (2004), 101--133.

\bibitem{doeblin} J. S. Rosenthal.
\href{https://doi.org/10.1137/1037083}{Convergence rates for Markov chains}. \emph{SIAM Rev.} 37 (1995), 387--405. \href{https://www.probability.ca/eigen.pdf}{Author version}.

\bibitem{sv}
S. Suri and K. Verbeek.
\href{https://doi.org/10.1142/S0218195916600025}{On the most likely Voronoi diagram and nearest neighbor searching}.
\emph{Int. J. Comput. Geom. Appl.} 26 (2016), 151--166.

\bibitem{suri}
S. Suri, K. Verbeek and H. Y{\i}ld{\i}z.
\href{https://doi.org/10.1007/978-3-642-40450-4_67}{On the most likely convex hull of uncertain points}.
In \emph{ESA 2013}, LNCS 8125, 791--802, 2013. \href{https://sites.cs.ucsb.edu/~suri/psdir/esa13.pdf}{Full version}.

\bibitem{tt}
R. Tamassia and I. G. Tollis.
\href{https://doi.org/10.1007/BF02187705}{A unified approach to visibility representations of planar graphs}.
\emph{Discrete Comput. Geom.} 1 (1986), 321--341.

\bibitem{tapp}
K. Tapp.
\href{https://doi.org/10.1016/j.ejc.2025.104325}{On the minimum spanning tree distribution in grids}.
\emph{European J. Combin.} 133 (2026), 104325. \href{https://arxiv.org/abs/2401.17947v3}{Preprint}.

\bibitem{teschl}
G. Teschl. \href{https://www.mat.univie.ac.at/~gerald/ftp/book-schroe/schroe2.pdf}{Mathematical Methods in Quantum Mechanics}. 2nd ed., AMS, 2014.

\bibitem{wettstein}
M. Wettstein.
\href{https://doi.org/10.1007/s00454-017-9896-5}{Trapezoidal diagrams, upward triangulations, and prime Catalan numbers}.
\emph{Discrete \& Computational Geometry} 58, 505--525, 2017.
Also \href{https://arxiv.org/abs/1602.07235v2}{arXiv:1602.07235v2}.

\bibitem{yuan}
M. Yuan.
\href{https://arxiv.org/abs/2612.29593v1}{Asymptotic Shannon and R\'enyi entropies of hard random geometric graphs}. Preprint, 2026.

\bibitem{zabelin}
A. A. Zabelin and E. S. Kogan.
\href{https://doi.org/10.2991/aebmr.k.220208.073}{Decision-making models in the problem of building a minimum cost road system}.
In \emph{Proc. ISPCR 2021}, 515--520, Atlantis Press, 2022.

\bibitem{zhang}
A. Zhang and J. Li.
\href{https://cs.hit.edu.cn/_upload/article/files/86/0f/caa43eec45438dc903a47607d04b/e4884725-929e-4d5e-88c7-b7aadb24453b.pdf}{Minimum spanning tree on uncertain graphs}.
\emph{Intelligent Computer and Applications} 9(6) (2019), 1--5, 12. In Chinese with English abstract.

\bibitem{zhangwise}
A. Zhang, Z. Zou, J. Li and H. Gao.
\href{https://doi.org/10.1007/978-3-319-48743-4_21}{Minimum spanning tree on uncertain graphs}.
In \emph{WISE 2016}, LNCS 10042, 259--274, 2016.

\bibitem{harris} Y. Zhao.
\href{https://ocw.mit.edu/courses/18-226-probabilistic-methods-in-combinatorics-fall-2022/mit18_226_f22_lec15.pdf}{Probabilistic Methods in Combinatorics}. MIT OpenCourseWare, 2022, Thm.~7.1.1 (Harris).


\bibitem{zuckerman}
D. Zuckerman.
\href{https://doi.org/10.4086/toc.2007.v003a006}{Linear degree extractors and the inapproximability of max clique and chromatic number}. \emph{Theory Comput.} 3 (2007), 103--128.
\end{thebibliography}
